\documentclass[11pt]{article}

\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sem}[1]{[\![ #1 ]\!]}
\newcommand{\beqv}{\equiv_{\beta\eta}}
\newcommand{\Nat}{\mathbb{N}}
\newcommand{\tyo}{o}
\newcommand{\arr}{\to}
\newcommand{\tols}{\mathsf{2OLS}}
\newcommand{\sfO}{\mathsf{O}}
\newcommand{\sfV}{\mathsf{V}}
\newcommand{\sfU}{\mathsf{U}}
\newcommand{\sfR}{\mathsf{R}}

\title{Undecidability of Fifth-Order $\beta\eta$-Matching}
\author{Takeshi Tsukada\\ Chiba University}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the simply typed $\lambda$-calculus, higher-order $\beta\eta$-matching is the problem of deciding whether an equation (or a finite system of equations) whose right-hand sides are closed terms has a closed solution. Under the standard convention that the base type has order $\ord(\tyo) = 1$, this problem is known to be decidable up to fourth order (first order is syntactic pattern matching; second and third order are due to Dowek, and fourth order to Padovani; second order was shown earlier by Huet and Lang for a term language restricted to second order as well). In this paper we prove that \textbf{fifth-order $\beta\eta$-matching is undecidable}.

More precisely, over the minimal signature $\Sigma_1 = \{a : \tyo,\; c : \tyo \arr \tyo\}$ consisting only of a single base type $\tyo$, a constant $a : \tyo$, and a unary constructor $c : \tyo \arr \tyo$, it is undecidable whether a finite system of equations in which $\ord(\tau_X) = 5$ and the inputs $u_{i,j}$ are all closed terms,
\[
  X\,u_{i,1}\,\cdots\,u_{i,k} \beqv v_i \qquad (v_i \in \{a,\,c(a)\})
\]
has a closed solution $X = T$. Undecidability also carries over to single-argument fifth-order systems over $\Sigma_1$ of the form $X\,u_i \beqv v_i$, to a single fifth-order equation over $\Sigma_1$ both of whose sides have functional type, and to a single fifth-order equation both of whose sides have ground type over the signature $\Sigma_2 = \{a : \tyo,\; c : \tyo \arr \tyo,\; p : \tyo \arr \tyo \arr \tyo\}$ obtained by adding a binary constructor $p$.

The proof consists of three stages. First, we take a finite labeled sequence equipped with an arbitrary number $L$ of finite sequences of positions (henceforth ``visit sequences''), and encode such a structure $\mathfrak{S}$ as a closed fifth-order term $T^{(K)}_{\mathfrak{S}}$ free of the constants $a, c$. Here a visit sequence need neither contain every position of the labeled sequence nor contain each position at most once. The term $T^{(K)}_{\mathfrak{S}}$ calls, nested from the outside in, the fourth-order arguments corresponding to the positions of the labeled sequence, and at the innermost point composes the unary functions (of type $\tyo \arr \tyo$) introduced by the calls, following the order of each visit sequence. By analyzing how the composition evaluates when the arguments of an equation supply identity maps (pass) and constant maps (reject, accept), together with the operation of calling once more the callback function received by an intermediate call so as to rescan the whole word (``re-entry''), we show that basic structural properties of visit sequences (that every position appears, that a visit sequence agrees with the outer call order, that two visit sequences visit positions in the same first-occurrence order, and so on) can be expressed by matching equations. We then specialize to the case of a structure $\mathfrak{A}$ that is a nonempty labeled sequence equipped, in addition to its own order $<$, with one more linear order $\prec$, and translate each of five first-order constraints comparing the two orders into a single fifth-order equation. Second, we give a fixed system of 32 equations that pass the same term to every label argument, and show that for every closed fifth-order solution $T$ of this system there is a labeled sequence with a visit order $\mathfrak{A}$ such that, on every input of the form used in the first stage for translating constraints (an input built only from the constants $a$ and $c(a)$, in which each label argument hands its state argument unchanged to the callback), $T$ returns the same value as the encoding $T_{\mathfrak{A}}$ of $\mathfrak{A}$. Third, we reduce the binary Post correspondence problem to finite conjunctions of those constraints on labeled sequences with a visit order. Finally, we derive the undecidability of the single-argument and single-equation versions and determine the boundaries at which slightly stronger restrictions make the problem decidable, and we discuss the relation to previous work.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the simply typed $\lambda$-calculus, \emph{higher-order unification} asks whether two typed $\lambda$-terms $M$ and $N$, which may contain free variables, become $\beta\eta$-equivalent under some substitution of typed closed terms for the free variables. Huet~\cite{Huet1973} proved in 1973 that higher-order unification is undecidable already at third order, and Goldfarb~\cite{Goldfarb1981} showed that it is undecidable at second order as well (Spies and Forster~\cite{SpiesForster2020} mechanized these undecidability results in Coq, in a formulation that allows open substituted terms and uses $\beta$-conversion). \emph{Higher-order matching} is the asymmetric restriction in which the right-hand sides contain no unknowns. That is, given open terms $M_1[X], \dots, M_q[X]$ and closed target terms $V_1, \dots, V_q$, it asks whether one and the same typed term $T$ satisfies $M_i[T] \beqv V_i$ for all $i$. Huet~\cite{Huet1975,Huet1976} isolated higher-order matching in his analysis of pre-unification and conjectured that it is decidable at all orders.

Over the following three decades, positive decidability results raised the type order one level at a time. Under the standard convention in which the base type $\tyo$ has order $1$ and $\tau \arr \sigma$ has order $\max(\ord(\tau)+1, \ord(\sigma))$, first-order matching is ordinary syntactic pattern matching, second-order matching was shown decidable by Huet~\cite{Huet1976} and by Huet and Lang~\cite{HuetLang1978} for a term language restricted to second order, constants and bound variables included, and in the general form, where only the order of the unknowns is bounded, it was settled affirmatively together with third-order matching by Dowek~\cite{Dowek1994}, and fourth-order matching was proved decidable by Padovani~\cite{Padovani2000} (Comon and Jurski~\cite{ComonJurski1998} showed that the solution set of a single fourth-order interpolation equation is recognizable by a tree automaton). From a different angle, Padovani~\cite{Padovani1996,Padovani2012} proved that atomic matching, in which all constants have ground type and the right-hand sides are ground constants, is decidable at \emph{all} orders. On the other hand, when $\eta$-conversion is \emph{not} included, that is, for $\beta$-matching, Loader~\cite{Loader2003} proved undecidability (it was mechanized at sixth order in the pure $\lambda$-calculus without constants by Dudenhefner~\cite{Dudenhefner2026}). This proof exploits syntactic guards that tell apart terms which would become equal if $\eta$-conversion were admitted but which are distinct $\beta$-normal forms. For $\beta\eta$-matching itself, Stirling~\cite{Stirling2009} published a game-theoretic proof claiming decidability at all orders.

In this paper we prove that \textbf{higher-order $\beta\eta$-matching is undecidable from fifth order on}. Fifth order is the order immediately above Padovani's fourth-order decidability theorem; moreover, undecidability holds already for the targets $\{a, c(a)\}$ (constructor height $1$), that is, for right-hand sides that use the unary constructor $c$ at most once. This constructor height is only one level above that of Padovani's atomic matching (constructor height $0$, target $a$), which is decidable at all orders. The reduction uses only a single base type $\tyo$, the minimal signature $\Sigma_1 = \{a : \tyo,\; c : \tyo \arr \tyo\}$ consisting only of a constant $a : \tyo$ and a unary constructor $c : \tyo \arr \tyo$, closed argument terms, and ground targets restricted to $\{a,\, c(a)\}$.

\subsection{Problem Statement and Main Results}\label{subsec:prelim}

Over a single base type $\tyo$, the set $\mathcal{T}$ of \emph{simple types} is generated by
\[
  \tau, \sigma \in \mathcal{T} \quad ::= \quad \tyo \;\mid\; \tau \arr \sigma.
\]
The arrow $\arr$ associates to the right, so $\tau_1 \arr \cdots \arr \tau_k \arr \sigma$ abbreviates $\tau_1 \arr (\cdots (\tau_k \arr \sigma)\cdots)$. For a tuple $\vec{\tau} = (\tau_1, \dots, \tau_k)$ we write $\tau_1 \arr \cdots \arr \tau_k \arr \sigma$ as $\vec{\tau} \arr \sigma$, and we write $\tau^r$ for the sequence of $\tau$ repeated $r$ times. For $n \in \Nat = \{0, 1, 2, \dots\}$ we write $[n] \coloneqq \{i \in \Nat \mid 1 \le i \le n\}$ (so $[0] = \emptyset$).

\begin{definition}[Order of a simple type]\label{def:order}
For a simple type $\tau \in \mathcal{T}$, its \emph{order} $\ord(\tau) \in \Nat$ is defined inductively by
\[
  \ord(\tyo) \coloneqq 1, \qquad
  \ord(\tau \arr \sigma) \coloneqq \max\bigl(\ord(\tau) + 1,\; \ord(\sigma)\bigr).
\]
Equivalently, $\ord(\tau_1 \arr \cdots \arr \tau_k \arr \tyo) = \max\bigl(\{1\} \cup \{\ord(\tau_j) + 1 \mid j \in [k]\}\bigr)$.
\end{definition}

\begin{remark}[Convention counting orders from 0]\label{rem:zero-order}
Some works count the order of the base type as $0$. That is, they set $\ord_0(\tyo) \coloneqq 0$ and $\ord_0(\tau \arr \sigma) \coloneqq \max(\ord_0(\tau)+1, \ord_0(\sigma))$, so that $\ord(\tau) = \ord_0(\tau) + 1$ for every type $\tau$. The classical decidability results for second-, third-, and fourth-order matching~\cite{HuetLang1978,Dowek1994,Padovani2000} use Definition~\ref{def:order}. Under $\ord_0$, our main unknown type has $\ord_0 = 4$, and adding a single dummy argument immediately yields undecidability at $\ord_0 = 5$ as well (Proposition~\ref{prop:zero-order-pad}).
\end{remark}

Unless otherwise stated, we fix the signature of constants to be
\[
  \Sigma_1 \;\coloneqq\; \{\, a : \tyo,\;\; c : \tyo \arr \tyo \,\}.
\]
For each $n \in \Nat$, we define the closed ground numeral $\underline{n} : \tyo$ by $\underline{0} \coloneqq a$ and $\underline{n+1} \coloneqq c(\underline{n})$. In particular, $\underline{1} = c(a)$.

Under a typing context $\Gamma = (x_1 : \tau_1, \dots, x_m : \tau_m)$, the Church-style terms $\Gamma \vdash M : \tau$ of the simply typed $\lambda$-calculus over $\Sigma_1$ are formed as usual by variables, constants ($\Gamma \vdash a : \tyo$ and $\Gamma \vdash c : \tyo \arr \tyo$), application, and $\lambda$-abstraction. We identify $\alpha$-equivalent terms, write $M[x \coloneqq N]$ for capture-avoiding substitution, and abbreviate $\lambda x_1 : \tau \dots \lambda x_r : \tau.\, M$ as $\lambda x_1 \dots x_r : \tau.\, M$. For readability we also write curried left-associative application $((f\,N_1)\cdots N_r)$ both as $f\,N_1\,\cdots\,N_r$ and as $f(N_1, \dots, N_r)$. A term $\vdash M : \tau$ typable in the empty context is called a \emph{closed term}.

\begin{definition}[Syntactic $\beta\eta$-equivalence and $\beta$-normal forms]\label{def:beta-eta}
The relation $\Gamma \vdash M \beqv N : \tau$ is the smallest congruence closed under reflexivity, symmetry, transitivity, application, $\lambda$-abstraction, and the following $\beta$-axiom and $\eta$-axiom:
\begin{align*}
  \Gamma &\vdash (\lambda x : \tau.\, M)\,N \beqv M[x \coloneqq N] : \sigma, \\
  \Gamma &\vdash (\lambda x : \tau.\, M\,x) \beqv M : \tau \arr \sigma \qquad (x \notin \mathrm{FV}(M)).
\end{align*}
A term that contains no $\beta$-redex $(\lambda x : \sigma.\, P)\,Q$ is said to be in \emph{$\beta$-normal form}. By strong normalization and confluence of the simply typed $\lambda$-calculus, every term $\Gamma \vdash M : \tau$ reduces to a unique (up to $\alpha$-equivalence) $\beta$-normal form $M^\beta$, which satisfies $\Gamma \vdash M \beqv M^\beta : \tau$. We repeatedly use the following two standard structural facts.
\begin{enumerate}[label=(\alph*)]
  \item Every $\beta$-normal ground term $\Gamma \vdash E : \tyo$ decomposes uniquely into a head application $E = h\,M_1\,\cdots\,M_r : \tyo$. Here the head $h$ is either a constant of $\Sigma_1$ or a variable of $\Gamma$, and each $M_j$ is in $\beta$-normal form.
  \item Every $\beta$-normal functional term $\Gamma \vdash N : \sigma_1 \arr \cdots \arr \sigma_r \arr \tyo$ has the form $N = \lambda x_1 : \sigma_1 \dots \lambda x_t : \sigma_t.\; M$ ($0 \le t \le r$, where $M$ is not a $\lambda$-abstraction). For fresh variables $y_1 : \sigma_1, \dots, y_r : \sigma_r$, the term $(N\,y_1\,\cdots\,y_r)^\beta = M[x_1 \coloneqq y_1, \dots, x_t \coloneqq y_t]\,y_{t+1}\,\cdots\,y_r : \tyo$ is already in $\beta$-normal form without any additional $\beta$-reduction (and hence does not duplicate any occurrence of a variable or constant in $N$), and $\Gamma \vdash N \beqv \lambda y_1 : \sigma_1 \dots \lambda y_r : \sigma_r.\; (N\,y_1\,\cdots\,y_r)^\beta$ holds.
\end{enumerate}
\end{definition}

To treat equivalence at the base type $\tyo$, that is, $\beta\eta$-equivalence there, semantically, we interpret $\mathcal{T}$ in the full set-theoretic hierarchy $\mathcal{M}$ over $\Nat$,
\[
  \mathcal{M}(\tyo) \coloneqq \Nat, \qquad
  \mathcal{M}(\tau \arr \sigma) \coloneqq \mathcal{M}(\sigma)^{\mathcal{M}(\tau)},
\]
and set $\sem{a} \coloneqq 0 \in \Nat$ and $\sem{c} \coloneqq (n \mapsto n + 1) \in \Nat^\Nat$. Under an environment $\rho$ for $\Gamma$ that assigns to each $(x : \tau)$ an element $\rho(x) \in \mathcal{M}(\tau)$, the denotation $\sem{M}_\rho \in \mathcal{M}(\tau)$ is defined in the standard way. For closed $\vdash M : \tau$, we write $\sem{M}$.

\begin{lemma}[Soundness and completeness of the $\Nat$-semantics at ground type]\label{lem:ground-completeness}
Over $\Sigma_1$, for every closed ground term $\vdash M : \tyo$ and every $n \in \Nat$, we have
\[
  \vdash M \beqv \underline{n} : \tyo
  \quad \Longleftrightarrow \quad
  \sem{M} = n.
\]
Consequently, $\vdash M \beqv N : \tyo$ is equivalent to $\sem{M} = \sem{N}$ for any two closed ground terms $\vdash M, N : \tyo$.
\end{lemma}

\begin{proof}
($\Rightarrow$) By the substitution lemma $\sem{P[x \coloneqq Q]}_\rho = \sem{P}_{\rho[x \mapsto \sem{Q}_\rho]}$ and function extensionality in $\mathcal{M}$, the $\beta$-axiom, the $\eta$-axiom, and all congruence rules preserve semantic equality. Hence $M \beqv \underline{n}$ implies $\sem{M} = \sem{\underline{n}} = n$.

($\Leftarrow$) By Definition~\ref{def:beta-eta}(a) and induction on size, every closed $\beta$-normal ground term $\vdash V : \tyo$ over $\Sigma_1 = \{a, c\}$ is of the form $V = \underline{m}$ for a unique $m \in \Nat$. Letting $M^\beta = \underline{m}$, we have $M \beqv \underline{m}$, and by the first half $\sem{M} = m$. Hence $\sem{M} = n$ implies $m = n$, and we obtain $M \beqv \underline{n}$.
\end{proof}

\begin{definition}[Simultaneous positive fifth-order $\beta\eta$-matching]\label{def:matching}
Over $\Sigma_1 = \{a : \tyo,\; c : \tyo \arr \tyo\}$, an instance of \emph{simultaneous positive fifth-order $\beta\eta$-matching} consists of a simple type $\tau_X = \tau_1 \arr \cdots \arr \tau_k \arr \tyo$ with $\ord(\tau_X) = 5$ and a finite list of equations
\[
  \mathcal{E} \;=\; \Bigl(\, X\,u_{i,1}\,\cdots\,u_{i,k} \;\stackrel{?}{\beqv}\; v_i \,\Bigr)_{i=1}^q \qquad (q \ge 0),
\]
taken together as the pair $(\tau_X, \mathcal{E})$. Here each input $\vdash u_{i,j} : \tau_j$ is a closed term over $\Sigma_1$, and each target satisfies $v_i \in \{a,\, c(a)\}$. A \emph{solution} of $(\tau_X, \mathcal{E})$ is a closed term $\vdash T : \tau_X$ over $\Sigma_1$ such that $\vdash T\,u_{i,1}\,\cdots\,u_{i,k} \beqv v_i : \tyo$ for all $i \in [q]$. If $T$ is a solution, then so is $T^\beta$ by congruence; hence a closed solution exists if and only if a closed $\beta$-normal solution exists.
\end{definition}

Our main theorem and its principal consequences are as follows.

\begin{theorem}[Undecidability of fifth-order $\beta\eta$-matching]\label{thm:main}
There is no algorithm that, given an instance of simultaneous positive fifth-order $\beta\eta$-matching (Definition~\ref{def:matching}) over $\Sigma_1 = \{a : \tyo,\; c : \tyo \arr \tyo\}$ with right-hand sides in $\{a,\, c(a)\}$, decides whether it has a closed solution.
\end{theorem}

\begin{corollary}[Undecidability of the single-argument and single-equation versions]\label{cor:variants}
Each of the following fifth-order $\beta\eta$-matching problems is undecidable.
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Single-argument fifth-order systems over $\Sigma_1$}: deciding the solvability of finite systems over $\Sigma_1$ of the form $X\,u_i \beqv v_i$ ($i \in [q]$). Here $X : B \arr \tyo$ satisfies $\ord(B \arr \tyo) = 5$, each $u_i : B$ is a closed term, and $v_i \in \{a, c(a)\}$.
  \item \textbf{A single fifth-order equation over $\Sigma_1$ with a target of functional type}: deciding the solvability of a \emph{single} equation $M[X] \beqv V : (\tyo^Q \arr \tyo) \arr \tyo$ ($V$ a closed term) over $\Sigma_1$ that contains exactly one fifth-order unknown $X$.
  \item \textbf{A single fifth-order equation with a ground-type target, with a binary constructor}: deciding the solvability of a \emph{single} ground-type equation $M[X] \beqv V : \tyo$ over $\Sigma_2 = \{a : \tyo,\; c : \tyo \arr \tyo,\; p : \tyo \arr \tyo \arr \tyo\}$ that contains exactly one fifth-order unknown $X$ (the same holds for any extension of $\Sigma_2$ by uninterpreted simple-type constants and base sorts, and it holds even when a candidate solution $T$ may freely use $p$ and all the added constants).
\end{enumerate}
\end{corollary}

If $p$ is removed from Corollary~\ref{cor:variants}(iii), returning to $\Sigma_1$, then whether a single ground-type equation has a solution becomes decidable. Also, for fifth-order systems with targets $\{a,c(a)\}$, imposing a uniform bound on the number of arguments across all subtypes of the unknown's type again makes the problem decidable. We prove these boundaries in Section~\ref{sec:consequences}.

\begin{proposition}[Sharp decidable boundaries and uncomputability of uniform bounds]\label{prop:boundaries}
\leavevmode
\begin{enumerate}[label=(\roman*)]
  \item Over the purely unary signature $\Sigma_1 = \{a : \tyo,\; c : \tyo \arr \tyo\}$, the solvability of a \emph{single ground-type equation} $M[X] \beqv \underline{n} : \tyo$ is decidable at all orders.
  \item With right-hand sides restricted to $\{a, c(a)\}$ over $\Sigma_1$, the solvability of simultaneous matching systems is decidable for each \emph{fixed} unknown type $\tau$ (it is also decidable for each fixed bound on both $\ord(\tau)$ and the numbers of arguments of all subtypes of $\tau$). Here decidable means that for each type (or bound) a decision procedure exists; we do not claim that the decision procedure can be computed uniformly from the type (see (iii)).
  \item Over $\Sigma_1$, assign to each single-argument fifth-order instance $\mathcal{I}$ (or to its unknown type $\tau$) a bound $\mathrm{bd}(\mathcal{I}) \in \Nat$ in such a way that every solvable instance has a closed solution of tree height at most $\mathrm{bd}(\mathcal{I})$ in $\beta$-normal form. No such function $\mathrm{bd}$ is computable.
\end{enumerate}
\end{proposition}

\subsection{Overview of the Proof}\label{subsec:overview}

Let us first see, for right-hand sides in $\{a, c(a)\}$, where unbounded computation can reside in fifth-order $\beta\eta$-matching. Over $\Sigma_1 = \{a, c\}$ every closed ground term normalizes to $c^n(a)$ ($n \in \Nat$), so an equation $E \beqv a$ or $E \beqv c(a)$ can distinguish only three cases for the number $n$ of occurrences of $c$: whether it is $0$, $1$, or $2$ or more. In the finite model over the three values $\{0, 1, \ge 2\}$ obtained by merging all values of $2$ or more into one, every fixed simple type denotes a finite set. Moreover, in the body of a $\beta$-normal solution $T : \tau_1 \arr \cdots \arr \tau_k \arr \tyo$ of a fifth-order unknown, the top-level arguments have order at most $4$; hence in a callback function that $T$ passes to a top-level argument, any variable newly $\lambda$-bound \emph{inside} it has order at most $2$. Once the type is fixed in this finite model, a single bound variable can take only finitely many values, and no single variable in $T$ can hold a state of unbounded length, such as a Turing-machine tape or a string of the Post correspondence problem.

In our encoding, nested calls to the fourth-order arguments $A_{\ell_1},\dots,A_{\ell_N}$ ($N\ge0$; henceforth ``allocators'') corresponding to labels are arranged in order from the outside in, and data of unbounded length is represented by this chain of calls as a whole (henceforth the ``spine''). The $h$-th call $A_{\ell_h}$ from the outside ($h \in [N]$) receives a callback function, in which a fresh tuple of length $L$ of second-order unary functions $f_{h,1}, \dots, f_{h,L} : \tyo \arr \tyo$ (henceforth ``slot functions'') is bound together with a selector function that switches among $K$ execution modes (henceforth the ``state''). At the innermost point of the spine, for each index $\omega \in [L]$, the slot functions are composed along a finite sequence of positions $W_\omega = (q_{\omega,1}, \dots, q_{\omega,d_\omega}) \in [N]^*$ as $f_{q_{\omega,1},\omega}(\cdots f_{q_{\omega,d_\omega},\omega}(z)\cdots)$ (we call this $\omega$-th composition path ``channel $\omega$''), and the resulting $L$ composed functions are passed to the terminal argument $\mathit{rd}$ (henceforth the ``reader''). In general, $W_\omega$ need not be a permutation of $[N]$: some position of $[N]$ may not appear in $W_\omega$ at all, and the same position may appear several times. In this way the closed fifth-order term $T^{(K)}_{\mathfrak{S}}$ free of the constants $a, c$ represents \emph{$L$ visit sequences $W_1, \dots, W_L \in [N]^*$ over a finite labeled sequence $\Lambda = (\ell_1, \dots, \ell_N)$}. In particular, when $K = 3$ and $L = 4$, the labeled sequence is nonempty, each of the four channels visits every position exactly once, two of the channels visit them in the order $1 < 2 < \cdots$ of the calls from the outside (henceforth the ``physical order''), and the remaining two channels visit them in one common other permutation $p_1 \prec p_2 \prec \cdots$ (henceforth the ``visit order''), the term is the canonical encoding that represents \emph{a finite labeled sequence equipped, in addition to its own order, with one more visit order $\prec$}.

In the proof, the analysis of this encoding is divided into three sections.
\begin{enumerate}[label=\textbf{Section~\arabic*}, start=2, leftmargin=5.4em]
  \item \textbf{(Encoding with general multiple visit sequences, structural properties, and expressible constraints)} We first study a labeled sequence $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ equipped with a general number $L \ge 1$ of visit sequences, and its fifth-order encoding $T^{(K)}_{\mathfrak{S}}$ with $K \ge 1$ state branches. On the arguments supplied by the equations, every slot function composed in a channel is either the identity map (\emph{pass}) or a constant map (\emph{reject}, returning $0$, or \emph{accept}, returning $1$). When these are composed along $W_\omega$, the value of the first constant map encountered becomes the value of the whole, so the second and later occurrences of a position do not affect the value, and the composition automatically reduces to a scan of the set $H_\omega = \supp(W_\omega) \subseteq [N]$ of positions occurring in $W_\omega$ along the \emph{first-occurrence order} $\prec_{W_\omega}$ on it (Lemma~\ref{lem:first-occ-collapse}). Furthermore, when the outer scan reaches a position $x$, calling once more, with a new state, the callback function received by the call at position $x$ (\emph{re-entry at $x$}) makes possible an inner scan that scans the whole word once more while distinguishing three kinds of positions in the physical order: ``left of $x$'', ``$x$'', and ``right of $x$'' (Lemma~\ref{lem:scan-and-reentry}). Using this, we show that basic structural properties of $W_1, \dots, W_L$---being nonempty, every physical position appearing ($H_\alpha = [N]$) and the positions of one channel also appearing in another channel ($H_\alpha \subseteq H_\beta$), the first-occurrence order agreeing with the physical order $<$, and two channels having equal first-occurrence orders ($\mathrm{dedup}(W_\alpha) = \mathrm{dedup}(W_\beta)$)---can each be expressed by a fifth-order equation (Proposition~\ref{prop:structural-props}). We then set $(K, L) = (3, 4)$ and, taking two physical-order channels $(\sfO, \sfR)$ and two visit-order channels $(\sfV, \sfU)$, define the canonical encoding $T_{\mathfrak{A}}$ of a structure $\mathfrak{A} = (M, \Lambda, \prec)$ consisting of a nonempty labeled sequence equipped with one additional visit order $\prec$. On this $T_{\mathfrak{A}}$, we translate each of five first-order constraint schemas relating the two orders $<$ and $\prec$ (the label at the head of $\prec$, labels adjacent in $<$, agreement of $<$ and $\prec$ on specified labels, and the presence or absence of a specified label in the interval obtained by cutting off the successors of a position $x$ in $\prec$ at ``the first in $\prec$ among the positions with particular labels to the right of $x$''; $\mathrm{Constr}(m)$) into a single fifth-order equation (Proposition~\ref{prop:constraint-compile}).
  \item \textbf{(Restricting solutions to the canonical form)} An arbitrary fifth-order closed term $T$ need not have the form of a canonical encoding $T_{\mathfrak{A}}$ from the outset. It may omit allocator calls, nest other calls inside the arguments it passes, mix slot variables of different channels, or apply the same slot variable several times (imposing finitely many equations over the unary $\Sigma_1$ with right-hand sides in $\{a, c(a)\}$ cannot syntactically eliminate extra inactive calls or repeated applications of the same slot variable). We therefore construct a fixed list $\mathcal{E}_{\mathrm{base}}(m)$ of 32 equations that pass the same term to every label argument, and prove that for every closed solution $T$ of it there is a labeled sequence with a visit order $\mathfrak{A} = (M, \Lambda, \prec)$ such that, on ``all pass-through two-valued queries'' like the constraint translations of Section 2 (inputs built only from the constants $a$ and $c(a)$, in which each allocator passes the state it receives unchanged to the callback), $T$ returns the same value as the canonical encoding $T_{\mathfrak{A}}$ (Theorem~\ref{thm:base-extraction}). The first 27 equations use the three-level distinction in $\Nat$ among $0$, $1$, and $2$ or more to extract the outer spine from $T$ and to narrow its behavior down to a form in which all four channels compose, in a single line, only the same subset $H$ of the outer calls (the common active support) and pass the state along $H$ to the end, that is, to the same behavior as the encoding $T^{(3)}_{\mathfrak{S}}$ of a four-channel structure $\mathfrak{S}$. From there on we move to two-valued evaluation. On inputs built only from $\{a, c(a)\}$, a unary slot function can only be one of three maps, the identity, the constant $0$, and the constant $1$, all of which are idempotent, so repeated occurrences within a visit sequence collapse to the first-occurrence order (Lemma~\ref{lem:dup-invariance}). The remaining 5 equations are exactly the ``nonempty'', ``physical order'', and ``same order'' equations of Section~\ref{sec:encoding}, and with them the behavior of $T^{(3)}_{\mathfrak{S}}$ reduces to the canonical encoding $T_{\mathfrak{A}}$ (Corollary~\ref{cor:four-to-two-order}).
  \item \textbf{(Expressing Post's correspondence problem)} Finally, leaving $\lambda$-terms behind and dealing only with the first-order satisfaction relation on $(M, \Lambda, \prec)$, we take an instance of the binary Post correspondence problem with $t$ tiles in which the total number of characters of all tiles after separator insertion (twice the original total) is $d$, and reduce this instance $\mathcal{P}$ to $10 + d - t$ constraints over $m = 3 + d$ labels (Theorem~\ref{thm:pcp-to-2ols}). If a separator $\#$ is inserted beforehand in front of every bit, then however the tiles are concatenated, no two adjacent characters are equal in either the upper or the lower word. If we impose that, for each position $q$ of the candidate solution string (the sequence of source labels placed at the front), the cutoff interval it determines on $\prec$ (the interval from position $q$ to the position $q+1$ of the next source label; for the last $q = n$, everything after $n$ in the visit order) contains at least one position of each of the upper and lower tracks ($\mathsf{GapEx}$) and contains no character different from that of position $q$ ($\mathsf{GapEmpty}$), and moreover that on the positions of each track the visit order agrees with the physical order ($\mathsf{Ord}$), then each of the upper and lower tracks is divided into $n$ nonempty monochromatic blocks, contiguous also in the physical order. Since equal characters are never adjacent, every block necessarily has length $1$, and the two concatenated upper and lower words are forced to coincide.
\end{enumerate}
\section{Encoding Labeled Sequences with Multiple Visit Sequences}\label{sec:encoding}

In this section we study fifth-order terms that arrange finitely many nested calls to the fourth-order arguments corresponding to labels (allocators), in order from the outside in, and compose the unary functions bound by the calls (slot functions) along $L \ge 1$ finite sequences of call positions. It is important that we do \emph{not} assume at the outset either that there are only two sequences or that each sequence is a permutation of all call positions. A position may fail to appear in a given sequence, and a position that does appear may appear many times. Arguing at this level of generality serves two purposes. First, it clarifies how evaluation along channels and callback re-entry work on arbitrary visit sequences, and how basic structural properties (that every position appears, that a sequence follows the physical call order, and that two sequences visit positions in the same first-occurrence order) are expressed by fifth-order equations. Second, this general framework can be used directly both for the specialization to sequences equipped with a single additional visit order (Section~\ref{subsec:constraints}) and for the proof in Section~\ref{sec:shape}, which narrows down the shape of an arbitrary solution. Indeed, what is first extracted from an arbitrary solution in the first half of Section~\ref{sec:shape} is precisely such a general structure with multiple visit sequences, which may contain omitted positions and repeated occurrences.

\subsection{Labeled Sequences with Multiple Visit Sequences and Their Encoding}\label{subsec:encoding-term}

\begin{definition}[Labeled sequence with $L$ visit sequences]\label{def:multi-visit-seq}
Fix an alphabet size $m \ge 1$ (with ordered label alphabet $[m] = \{1, \dots, m\}$) and a number of channels $L \ge 1$. Over $[m]$, a \emph{labeled sequence with $L$ visit sequences} is a tuple
\[
  \mathfrak{S} \;=\; \bigl(N,\; \Lambda,\; (W_1, \dots, W_L)\bigr)
\]
consisting of the following.
\begin{enumerate}[label=(\arabic*)]
  \item A length $N \in \Nat$ ($N \ge 0$). It determines the set of \emph{physical positions} $[N] = \{1, \dots, N\}$, ordered by the standard \emph{physical order} (\emph{sequence order}) $1 < 2 < \cdots < N$ (with $[0] = \emptyset$).
  \item A labeling $\Lambda : [N] \arr [m]$, which we identify with the tuple $\Lambda = (\ell_1, \dots, \ell_N) \in [m]^N$.
  \item An $L$-tuple of finite sequences of positions (\emph{visit sequences} or \emph{channels})
  \[
    W_\omega \;=\; (q_{\omega,1}, \dots, q_{\omega, d_\omega}) \;\in\; [N]^*
    \qquad (\omega \in [L],\; d_\omega \ge 0).
  \]
\end{enumerate}
\end{definition}

A visit sequence $W = (q_1, \dots, q_d) \in [N]^*$ need \emph{not} be a linear order on $[N]$. A position of $[N]$ may not appear in $W$, or may appear in $W$ many times. To record which positions appear in $W$ and in what order they first appear, we define the following.
\begin{itemize}
  \item The \emph{support} $\supp(W) \coloneqq \{q_1, \dots, q_d\} \subseteq [N]$. For $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ we write $H_\omega \coloneqq \supp(W_\omega)$, and we call $H \coloneqq \bigcup_{\omega=1}^L H_\omega \subseteq [N]$ the set of \emph{active positions} of $\mathfrak{S}$ and $[N] \setminus H$ the \emph{inactive positions}.
  \item For each $x \in \supp(W)$, its leftmost index $\mathrm{pos}_W(x) \coloneqq \min\{t \in [d] \mid q_t = x\}$.
  \item The \emph{first-occurrence order} $\prec_W$ on $\supp(W)$, defined for $x, y \in \supp(W)$ by
  \[
    x \prec_W y \quad :\Longleftrightarrow \quad \mathrm{pos}_W(x) < \mathrm{pos}_W(y),
  \]
  which is a strict linear order on $\supp(W)$.
  \item The \emph{first-occurrence deduplication} $\mathrm{dedup}(W) \coloneqq (r_1, \dots, r_s) \in [N]^*$ ($s = |\supp(W)|$). It lists $\supp(W)$ in increasing $\prec_W$-order $r_1 \prec_W r_2 \prec_W \cdots \prec_W r_s$ (equivalently, it is the subsequence obtained from $W$ by keeping only the leftmost occurrence of each position).
\end{itemize}
In these terms, $W$ visits every physical position if and only if $\supp(W) = [N]$ (in which case $\mathrm{dedup}(W)$ is a permutation of $[N]$). $W$ follows the physical order $<$ on its support if and only if $r_1 < r_2 < \cdots < r_s$. Two visit sequences $W_\alpha, W_\beta \in [N]^*$ have the same support and the same first-occurrence order if and only if $\mathrm{dedup}(W_\alpha) = \mathrm{dedup}(W_\beta)$.

\begin{example}[Omissions, duplicates, and first-occurrence orders]\label{ex:multi-visit-basic}
Take alphabet size $m = 2$, physical length $N = 4$, labeling $\Lambda = (2, 1, 1, 2)$, and $L = 3$ visit sequences
\[
  W_1 \;=\; (1, 3, 1, 4), \qquad
  W_2 \;=\; (4, 1, 4, 3), \qquad
  W_3 \;=\; (4, 1, 3, 1),
\]
and set $\mathfrak{S}_0 = (4, (2, 1, 1, 2), (W_1, W_2, W_3))$. Then the following hold.
\begin{itemize}
  \item Physical position $2$ ($\Lambda(2) = 1$) appears in none of $W_1, W_2, W_3$. All three channels share the support $H_1 = H_2 = H_3 = \{1, 3, 4\} \subsetneq [4]$, so $H = \{1, 3, 4\}$ is active and position $2$ is inactive.
  \item Position $1$ appears twice in $W_1$ and in $W_3$, and position $4$ appears twice in $W_2$. Keeping only the leftmost occurrence of each position yields
  \[
    \mathrm{dedup}(W_1) \;=\; (1, 3, 4), \qquad
    \mathrm{dedup}(W_2) \;=\; (4, 1, 3), \qquad
    \mathrm{dedup}(W_3) \;=\; (4, 1, 3).
  \]
  \item Channel $1$, although position $2$ is missing and position $1$ is repeated, follows the physical order $1 < 3 < 4$ on its support ($1 \prec_{W_1} 3 \prec_{W_1} 4$). Channels $2$ and $3$ do not follow the physical order (position $4$ comes before $1$ and $3$). However, $W_2$ and $W_3$, which both have length $4$ but different repeated positions, determine \emph{exactly the same} support and first-occurrence order $4 \prec 1 \prec 3$, since $\mathrm{dedup}(W_2) = \mathrm{dedup}(W_3) = (4, 1, 3)$.
\end{itemize}
\end{example}

To encode $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ as a closed fifth-order $\lambda$-term, we fix an integer $K \ge 1$ (the number of \emph{state branches}) together with the number of channels $L \ge 1$, and define the simple types
\begin{alignat*}{3}
  U &\coloneqq \tyo \arr \tyo &&\quad (\ord(U) = 2\text{: unary slot transformer}), \\
  D_K &\coloneqq \tyo^K \arr \tyo &&\quad (\ord(D_K) = 2\text{: $K$-branch state selector}), \\
  C_{K,L} &\coloneqq D_K \arr U^L \arr \tyo &&\quad (\ord(C_{K,L}) = 3\text{: allocator callback}), \\
  A_{K,L} &\coloneqq D_K \arr C_{K,L} \arr \tyo &&\quad (\ord(A_{K,L}) = 4\text{: label allocator}), \\
  R_{K,L} &\coloneqq D_K \arr U^L \arr \tyo &&\quad (\ord(R_{K,L}) = 3\text{: terminal reader}),
\end{alignat*}
and, for an alphabet of size $m \ge 1$, the unknown type
\begin{equation}\label{eq:unknown-type}
  \tau_X(m, K, L) \;\coloneqq\; D_K \arr \underbrace{A_{K,L} \arr \cdots \arr A_{K,L}}_{m\text{ arguments (labels }1,\dots,m\text{)}} \arr R_{K,L} \arr \tyo
\end{equation}

\begin{lemma}\label{lem:exact-order-five}
For all integers $m \ge 1$, $K \ge 1$, and $L \ge 1$, we have $\ord\bigl(\tau_X(m, K, L)\bigr) = 5$.
\end{lemma}

\begin{proof}
Since $\ord(\tyo) = 1$ and $K, L \ge 1$, we have $\ord(U) = \ord(D_K) = 2$, and hence $\ord(C_{K,L}) = \ord(R_{K,L}) = \max(2+1, 2+1, 1) = 3$ and $\ord(A_{K,L}) = \max(\ord(D_K)+1, \ord(C_{K,L})+1, 1) = 4$. Since $m \ge 1$, the maximum order of the arguments of $\tau_X(m, K, L)$ is $\max(2, 4, 3) = 4$, and we obtain $\ord(\tau_X(m, K, L)) = 5$.
\end{proof}
We use the basic closed $\lambda$-terms $\mathrm{id}_U \coloneqq \lambda u : \tyo.\, u : U$ and $\bot_U \coloneqq \lambda u : \tyo.\, a : U$, together with the $K$-branch state projections, the zero state, and the state switches to a constant branch ($0 \le q < K$):
\begin{align*}
  \pi^{(K)}_q &\coloneqq \lambda p_0 \dots p_{K-1} : \tyo.\; p_q \;:\; D_K, &
  \bot_{D_K} &\coloneqq \lambda p_0 \dots p_{K-1} : \tyo.\; a \;:\; D_K, \\
  \kappa^{(K)}_q(k) &\coloneqq \lambda p_0 \dots p_{K-1} : \tyo.\; k\,\underbrace{p_q\,\cdots\,p_q}_{K\text{ copies}} \;:\; D_K.
\end{align*}
When $k = \pi^{(K)}_r$ ($0 \le r < K$), we have $\kappa^{(K)}_q(\pi^{(K)}_r)\,E_0\,\cdots\,E_{K-1} \beqv E_q = \pi^{(K)}_q\,E_0\,\cdots\,E_{K-1}$, so $\kappa^{(K)}_q(k)$ switches every projection state to $\pi^{(K)}_q$, and maps $\bot_{D_K}$ to $\bot_{D_K}$. When $K$ is clear from the context, we write $\pi_q$, $\bot_D$, and $\kappa_q(k)$. We also abbreviate $\lambda f_1 : U \dots \lambda f_L : U$ as $\lambda \vec{f} : U^L$ (and likewise $\lambda w_1 : U \dots \lambda w_L : U$ as $\lambda \vec{w} : U^L$).

Let $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ over $[m]$ be given, with $\Lambda = (\ell_1, \dots, \ell_N)$ and $W_\omega = (q_{\omega,1}, \dots, q_{\omega,d_\omega}) \in [N]^*$ ($\omega \in [L]$). Let $d : D_K$, $A_1, \dots, A_m : A_{K,L}$, and $\mathit{rd} : R_{K,L}$ be the top-level parameters, and let $s_h : D_K$ ($s_0 \coloneqq d$) and $\vec{f}_h = (f_{h,1}, \dots, f_{h,L}) : U^L$ be the callback variables bound at physical step $h \in [N]$. Set
\[
  \widetilde{G}_{\omega, W_\omega} \;\coloneqq\; \lambda z : \tyo.\; f_{q_{\omega,1},\omega}\Bigl(\cdots f_{q_{\omega,d_\omega},\omega}(z)\cdots\Bigr) \;:\; U \qquad (\omega \in [L])
\]
(when $d_\omega = 0$, this equals $\mathrm{id}_U = \lambda z : \tyo.\, z$), and define $B_N, \dots, B_0$ inductively from $h = N$ down to $1$ by
\begin{align*}
  B_N &\;\coloneqq\; \mathit{rd}\bigl(s_N,\; \widetilde{G}_{1, W_1},\; \dots,\; \widetilde{G}_{L, W_L}\bigr), \\
  B_{h-1} &\;\coloneqq\; A_{\ell_h}\bigl(s_{h-1},\; \lambda s_h : D_K.\, \lambda \vec{f}_h : U^L.\; B_h\bigr) \qquad (h = N, \dots, 1).
\end{align*}
The \emph{fifth-order encoding} of $\mathfrak{S}$ (with $K$ state branches) is the pure closed $\beta$-normal term
\begin{equation}\label{eq:chain-term}
  T^{(K)}_{\mathfrak{S}} \;\coloneqq\;
  \lambda d : D_K.\, \lambda A_1 : A_{K,L} \dots \lambda A_m : A_{K,L}.\, \lambda \mathit{rd} : R_{K,L}.\; B_0 \;:\; \tau_X(m, K, L).
\end{equation}
Note that $T^{(K)}_{\mathfrak{S}}$ contains neither $a$ nor $c$. When $N = 0$, there are no allocator calls, and $B_0 = \mathit{rd}(d, \mathrm{id}_U, \dots, \mathrm{id}_U)$.

\begin{example}[Fifth-order encoding of $\mathfrak{S}_0$]\label{ex:multi-visit-term}
For the structure $\mathfrak{S}_0 = (4, (2, 1, 1, 2), (W_1, W_2, W_3))$ of Example~\ref{ex:multi-visit-basic} ($m = 2$, $L = 3$, and any $K \ge 1$), the closed fifth-order term $T^{(K)}_{\mathfrak{S}_0} : \tau_X(2, K, 3)$ is
\begin{align*}
  T^{(K)}_{\mathfrak{S}_0} \;=\; \lambda d\,A_1\,A_2\,\mathit{rd}.\;
  &A_2\Bigl(d,\; \lambda s_1\,\vec{f}_1.\;
   A_1\Bigl(s_1,\; \lambda s_2\,\vec{f}_2.\;
   A_1\Bigl(s_2,\; \lambda s_3\,\vec{f}_3.\;
   A_2\Bigl(s_3,\; \lambda s_4\,\vec{f}_4. \\[-2pt]
  &\quad \mathit{rd}\bigl(s_4,\;
    \lambda z.\, f_{1,1}(f_{3,1}(f_{1,1}(f_{4,1}(z)))),\;
    \lambda z.\, f_{4,2}(f_{1,2}(f_{4,2}(f_{3,2}(z)))), \\[-2pt]
  &\qquad\quad\;\;
    \lambda z.\, f_{4,3}(f_{1,3}(f_{3,3}(f_{1,3}(z))))\bigr)\Bigr)\Bigr)\Bigr)\Bigr).
\end{align*}
Along the outer spine, $A_2, A_1, A_1, A_2$ are called in the physical order $1 < 2 < 3 < 4$, threading the state chain $d \mapsto s_1 \mapsto s_2 \mapsto s_3 \mapsto s_4$. Inside $\mathit{rd}$, none of the slot variables $\vec{f}_2 = (f_{2,1}, f_{2,2}, f_{2,3})$ bound at the inactive step $h = 2$ appears. On the other hand, the positions repeated in $W_1, W_2, W_3$ appear as repeated applications such as $f_{1,1}(\dots f_{1,1}(\dots))$ and $f_{4,2}(\dots f_{4,2}(\dots))$.
\end{example}

\subsection{Scans by Identity and Constant Maps, Collapse to First Occurrences, and Callback Re-Entry}\label{subsec:evaluation}

When closed arguments are given, we analyze in the $\Nat$-semantics how $T^{(K)}_{\mathfrak{S}}$ computes. With the arguments used in the equations below, every slot function composed along a channel is either an identity map or a constant map. Accordingly, we say that a map $g : \Nat \arr \Nat$ is \emph{simple} if $g = \mathrm{id}_\Nat$ or $g = \mathrm{const}_c$ for some $c \in \Nat$ ($\mathrm{const}_c(n) = c$). The map $\mathrm{id}_\Nat$ corresponds to \emph{pass / continue}, $\mathrm{const}_0$ to \emph{reject}, and $\mathrm{const}_1$ to \emph{accept}. When simple maps are composed along a visit sequence $W \in [N]^*$, duplicate occurrences immediately collapse to $\mathrm{dedup}(W)$, and the composition becomes a short-circuit scan on $\supp(W)$ along the first-occurrence order $\prec_W$.

\begin{lemma}[Collapse to first occurrences and short-circuit scan]\label{lem:first-occ-collapse}
Let $N \ge 0$, and let $\mathrm{dedup}(W) = (r_1, \dots, r_s)$ be the first-occurrence deduplication of $W = (q_1, \dots, q_d) \in [N]^*$ ($s = |\supp(W)|$, that is, $r_1 \prec_W \cdots \prec_W r_s$).
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{(Collapse of duplicates to first occurrences)} For any set $Y$ and any maps $g_1, \dots, g_N : Y \arr Y$, each either the identity map $\mathrm{id}_Y$ or a constant map, we have the functional identity
  \[
    g_{q_1} \circ \cdots \circ g_{q_d} \;=\; g_{r_1} \circ \cdots \circ g_{r_s}
  \]
  (where the empty composition for $d = 0$ or $s = 0$ is taken to be $\mathrm{id}_Y$).
  \item \textbf{(Short-circuit scan along $\prec_W$)} For simple maps $g_1, \dots, g_N : \Nat \arr \Nat$ and any $b_{\mathrm{end}} \in \Nat$, we have
  \[
    (g_{q_1} \circ \cdots \circ g_{q_d})(b_{\mathrm{end}}) \;=\;
    \begin{cases}
      b_{\mathrm{end}} & \text{if, for all } h \in \supp(W) \text{, } g_h = \mathrm{id}_\Nat, \\
      g_{r_{t^*}}(0) & \text{otherwise, where } t^* \coloneqq \min\{t \in [s] \mid g_{r_t} \neq \mathrm{id}_\Nat\}
    \end{cases}
  \]
  In particular, if two distinct positions $x \neq y \in \supp(W)$ are assigned $\mathrm{const}_{c_x}$ and $\mathrm{const}_{c_y}$, and every other $h \in \supp(W) \setminus \{x, y\}$ is assigned $\mathrm{id}_\Nat$, then $(g_{q_1} \circ \cdots \circ g_{q_d})(b_{\mathrm{end}})$ equals $c_x$ when $x \prec_W y$, and $c_y$ when $y \prec_W x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $g_h = \mathrm{id}_Y$ for all $h \in \supp(W)$, then both compositions equal $\mathrm{id}_Y$. Otherwise, let $t^* \coloneqq \min\{t \in [s] \mid g_{r_t} \text{ is constant}\}$. The elements that precede the leftmost occurrence of $r_{t^*}$ in $W$, as well as the elements that precede $r_{t^*}$ in $(r_1, \dots, r_s)$, all belong to $\{r_1, \dots, r_{t^*-1}\}$ and are $\mathrm{id}_Y$. On the other hand, $g_{r_{t^*}}$ ignores its argument and returns its constant value. Hence both compositions equal $g_{r_{t^*}}$.

(2) Every simple map $g_{r_t} \neq \mathrm{id}_\Nat$ is a constant map and returns $g_{r_t}(0)$, so the claim follows immediately from (1).
\end{proof}

An allocator denotation $\mathcal{A}_i \in \mathcal{M}(A_{K,L})$ is \emph{head-calling} if there exist maps $\Delta_i : \mathcal{M}(D_K) \times \mathcal{M}(C_{K,L}) \arr \mathcal{M}(D_K)$ and $\mathcal{F}_i : \mathcal{M}(D_K) \times \mathcal{M}(C_{K,L}) \arr \mathcal{M}(U)^L$ such that
\begin{equation}\label{eq:head-calling}
  \mathcal{A}_i(k, \mathit{cb}) \;=\; \mathit{cb}\bigl(\Delta_i(k, \mathit{cb}),\; \mathcal{F}_i(k, \mathit{cb})\bigr)
  \qquad \bigl(\forall k \in \mathcal{M}(D_K),\; \mathit{cb} \in \mathcal{M}(C_{K,L})\bigr),
\end{equation}
and it is \emph{pass-through} (\emph{state-forwarding}) if moreover $\Delta_i(k, \mathit{cb}) = k$, that is,
\begin{equation}\label{eq:state-forwarding}
  \mathcal{A}_i(k, \mathit{cb}) \;=\; \mathit{cb}\bigl(k,\; \mathcal{F}_i(k, \mathit{cb})\bigr)
  \qquad \bigl(\forall k \in \mathcal{M}(D_K),\; \mathit{cb} \in \mathcal{M}(C_{K,L})\bigr).
\end{equation}
Any closed allocator term of the syntactic form $M_i = \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\; \mathit{cb}(k, F_{i,1}, \dots, F_{i,L})$ has a pass-through denotation $\sem{M_i}$. We call a tuple of closed arguments $\vec{M} = (M_{\mathrm{root}} : D_K,\; M_1, \dots, M_m : A_{K,L},\; M_{\mathrm{rd}} : R_{K,L})$ whose allocators $\sem{M_1}, \dots, \sem{M_m}$ satisfy~\eqref{eq:state-forwarding} a \emph{pass-through query}.

For any $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$, let
\[
  \mathrm{dedup}(\mathfrak{S}) \;\coloneqq\; \bigl(N,\; \Lambda,\; (\mathrm{dedup}(W_1), \dots, \mathrm{dedup}(W_L))\bigr)
\]
be its channelwise deduplication. Also, writing its set of active positions as $H = \bigcup_{\omega=1}^L \supp(W_\omega) = \{h_1 < \cdots < h_M\} \subseteq [N]$ ($M = |H| \ge 0$) and the relabeling bijection as $\iota : H \arr [M]$ ($h_t \mapsto t$), let
\[
  \mathfrak{S}|_H \;\coloneqq\; \bigl(M,\; (\ell_{h_1}, \dots, \ell_{h_M}),\; (\iota(W_1), \dots, \iota(W_L))\bigr)
\]
be its restriction to the active positions (where $\iota((q_1, \dots, q_d)) \coloneqq (\iota(q_1), \dots, \iota(q_d)) \in [M]^*$).

\paragraph*{Intuition for re-entry at position $x$ (two-level scanning).}
With only the single short-circuit scan of Lemma~\ref{lem:first-occ-collapse}, each position can only decide, according to its own label, whether it passes or is a constant. Two positions singled out in advance by distinct labels can be ordered, by giving one the constant $0$ and the other the constant $1$ and reading which comes first; but the relative order or the correspondence of positions that labels cannot single out (for example, any two positions with the same label) cannot be compared. The device for examining relations between several positions is to call once more, from within a slot function, the callback $\mathit{cb}$ received by an allocator: \emph{re-entry at position $x$}.

When reading the queries constructed below, it is easiest to regard ``re-entry at position $x$'', without attending to its nesting mechanism, as the following \emph{two-level scan}.
\begin{itemize}
  \item \textbf{Outer scan} (initial state $\pi_0$): it scans a visit sequence from the beginning toward the terminal value $1$ (accept), and at each position $x$ to be examined it raises the yes/no question ``does position $x$ satisfy the condition?''. If the answer is yes, position $x$ acts as a pass, returns unchanged the result of the rest of the outer scan (the continuation value), and the scan proceeds to the check of the next position. If the answer is no, position $x$ acts as the constant $0$ (reject) and returns $0$ on the spot. Hence the whole outer scan returns $1$ if and only if the answer to the question is yes at every visited position $x$.
  \item \textbf{Inner scan} (switched state $\pi_1$): the question raised at position $x$ is answered by an inner scan that scans the whole word once more (along a chosen visit sequence). Seen from this inner scan, each position $h \in [N]$ of the word appears to fall, according to its \emph{position relative to the questioning position $x$ in the physical order $<$}, into the three regions
  \[
    \text{``left of $x$'' ($h < x$)},\qquad
    \text{``$x$ itself'' ($h = x$)},\qquad
    \text{``right of $x$'' ($h > x$)}
  \]
  and each region can be given a different role (pass, reject, accept, or returning the outer continuation value).
\end{itemize}
For example, for the question ``does some position to the right of $x$ in the physical order appear in the visit sequence $W_\alpha$ before $x$?'', it suffices that the inner scan makes ``left of $x$'' pass, ``$x$ itself'' yes (the outer continuation value), and ``right of $x$'' no (the constant $0$), and scans $W_\alpha$ from the beginning. If a position ``right of $x$'' is met before $x$, no is returned; if $x$ is met first, yes is returned. Furthermore, if the inner scan raises a question once more at an intermediate position $y > x$ (a second-level re-entry into state $\pi_2$), the third-level scan can scan the whole word while distinguishing both position $x$ and position $y$ as markers. We need to verify only once, in the following lemma and its proof, why the callback calls of $T^{(K)}_{\mathfrak{S}}$ realize this three-way division into ``left of $x$'', ``$x$'', and ``right of $x$'' (the mechanism of freezing the outer bindings and re-running the inner subterms).

\begin{lemma}[Callback re-entry and invariance under inactive positions]\label{lem:scan-and-reentry}
Fix $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ over $[m]$ with $W_\omega = (q_{\omega,1}, \dots, q_{\omega,d_\omega}) \in [N]^*$ ($\omega \in [L]$), and let $K \ge 1$.
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{(Recurrence for callback re-entry)} For any head-calling allocators $\mathcal{A}_1, \dots, \mathcal{A}_m \in \mathcal{M}(A_{K,L})$ as in~\eqref{eq:head-calling} and any reader $\mathcal{R} \in \mathcal{M}(R_{K,L})$, and for $x \in \{0, \dots, N\}$, $k' \in \mathcal{M}(D_K)$, and $\vec{\gamma} = (\vec{g}_1, \dots, \vec{g}_x) \in (\mathcal{M}(U)^L)^x$, we define $\mathrm{SubRun}(x, k', \vec{\gamma}) \in \Nat$ by backward recursion from $x = N$ to $0$:
  \begin{align*}
    \mathrm{SubRun}\bigl(N, k', (\vec{g}_1, \dots, \vec{g}_N)\bigr) &\;\coloneqq\;
      \mathcal{R}\bigl(k',\; g_{q_{1,1},1} \circ \cdots \circ g_{q_{1,d_1},1},\; \dots,\; g_{q_{L,1},L} \circ \cdots \circ g_{q_{L,d_L},L}\bigr), \\
    \Phi_{x+1}^{(\vec{\gamma})}(k'', \vec{g}'') &\;\coloneqq\;
      \mathrm{SubRun}\bigl(x + 1,\; k'',\; (\vec{g}_1, \dots, \vec{g}_x, \vec{g}'')\bigr), \\
    \mathrm{SubRun}(x, k', \vec{\gamma}) &\;\coloneqq\;
      \mathrm{SubRun}\Bigl(x + 1,\; \Delta_{\ell_{x+1}}\bigl(k', \Phi_{x+1}^{(\vec{\gamma})}\bigr), \\
    &\qquad\qquad\;\;
        \bigl(\vec{g}_1, \dots, \vec{g}_x, \mathcal{F}_{\ell_{x+1}}(k', \Phi_{x+1}^{(\vec{\gamma})})\bigr)\Bigr).
  \end{align*}
  Then, for every closed argument tuple $\vec{M} = (M_{\mathrm{root}}, M_1, \dots, M_m, M_{\mathrm{rd}})$ with $\mathcal{A}_i = \sem{M_i}$ and $\mathcal{R} = \sem{M_{\mathrm{rd}}}$, we always have $\sem{T^{(K)}_{\mathfrak{S}}\,\vec{M}} = \mathrm{SubRun}(0, \sem{M_{\mathrm{root}}}, ())$. Under pass-through allocators~\eqref{eq:state-forwarding} ($\Delta_i(k, \mathit{cb}) = k$), calling the callback closure at physical position $x \in [N]$ as $\Phi_x^{(\vec{g}_1, \dots, \vec{g}_{x-1})}(k'', \vec{g}')$ (\emph{re-entry at $x$}) delivers the state $k''$ to $\mathcal{R}$, keeps the slot tuples $\vec{g}_1, \dots, \vec{g}_{x-1}$ of the physical positions $1 \le h < x$ frozen at their values from before $x$, sets the slot tuple of position $x$ to $\vec{g}'$, and freshly re-allocates the physical positions $x < h \le N$ in state $k''$.
  \item \textbf{(Invariance under inactive positions on pass-through queries)} Whenever the allocators $\sem{M_1}, \dots, \sem{M_m}$ of a closed argument tuple $\vec{M}$ are pass-through~\eqref{eq:state-forwarding}, we \emph{always} have
  \[
    \sem{T^{(K)}_{\mathfrak{S}}\,\vec{M}} \;=\; \sem{T^{(K)}_{\mathfrak{S}|_H}\,\vec{M}}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $B_x$ ($0 \le x \le N$) be the subterms in~\eqref{eq:chain-term} that define $T^{(K)}_{\mathfrak{S}}$. Under the environment $\rho$ that sets $A_i \mapsto \mathcal{A}_i$, $\mathit{rd} \mapsto \mathcal{R}$, $s_x \mapsto k'$, and $\vec{f}_h \mapsto \vec{g}_h$ ($1 \le h \le x$), backward induction on $x = N, \dots, 0$ gives $\sem{B_x}_\rho = \mathrm{SubRun}(x, k', (\vec{g}_1, \dots, \vec{g}_x))$. The base case $x = N$ is immediate. For $x < N$, the induction hypothesis gives $\sem{\lambda s_{x+1}\,\vec{f}_{x+1}.\, B_{x+1}}_\rho = \Phi_{x+1}^{(\vec{\gamma})}$, and by~\eqref{eq:head-calling} we get $\sem{B_x}_\rho = \mathcal{A}_{\ell_{x+1}}(k', \Phi_{x+1}^{(\vec{\gamma})}) = \mathrm{SubRun}(x, k', \vec{\gamma})$. Setting $x = 0$ and assigning $\sem{M_{\mathrm{root}}}$ to $s_0 = d$ gives $\sem{T^{(K)}_{\mathfrak{S}}\,\vec{M}} = \mathrm{SubRun}(0, \sem{M_{\mathrm{root}}}, ())$. For the description of the pass-through case, fix anew any $x \in [N]$ and the preceding assignment $\vec{g}_1, \dots, \vec{g}_{x-1}$, and unfold $\Phi_x^{(\vec{g}_1, \dots, \vec{g}_{x-1})}(k'', \vec{g}') = \mathrm{SubRun}(x, k'', (\vec{g}_1, \dots, \vec{g}_{x-1}, \vec{g}'))$ along $h = x + 1, \dots, N$ using $\Delta_i(k, \mathit{cb}) = k$.

(2) Write $H = \{h_1 < \cdots < h_M\}$ ($h_0 \coloneqq 0$, $h_{M+1} \coloneqq N + 1$), and compare the function $\mathrm{SubRun}_{\mathfrak{S}}$ for $\mathfrak{S}$ with the function $\mathrm{SubRun}_{\mathfrak{S}|_H}$ for $\mathfrak{S}|_H$. By backward induction on $p = N, \dots, 0$, if $h_t \le p < h_{t+1}$, $k' \in \mathcal{M}(D_K)$, and $\vec{\gamma} = (\vec{g}_1, \dots, \vec{g}_p)$ satisfies $(\vec{g}_{h_1}, \dots, \vec{g}_{h_t}) = (\vec{\psi}_1, \dots, \vec{\psi}_t)$, then $\mathrm{SubRun}_{\mathfrak{S}}(p, k', \vec{\gamma}) = \mathrm{SubRun}_{\mathfrak{S}|_H}(t, k', (\vec{\psi}_1, \dots, \vec{\psi}_t))$. Indeed, at $p = N$ ($t = M$), no position outside $H$ appears in any $W_\omega$, so the $L$ compositions passed to $\mathcal{R}$ are identical. When $p + 1 \notin H$, the state $k'$ is forwarded unchanged by state forwarding $\Delta_{\ell_{p+1}}(k', \Phi) = k'$, and an unused tuple $\vec{g}_{p+1}$ is bound. When $p + 1 = h_{t+1} \in H$, by the induction hypothesis at $p + 1$ the two callback functions $\Phi_{p+1}^{(\vec{\gamma})}$ and $\Phi'^{(\vec{\psi})}_{t+1}$ coincide, so $\mathcal{F}_{\ell_{h_{t+1}}}$ produces identical slot tuples. Taking $p = 0$ ($t = 0$) yields the claim.
\end{proof}

\begin{example}[Tracing a short-circuit scan and a callback re-entry]\label{ex:scan-reentry-trace}
Let $m = 2$, $N = 3$, and $\Lambda = (1, 2, 1)$, and take the $L = 2$ visit sequences
\[
  W_1 \;=\; (1, 2, 1, 3), \qquad W_2 \;=\; (2, 3, 2),
\]
so that $\mathrm{dedup}(W_1) = (1, 2, 3)$ ($H_1 = \{1, 2, 3\}$) and $\mathrm{dedup}(W_2) = (2, 3)$ ($H_2 = \{2, 3\}$; position~$1$ is missing).
\begin{enumerate}[label=(\alph*)]
  \item \emph{A single scan without re-entry ($K = 1$)}: Suppose label~$1$ assigns $\mathrm{const}_0$ ($\bot_U$) to both channels and label~$2$ assigns $\mathrm{id}_\Nat$ ($\mathrm{id}_U$) to both channels, and consider the terminal bit $b_{\mathrm{end}} = 1$.
  \begin{itemize}
    \item On channel~$1$, by Lemma~\ref{lem:first-occ-collapse}, $g_1 \circ g_2 \circ g_1 \circ g_3$ collapses to $g_1 \circ g_2 \circ g_3 = \mathrm{const}_0 \circ \mathrm{id}_\Nat \circ \mathrm{const}_0$. It halts immediately at its first position $r_1 = 1$ ($\Lambda(1) = 1$) and outputs $0$.
    \item On channel~$2$, position~$1$ does not appear. The composition $g_2 \circ g_3 \circ g_2$ collapses to $g_2 \circ g_3 = \mathrm{id}_\Nat \circ \mathrm{const}_0$, passes through $r_1 = 2$ ($\Lambda(2) = 2$), halts at $r_2 = 3$ ($\Lambda(3) = 1$), and likewise outputs $0$. (If label~$1$ were only at position~$1$, that is, if $\Lambda = (1, 2, 2)$, channel~$1$ would still output $0$, but channel~$2$ would pass through $\{2, 3\}$ and output $b_{\mathrm{end}} = 1$.)
  \end{itemize}
  \item \emph{A single callback re-entry at $x = 2$ ($K = 2$)}: Suppose that the query starts in state $\pi_0$, in which the reader evaluates $w_1(1)$. Label~$1$ puts $(\mathrm{id}_\Nat,\; \mathrm{id}_\Nat)$ in state $\pi_0$ and $(\mathrm{id}_\Nat,\; \mathrm{const}_1)$ in state $\pi_1$. In an ordinary call, both labels pass the state they receive unchanged to the callback ($\Delta_i(k, \mathit{cb}) = k$). Label~$2$ (physical position $x = 2$) puts $f_{2,1}(v) = \Phi_2(\sem{\pi_1}, (\mathrm{id}_\Nat, \mathrm{const}_0))$ on channel~$1$ and $\mathrm{id}_\Nat$ on channel~$2$. In state $\pi_1$ the reader evaluates $w_2(0)$. In the outer scan along $\mathrm{dedup}(W_1) = (1, 2, 3)$ in state $\pi_0$, position~$1$ is $\mathrm{id}_\Nat$, so the scan, carrying the continuation bit $v = g_3(1) = 1$, reaches $x = 2$ and triggers re-entry into state $\pi_1$ at $x = 2$. By Lemma~\ref{lem:scan-and-reentry}(1), inside that inner run in state $\pi_1$, the slot functions of channel~$2$ are divided as follows according to their physical position relative to $x = 2$.
  \[
    \begin{array}{cccc}
      \toprule
      \text{Physical position } h & \text{Relation to } x = 2 & \text{Source of binding} & \text{Channel-$2$ map } u_h \\
      \midrule
      h = 1 \; (\Lambda(1)=1) & h < 2 & \text{frozen from } \pi_0 & \mathrm{id}_\Nat \\
      h = 2 \; (\Lambda(2)=2) & h = 2 & \text{set by the re-entry's } \vec{g}' & \mathrm{const}_0 \\
      h = 3 \; (\Lambda(3)=1) & h > 2 & \text{re-allocated in } \pi_1 & \mathrm{const}_1 \\
      \bottomrule
    \end{array}
  \]
  In state $\pi_1$, scanning $\mathrm{dedup}(W_2) = (2, 3)$ gives $(u_2 \circ u_3)(0) = (\mathrm{const}_0 \circ \mathrm{const}_1)(0) = 0$. (Had $W_2$ been $(3, 2)$, then position $3 > 2$ would come before $2$ in $\prec_{W_2}$, so $(u_3 \circ u_2)(0) = (\mathrm{const}_1 \circ \mathrm{const}_0)(0) = 1$.)
\end{enumerate}
\end{example}
\subsection{Expressible Structural Properties of Visit Sequences}\label{subsec:structural-props}

Before specializing to two linear orders, we examine which structural properties of a general structure with multiple visit sequences $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ can be expressed by fifth-order equations on $T^{(K)}_{\mathfrak{S}}$.

First, by Lemma~\ref{lem:scan-and-reentry}(2), on \emph{pass-through} queries, physical positions that do not belong to the set of all active positions $H = \bigcup_{\omega=1}^L H_\omega$ (that is, that appear in no channel) have no effect at all on the evaluation ($T^{(K)}_{\mathfrak{S}}$ agrees with $T^{(K)}_{\mathfrak{S}|_H}$). Hence what pass-through queries can test are relations such as $H_\alpha \subseteq H_\beta$ and $H_1 = \cdots = H_L = H$ (every active position appears in every channel), that is, relations within $H$ among $(H_1, \dots, H_L)$. On the other hand, if we drop the pass-through restriction and use a \emph{head-calling} allocator, which stops passing on the state until a re-entry occurs from the slot of the position, then full coverage $H_\alpha = [N]$ of the physical positions by one channel (all physical positions $1, \dots, N$ appear in $W_\alpha$; in particular there is no inactive position, $H = [N]$) can also be tested by a single equation.

For arbitrary $K, L \ge 1$, in order to write $L$-channel allocators and dispatch on $K$-branch states concisely, we use three small syntactic macros.
\begin{itemize}
  \item For distinct channel indices $\alpha_1, \dots, \alpha_r \in [L]$ and terms $E_1, \dots, E_r : U$, $\mathrm{slots}_L(\alpha_1 \mapsto E_1, \dots, \alpha_r \mapsto E_r)$ denotes the $L$-tuple $(F_1, \dots, F_L) : U^L$ obtained by setting $F_{\alpha_j} \coloneqq E_j$ ($j \in [r]$) and $F_\omega \coloneqq \mathrm{id}_U$ for all other $\omega \in [L] \setminus \{\alpha_1, \dots, \alpha_r\}$. In particular, $\mathrm{slots}_L() = (\mathrm{id}_U, \dots, \mathrm{id}_U)$, and $M^{(K,L)}_{\mathrm{pass}} \coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\; \mathit{cb}(k, \mathrm{slots}_L()) : A_{K,L}$ is the pass-through identity allocator.
  \item For $0 \le q < K$ and terms $E_{\mathrm{act}}, E_{\mathrm{def}} : \tyo$, with $P_q \coloneqq E_{\mathrm{act}}$ and $P_j \coloneqq E_{\mathrm{def}}$ for $j \neq q$, we set $\mathrm{sel}^{(K)}_q(k;\, E_{\mathrm{act}};\, E_{\mathrm{def}}) \coloneqq k\,P_0\,\cdots\,P_{K-1} : \tyo$ (in state $\pi_q$ it selects $E_{\mathrm{act}}$, and in every other projection state $\pi_j$ it selects $E_{\mathrm{def}}$).
  \item For $1 \le r \le K$ and terms $E_0, \dots, E_{r-1} : \tyo$, we define $\mathrm{disp}^{(K)}(k;\, E_0, \dots, E_{r-1})$ to be
  $k\,E_0\,\cdots\,E_{r-1}\,a\,\cdots\,a : \tyo$ (with the trailing $a$ repeated $K - r$ times).
\end{itemize}
Note that, for $K = 3$, $\mathrm{sel}^{(3)}_1(k; E; z)$ is literally $k\,z\,E\,z$, $\mathrm{disp}^{(3)}(k; E_0, E_1)$ is $k\,E_0\,E_1\,a$, and $\mathrm{disp}^{(3)}(k; E_0, E_1, E_2)$ is $k\,E_0\,E_1\,E_2$.

We define five families of fifth-order equations on $X : \tau_X(m, K, L)$. Each of them starts from the initial state $\pi^{(K)}_0$ and asks whether the output is $c(a)$ (value $1$ in the semantics); that is, each is an equation of the form
\[
  X\,\pi^{(K)}_0\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}} \stackrel{?}{\beqv} c(a)
\]
In the $\lambda$-terms below, the argument $x$ that a slot function $\lambda x : \tyo.\, \dots$ of the outer scan receives represents the result of scanning the rest of the outer visit sequence (the continuation value). Hence, if the re-entered inner scan places $\lambda u : \tyo.\, x$ (the constant map that returns that continuation value unchanged) and makes it be returned, this answers yes to the question and makes the position pass; if it makes $a$ (the constant $0$) be returned, this answers no and rejects on the spot.
\begin{enumerate}[label=\textbf{(E\arabic*)}]
  \item \textbf{First visited label and non-emptiness} $\mathcal{E}_{\mathsf{first}}(\alpha, I)$ ($K \ge 1,\; \alpha \in [L],\; I \subseteq [m]$):
  This tests, by a single scan without re-entry, whether the visit sequence $W_\alpha$ of channel $\alpha$ is nonempty and the label of the first visited position belongs to $I$. In the slots of channel $\alpha$, the positions whose labels belong to $I$ are given the constant $1$ (accept, $\lambda z.\, c(a)$) and the other positions the constant $0$ (reject, $\bot_U$); all other channels are made to pass ($\mathrm{id}_U$). When the reader scans along $W_\alpha$ with terminal value $0$ (the term $a$), every position is a constant map, so the scan stops immediately at the first position of $W_\alpha$ and returns that constant (if $W_\alpha$ is empty, the terminal value $0$ is returned). Hence the answer is $1$ only when $W_\alpha$ is nonempty and the label of its first position belongs to $I$.
  \begin{align*}
    M_i &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
      \mathit{cb}\Bigl(k,\; \mathrm{slots}_L\bigl(\alpha \mapsto F_i\bigr)\Bigr), \qquad
      F_i \coloneqq
      \begin{cases}
        \lambda z : \tyo.\, c(a) & (i \in I), \\
        \bot_U & (i \notin I),
      \end{cases} \\
    M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\; w_\alpha(a).
  \end{align*}
  We abbreviate the label-uniform non-emptiness case $I = [m]$ as $\mathcal{E}_{\mathsf{ne}}(\alpha) \coloneqq \mathcal{E}_{\mathsf{first}}(\alpha, [m])$.

  \item \textbf{Full coverage of the physical positions} $\mathcal{E}_{\mathsf{cov}}(\alpha; G)$ ($K \ge 1,\; \alpha \in [L],\; G \subseteq [m]$, head-calling):
  This tests whether every physical position whose label belongs to $G$ appears at least once in the visit sequence $W_\alpha$. Only this family does not forward the state: it temporarily blocks the passing of the state at ``positions of $G$ that the scan of $W_\alpha$ has not yet visited''. Positions whose labels do not belong to $G$ pass the state on unchanged and hand out pass ($\mathrm{id}_U$) to all channels. Each physical position $p$ whose label belongs to $G$ initially passes on the zero state $\bot_{D_K}$ (a blocking state that becomes $0$ at the end), while placing in the slot of channel $\alpha$ a function that ``re-enters at position $p$, passes on the original input state $k$, and switches all slots of $p$ itself to pass''. The reader scans $W_\alpha$ and, only when everything passed, looks at the terminal state, returning $1$ if the initial state $\pi_0$ has arrived, and $0$ if it is the blocking state $\bot_{D_K}$. Each time the scan of $W_\alpha$ meets a position $p$ that is not yet open, a re-entry occurs and $p$ is opened (at that point the positions to the right of $p$ that belong to $G$ return to the blocking state, but since the opening becomes fixed position by position from the left, this stops after finitely many steps); if all physical positions with labels in $G$ appear in $W_\alpha$, all of them are opened, $\pi_0$ reaches the end, and the answer is $1$. Conversely, if some physical position that never appears in $W_\alpha$ belongs to $G$, that position cannot re-enter and keeps blocking the state, so only $\bot_{D_K}$ reaches the end, and the answer is $0$.

  For $i \in G$ we set $M_i \coloneqq M_{\mathrm{act}}$, and for $i \notin G$ we set $M_i \coloneqq M^{(K,L)}_{\mathrm{pass}}$, where
  \begin{align*}
    M_{\mathrm{act}} &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
      \mathit{cb}\Bigl(\bot_{D_K},\;
        \mathrm{slots}_L\bigl(\alpha \mapsto \lambda z : \tyo.\, \mathit{cb}(k, \mathrm{slots}_L())\bigr)\Bigr), \\
    M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\; w_\alpha\bigl(\mathrm{disp}^{(K)}(k;\, c(a))\bigr).
  \end{align*}
  We abbreviate the label-uniform case $G = [m]$ as $\mathcal{E}_{\mathsf{cov}}(\alpha) \coloneqq \mathcal{E}_{\mathsf{cov}}(\alpha; [m])$.

  \item \textbf{Inclusion of supports between channels} $\mathcal{E}_{\mathsf{sub}}(\alpha, \beta; G)$ ($K \ge 2,\; L \ge 2,\; \alpha \neq \beta \in [L],\; G \subseteq [m]$, pass-through):
  This tests, by a two-level scan, whether all positions appearing in the visit sequence $W_\alpha$ whose labels belong to $G$ also appear in the visit sequence $W_\beta$. The outer scan in the initial state $\pi_0$ scans along $W_\alpha$ with terminal value $1$; it makes the positions whose labels do not belong to $G$ pass, and at each position $x$ whose label belongs to $G$ it re-enters into state $\pi_1$ and asks ``does position $x$ also appear in $W_\beta$?''. In the inner scan in state $\pi_1$, the slots of channel $\beta$, both ``left of $x$'' and ``right of $x$'', all pass ($\mathrm{id}_U$), and only at ``$x$ itself'' is a constant map placed that returns the outer continuation value. Scanning then along $W_\beta$ with terminal value $0$: if $x$ appears in $W_\beta$, the scan passes all other positions and returns the continuation value at $x$ (yes: $x$ passes in the outer scan); otherwise it reaches the terminal value $0$ and rejects (no). Hence the answer is $1$ only when all positions appearing in $W_\alpha$ with labels in $G$ also appear in $W_\beta$.

  For $i \in G$ we set $M_i \coloneqq M_{\mathrm{act}}$, and for $i \notin G$ we set $M_i \coloneqq M^{(K,L)}_{\mathrm{pass}}$, where
  \begin{align*}
    M_{\mathrm{act}} &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
      \mathit{cb}\Bigl(k,\;
        \mathrm{slots}_L\bigl(\alpha \mapsto \lambda x : \tyo.\,
          \mathit{cb}(\kappa_1(k), \mathrm{slots}_L(\beta \mapsto \lambda u : \tyo.\, x))\bigr)\Bigr), \\
    M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\;
      \mathrm{disp}^{(K)}\bigl(k;\; w_\alpha(c(a)),\; w_\beta(a)\bigr).
  \end{align*}
  We abbreviate the case $G = [m]$ as $\mathcal{E}_{\mathsf{sub}}(\alpha, \beta) \coloneqq \mathcal{E}_{\mathsf{sub}}(\alpha, \beta; [m])$.

  \item \textbf{Agreement with the physical order $<$} ($K \ge 2,\; G \subseteq [m]$, pass-through):
  This tests, by a two-level scan, whether the positions appearing in the visit sequence $W_\alpha$ with labels in $G$ are arranged according to the physical order $<$ also in the first-occurrence order of $W_\alpha$ (that is, whether there is no inversion). We give two forms: a two-channel form that uses another channel $\gamma$ ($H_\gamma = H_\alpha$) for the outer scan, and a one-channel form that uses only $\alpha$ itself. First, in the simpler two-channel form $\mathcal{E}_{\mathsf{phys}}(\gamma, \alpha; G)$, the outer scan in state $\pi_0$ scans along $W_\gamma$ with terminal value $1$, makes the positions outside $G$ pass, and at each position $x$ belonging to $G$ re-enters into state $\pi_1$ and asks ``does some position to the right of $x$ in the physical order that belongs to $G$ appear in $W_\alpha$ before $x$?''. The inner scan in state $\pi_1$ scans along $W_\alpha$ with terminal value $0$. Here the slots of channel $\alpha$ always pass at the positions outside $G$, and among the positions belonging to $G$, those ``left of $x$'' pass, ``$x$ itself'' is the outer continuation value (yes), and those ``right of $x$'' are the constant $0$ (reject, no). Hence, if a position ``right of $x$'' belonging to $G$ is met before $x$ in $W_\alpha$, the scan rejects with $0$; if $x$ is met first, the continuation value is returned and the check passes. In the one-channel form $\mathcal{E}_{\mathsf{phys}}(\alpha; G)$ as well, both the outer and the inner scan scan $W_\alpha$ and check the same question (in the inner scan, the positions ``left of $x$'' belonging to $G$ keep the outer slot functions themselves, but since, proceeding from the left in the physical order, these are determined to pass as long as there is no inversion, the decision on whether there is a first inversion is the same). Hence in both forms the answer is $1$ only when $x$ appears before $y$ in $W_\alpha$ for any two positions $x < y$ appearing in $W_\alpha$ with labels in $G$.

  In both forms below, for $i \in G$ we set $M_i \coloneqq M_{\mathrm{act}}$, and for $i \notin G$ we set $M_i \coloneqq M^{(K,L)}_{\mathrm{pass}}$.
  \begin{itemize}
    \item \emph{One-channel form} $\mathcal{E}_{\mathsf{phys}}(\alpha; G)$ ($\alpha \in [L]$):
    \begin{align*}
      M_{\mathrm{act}} &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
        \mathit{cb}\Bigl(k,\; \mathrm{slots}_L\bigl(\alpha \mapsto F_\alpha\bigr)\Bigr), \\
      F_\alpha &\coloneqq \lambda z : \tyo.\;
        \mathrm{sel}^{(K)}_0\Bigl(k;\;
          \mathit{cb}\bigl(\kappa_1(k), \mathrm{slots}_L(\alpha \mapsto \lambda u : \tyo.\, z)\bigr);\; a\Bigr), \\
      M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\;
        \mathrm{disp}^{(K)}\bigl(k;\; w_\alpha(c(a)),\; w_\alpha(a)\bigr).
    \end{align*}
    \item \emph{Two-channel form} $\mathcal{E}_{\mathsf{phys}}(\gamma, \alpha; G)$ ($L \ge 2,\; \gamma \neq \alpha \in [L]$, with the outer scan on $\gamma$):
    \begin{align*}
      M_{\mathrm{act}} &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
        \mathit{cb}\Bigl(k,\;
          \mathrm{slots}_L\bigl(\gamma \mapsto F_\gamma,\; \alpha \mapsto \lambda z : \tyo.\, \mathrm{sel}^{(K)}_1(k;\, a;\, z)\bigr)\Bigr), \\
      F_\gamma &\coloneqq \lambda x : \tyo.\;
        \mathit{cb}\bigl(\kappa_1(k), \mathrm{slots}_L(\alpha \mapsto \lambda u : \tyo.\, x)\bigr), \\
      M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\;
        \mathrm{disp}^{(K)}\bigl(k;\; w_\gamma(c(a)),\; w_\alpha(a)\bigr).
    \end{align*}
  \end{itemize}
  We abbreviate the case $G = [m]$ as $\mathcal{E}_{\mathsf{phys}}(\alpha) \coloneqq \mathcal{E}_{\mathsf{phys}}(\alpha; [m])$ and $\mathcal{E}_{\mathsf{phys}}(\gamma, \alpha) \coloneqq \mathcal{E}_{\mathsf{phys}}(\gamma, \alpha; [m])$.

  \item \textbf{Equality of the orders of two channels} ($K \ge 3,\; L \ge 2,\; \alpha \neq \beta \in [L]$, label-uniform, pass-through):
  We test whether two visit sequences $W_\alpha$ and $W_\beta$ visit the same set of positions in the same first-occurrence order ($\mathrm{dedup}(W_\alpha) = \mathrm{dedup}(W_\beta)$) by two equations forming a pair in opposite directions, $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ and $\mathcal{E}_{\mathsf{same}}(\beta, \alpha)$ (or, using a third channel $\gamma$ for the outer scan, $\mathcal{E}_{\mathsf{same}}(\gamma; \alpha, \beta)$ and $\mathcal{E}_{\mathsf{same}}(\gamma; \beta, \alpha)$). Under a common support $H_\alpha = H_\beta$, each one of them checks, by two levels of re-entry (a three-level scan), the one-directional condition for pairs with $x < y$ in the physical order that ``if $y$ appears before $x$ in $W_\alpha$ (an inversion with respect to the physical order), then $y$ appears before $x$ in $W_\beta$ too'' (when the supports may differ, the exact condition expressed by the single two-channel equation $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ is $H_\beta \subseteq H_\alpha$ together with the preservation of such inversions for $x \in H_\beta$ and $y \in H_\alpha$).
  We look at how this works in the three-channel form $\mathcal{E}_{\mathsf{same}}(\gamma; \alpha, \beta)$ (used under a common support $H_\alpha = H_\beta = H_\gamma$). The first level (state $\pi_0$) scans along $W_\gamma$ with terminal value $1$, and at each position $x$ re-enters into state $\pi_1$ and asks about the above condition. The second level (state $\pi_1$, re-entry from position $x$) places at position $x$ the outer continuation value on channel $\alpha$ and the constant $0$ (a reject marker) on channel $\beta$, and scans along $W_\alpha$ with terminal value $0$. On channel $\alpha$ everything ``left of $x$'' passes, so if no position $y > x$ ``right of $x$'' is met at all before reaching $x$, the scan returns the continuation value at $x$ and passes. If a position $y > x$ is met before $x$, then at that position $y$ it further re-enters into state $\pi_2$ and asks the third level ``does $y$ come before $x$ in $W_\beta$ too?''. The third level (state $\pi_2$, re-entry from position $y > x$) places the continuation value $b$ of the second level at position $y$ on channel $\beta$, and scans along $W_\beta$ with terminal value $0$. Here the only non-passing places on channel $\beta$ are two: position $x$ (the constant $0$) and position $y$ (the continuation value $b$). Hence, if $y$ comes before $x$ in $W_\beta$ too, $b$ is returned and $y$ passes in the second level; if $x$ comes first, $0$ is returned and the check rejects. The two-channel form $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ performs the first-level scan on $W_\beta$ itself (and the second level checks $x \in H_\alpha$ at the same time); together with the equation with $\alpha$ and $\beta$ exchanged, both answers are $1$ only when the sets of positions appearing in $W_\alpha$ and $W_\beta$ and their first-occurrence orders coincide completely.
  \begin{itemize}
    \item \emph{Two-channel form} $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ (using only $\alpha$ and $\beta$): every $M_i$ ($i \in [m]$) is the following $M_{\mathrm{all}}$.
    \begin{align*}
      M_{\mathrm{all}} &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
        \mathit{cb}\Bigl(k,\; \mathrm{slots}_L\bigl(\alpha \mapsto F_\alpha,\; \beta \mapsto F_\beta\bigr)\Bigr), \\
      F_\alpha &\coloneqq \lambda b : \tyo.\;
        \mathrm{sel}^{(K)}_1\Bigl(k;\;
          \mathit{cb}\bigl(\kappa_2(k), \mathrm{slots}_L(\beta \mapsto \lambda u : \tyo.\, b)\bigr);\; b\Bigr), \\
      F_\beta &\coloneqq \lambda x : \tyo.\;
        \mathrm{sel}^{(K)}_0\Bigl(k;\;
          \mathit{cb}\bigl(\kappa_1(k), \mathrm{slots}_L(\alpha \mapsto \lambda u : \tyo.\, x,\; \beta \mapsto \bot_U)\bigr);\; x\Bigr), \\
      M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\;
        \mathrm{disp}^{(K)}\bigl(k;\; w_\beta(c(a)),\; w_\alpha(a),\; w_\beta(a)\bigr).
    \end{align*}
    \item \emph{Three-channel form} $\mathcal{E}_{\mathsf{same}}(\gamma; \alpha, \beta)$ ($L \ge 3,\; \gamma \in [L] \setminus \{\alpha, \beta\}$, with the outer scan on $\gamma$): every $M_i$ ($i \in [m]$) is the following $M_{\mathrm{all}}$.
    \begin{align*}
      M_{\mathrm{all}} &\coloneqq \lambda k : D_K.\, \lambda \mathit{cb} : C_{K,L}.\;
        \mathit{cb}\Bigl(k,\; \mathrm{slots}_L\bigl(\gamma \mapsto F_\gamma,\; \alpha \mapsto F_\alpha\bigr)\Bigr), \\
      F_\gamma &\coloneqq \lambda x : \tyo.\;
        \mathit{cb}\bigl(\kappa_1(k), \mathrm{slots}_L(\alpha \mapsto \lambda u : \tyo.\, x,\; \beta \mapsto \bot_U)\bigr), \\
      F_\alpha &\coloneqq \lambda b : \tyo.\;
        \mathrm{sel}^{(K)}_1\Bigl(k;\;
          \mathit{cb}\bigl(\kappa_2(k), \mathrm{slots}_L(\beta \mapsto \lambda u : \tyo.\, b)\bigr);\; b\Bigr), \\
      M_{\mathrm{rd}} &\coloneqq \lambda k : D_K.\, \lambda \vec{w} : U^L.\;
        \mathrm{disp}^{(K)}\bigl(k;\; w_\gamma(c(a)),\; w_\alpha(a),\; w_\beta(a)\bigr).
    \end{align*}
  \end{itemize}
\end{enumerate}

\begin{proposition}[Structural properties of visit sequences expressed on $T^{(K)}_{\mathfrak{S}}$]\label{prop:structural-props}
Let $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ be any labeled sequence over $[m]$ with $L \ge 1$ visit sequences ($N \ge 0$), and write $H_\omega = \supp(W_\omega) \subseteq [N]$ ($\omega \in [L]$). The argument tuples of \textbf{(E1)}, \textbf{(E3)}--\textbf{(E5)} are pass-through queries, and the allocators of \textbf{(E2)} are head-calling. Moreover, the following hold.
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{(First visited label and non-emptiness)} For $K \ge 1$, $\alpha \in [L]$, and $I \subseteq [m]$, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{first}}(\alpha, I)$ if and only if $H_\alpha \neq \emptyset$ and $\Lambda(\min_{\prec_{W_\alpha}} H_\alpha) \in I$. In particular, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{ne}}(\alpha)$ if and only if $H_\alpha \neq \emptyset$.

  \item \textbf{(Full coverage of the physical positions)} For $K \ge 1$, $\alpha \in [L]$, and $G \subseteq [m]$, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{cov}}(\alpha; G)$ if and only if $\{h \in [N] \mid \Lambda(h) \in G\} \subseteq H_\alpha$. In particular, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{cov}}(\alpha)$ if and only if $H_\alpha = [N]$ (every physical position appears in $W_\alpha$).

  \item \textbf{(Inclusion of supports between channels, and common support)} For $K \ge 2$, $L \ge 2$, $\alpha \neq \beta \in [L]$, and $G \subseteq [m]$, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{sub}}(\alpha, \beta; G)$ if and only if $\{x \in H_\alpha \mid \Lambda(x) \in G\} \subseteq H_\beta$. In particular, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{sub}}(\alpha, \beta)$ if and only if $H_\alpha \subseteq H_\beta$, and it satisfies the $L$ cyclic equations $\mathcal{E}_{\mathsf{sub}}(1, 2), \dots, \mathcal{E}_{\mathsf{sub}}(L, 1)$ if and only if $H_1 = H_2 = \cdots = H_L$.

  \item \textbf{(Agreement with the physical order $<$)} For $K \ge 2$, $\alpha \in [L]$, and $G \subseteq [m]$, $T^{(K)}_{\mathfrak{S}}$ satisfies $\mathcal{E}_{\mathsf{phys}}(\alpha; G)$ (and also, when $\gamma \in [L] \setminus \{\alpha\}$ satisfies $H_\alpha = H_\gamma$, $\mathcal{E}_{\mathsf{phys}}(\gamma, \alpha; G)$) if and only if
  \[
    \forall x, y \in H_\alpha,\;
    \bigl((x < y \land \Lambda(x) \in G \land \Lambda(y) \in G) \;\Rightarrow\; x \prec_{W_\alpha} y\bigr).
  \]
  In particular, when $G = [m]$, $\mathcal{E}_{\mathsf{phys}}(\alpha)$ (or, when $H_\alpha = H_\gamma$, $\mathcal{E}_{\mathsf{phys}}(\gamma, \alpha)$) holds if and only if $\mathrm{dedup}(W_\alpha)$ is strictly increasing with respect to $<$. Combined with $\mathcal{E}_{\mathsf{cov}}(\alpha)$, this holds if and only if $\mathrm{dedup}(W_\alpha) = (1, 2, \dots, N)$.

  \item \textbf{(Equality of the orders of two channels)} For $K \ge 3$, $L \ge 2$, and $\alpha \neq \beta \in [L]$, $T^{(K)}_{\mathfrak{S}}$ satisfies both $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ and $\mathcal{E}_{\mathsf{same}}(\beta, \alpha)$ if and only if
  \[
    \mathrm{dedup}(W_\alpha) \;=\; \mathrm{dedup}(W_\beta)
    \qquad \bigl(\text{that is, } H_\alpha = H_\beta \text{ and } {\prec_{W_\alpha}} = {\prec_{W_\beta}}\bigr)
  \]
  Likewise, when $L \ge 3$ and $\gamma \in [L] \setminus \{\alpha, \beta\}$ satisfies $H_\alpha = H_\beta = H_\gamma$, $T^{(K)}_{\mathfrak{S}}$ satisfies both $\mathcal{E}_{\mathsf{same}}(\gamma; \alpha, \beta)$ and $\mathcal{E}_{\mathsf{same}}(\gamma; \beta, \alpha)$ if and only if $\mathrm{dedup}(W_\alpha) = \mathrm{dedup}(W_\beta)$.
\end{enumerate}
\end{proposition}

\begin{proof}
One can check by inspecting the syntax that \textbf{(E1)}, \textbf{(E3)}--\textbf{(E5)} are of the pass-through form~\eqref{eq:state-forwarding} (and that \textbf{(E2)} is of the head-calling form~\eqref{eq:head-calling}). By Lemma~\ref{lem:ground-completeness}, each equation holds if and only if the denotation $\sem{T^{(K)}_{\mathfrak{S}}\,\pi_0\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}}} \in \Nat$ of its left-hand side equals $1$. We compute this value according to Lemma~\ref{lem:scan-and-reentry}(1). In each case below, we check that the slot functions composed by the reader are all simple. By Lemma~\ref{lem:first-occ-collapse}(1), a composition of simple maps along $W_\omega$ equals the composition along $\mathrm{dedup}(W_\omega)$, so below we write the latter. For each $\omega \in [L]$ we write $\mathrm{dedup}(W_\omega) = (r_{\omega,1}, \dots, r_{\omega,|H_\omega|})$.

\medskip\noindent
\textbf{(1)} In $\mathcal{E}_{\mathsf{first}}(\alpha, I)$, each $h \in [N]$ receives $g_h = \mathrm{const}_1$ if $\Lambda(h) \in I$ and $g_h = \mathrm{const}_0$ if $\Lambda(h) \notin I$, and the reader evaluates $(g_{r_{\alpha,1}} \circ \cdots \circ g_{r_{\alpha,|H_\alpha|}})(0)$. By Lemma~\ref{lem:first-occ-collapse}(2), if $H_\alpha = \emptyset$, this value is $0$. If $H_\alpha \neq \emptyset$, then since $g_{r_{\alpha,1}} \neq \mathrm{id}_\Nat$, this value equals $g_{r_{\alpha,1}}(0)$, which is $1$ if and only if $\Lambda(r_{\alpha,1}) \in I$.

\medskip\noindent
\textbf{(2)} In $\mathcal{E}_{\mathsf{cov}}(\alpha; G)$, the position $h \in [N]$ forwards the state and has $f_{h,\alpha} = \mathrm{id}_\Nat$ if $\Lambda(h) \notin G$. On the other hand, each position $p \in P_G \coloneqq \{h \in [N] \mid \Lambda(h) \in G\} = \{p_1 < \cdots < p_s\}$ is allocated under its incoming state $k_p$, initially passes $s_p = \sem{\bot_D} = \mathbf{0}$ (\emph{armed}), and binds $f_{p,\alpha}(z) = \Phi_p(k_p, \mathrm{id}_\Nat^L)$. When this is called, $s_p$ switches to $k_p$ and $f_{p,\alpha}$ to $\mathrm{id}_\Nat$ (\emph{fired}), and all positions strictly to the right of $p$ in $P_G$ return to armed. The slot function of an armed position does not use its argument and is therefore a constant map, and the slot function of a fired position is $\mathrm{id}_\Nat$; hence every map composed by the reader is simple.

If $P_G=\emptyset$, all sites forward the state and hand out identity slots, so the end receives the root's $\pi_0$, and the value is $1$ (this includes $N=0$). When $s\ge1$, writing armed as $\mu_j=0$ and fired as $\mu_j=1$, we record the sequence $(\mu_1,\dots,\mu_s)$ in physical order. In the ordinary allocation each $\Phi_{p_j}$ is called once with the zero state, and the initial sequence is $(0,\dots,0)$. Since the state is forwarded outside $P_G$, we have $k_{p_1}=\sem{\pi_0}$ and $k_{p_j}=s_{p_{j-1}}$ ($j>1$), and $s_{p_j}=\mathbf 0$ if armed, while $s_{p_j}=k_{p_j}$ if fired. At firing, the allocation on the left is frozen, the saved input is restored at the firing position, and the right side is re-allocated from that state; hence these relations continue to hold after re-entry.

If $H_\alpha$ contains an armed position, then by Lemma~\ref{lem:first-occ-collapse}(2) the value of the scan is the value returned by the constant slot of $p_j$, the first one in $\prec_{W_\alpha}$. This is the value of the scan after re-entering at $p_j$, and the mode sequence changes to $(\mu_1,\dots,\mu_{j-1},1,0,\dots,0)$. Since it strictly increases in the lexicographic order, after at most $2^s-1$ times a situation is reached in which $H_\alpha$ contains no armed position. At that point everything on $W_\alpha$ is the identity, and the value is $\mathrm{disp}^{(K)}(s_N;1)$. If $P_G\subseteq H_\alpha$, all positions are fired, and $s_N=\sem{\pi_0}$ by the above recurrence for the states, so the output is $1$. If there is some $p^*\in P_G\setminus H_\alpha$, no re-entry from $f_{p^*,\alpha}$ occurs, and $p^*$ stays armed. Forwarding is cut off there, and from then on the state is the zero state whether a position is armed or fired; hence $s_N=\mathbf 0$, and the output is $0$.

\medskip\noindent
\textbf{(3)} In $\mathcal{E}_{\mathsf{sub}}(\alpha, \beta; G)$, state $\pi_0$ evaluates $(g_{r_{\alpha,1}} \circ \cdots \circ g_{r_{\alpha,|H_\alpha|}})(1)$. Here, if $\Lambda(x) \notin G$, then $g_x = \mathrm{id}_\Nat$. For $x \in H_\alpha$ with $\Lambda(x) \in G$, $g_x(v_x)$ re-enters at $x$ in state $\pi_1$ and sets $f'_{x,\beta} = \mathrm{const}_{v_x}$. Then every position $h$ other than $x$ (both those $h < x$ frozen from $\pi_0$ and those $h > x$ re-allocated in $\pi_1$) carries on channel $\beta$ the map $\mathrm{id}_\Nat$. State $\pi_1$ then evaluates $w_\beta(0)$, whose value is $v_x$ if $x \in H_\beta$ ($g_x = \mathrm{id}_\Nat$), and $0$ if $x \notin H_\beta$ ($g_x = \mathrm{const}_0$). Since every $g_x$ belongs to $\{\mathrm{id}_\Nat, \mathrm{const}_0\}$, the outer scan outputs $1$ if and only if $g_x = \mathrm{id}_\Nat$ for all $x \in H_\alpha$, that is, $\{x \in H_\alpha \mid \Lambda(x) \in G\} \subseteq H_\beta$.

\medskip\noindent
\textbf{(4)} Write $H_{\alpha,G} \coloneqq \{x \in H_\alpha \mid \Lambda(x) \in G\}$. In the two-channel form $\mathcal{E}_{\mathsf{phys}}(\gamma, \alpha; G)$ under $H_\alpha = H_\gamma$, state $\pi_0$ performs a scan ending at $1$ along $\gamma$. If $\Lambda(x) \notin G$, then $g_x = \mathrm{id}_\Nat$. For $x \in H_{\alpha,G}$, $g_x(v_x)$ re-enters at $x$ in state $\pi_1$ and sets $f'_{x,\alpha} = \mathrm{const}_{v_x}$; on channel $\alpha$, the positions $h < x$ (those of $\pi_0$) and the positions whose labels do not belong to $G$ carry $\mathrm{id}_\Nat$, and the positions $y > x$ with $\Lambda(y) \in G$ (those of $\pi_1$) carry $\mathrm{const}_0$. By Lemma~\ref{lem:first-occ-collapse}(2), $g_x = \mathrm{id}_\Nat$ if and only if $x \prec_{W_\alpha} y$ whenever $y > x$ and $y \in H_{\alpha,G}$ (otherwise $g_x = \mathrm{const}_0$). Since $H_\alpha = H_\gamma$ gives $\{x \in H_\gamma \mid \Lambda(x) \in G\} = H_{\alpha,G}$, the outer scan outputs $1$ if and only if $x \prec_{W_\alpha} y$ for all $x < y$ in $H_{\alpha,G}$.

In the one-channel form $\mathcal{E}_{\mathsf{phys}}(\alpha; G)$, the positions outside $G$ carry $\mathrm{id}_\Nat$ in every state. On the other hand, in state $\pi_0$ each $x \in H_{\alpha,G}$ carries a unary map $g_x$, and its value $g_x(v_x)$ at the continuation value $v_x$ is obtained by re-entering at $x$ in state $\pi_1$ and evaluating $(u^{(x)}_{r_{\alpha,1}} \circ \cdots \circ u^{(x)}_{r_{\alpha,|H_\alpha|}})(0)$. Here $u^{(x)}_h = g_h$ for $h \in H_{\alpha,G}$ with $h < x$; $u^{(x)}_x = \mathrm{const}_{v_x}$; $u^{(x)}_y = \mathrm{const}_0$ for $y \in H_{\alpha,G}$ with $y > x$; and $u^{(x)}_h = \mathrm{id}_\Nat$ for $\Lambda(h) \notin G$. Strong induction on $x \in H_{\alpha,G}$ in physical order shows that $g_x \in \{\mathrm{id}_\Nat, \mathrm{const}_0\}$ for all $x \in H_{\alpha,G}$. Indeed, if this holds for $h < x$, then among the maps above all except $u^{(x)}_x = \mathrm{const}_{v_x}$ are simple and independent of $v_x$, so by Lemma~\ref{lem:first-occ-collapse}(2) $g_x(v_x)$ either equals $v_x$ or is a value independent of $v_x$; and when $v_x = 0$, every composed map is a pass or $\mathrm{const}_0$, so $g_x(0) = 0$. List $H_{\alpha,G}$ in physical order as $x_1 < \cdots < x_s$. If $x_1 \prec_{W_\alpha} \cdots \prec_{W_\alpha} x_s$, then induction on $t = 1, \dots, s$ gives $u^{(x_t)}_{x_j} = g_{x_j} = \mathrm{id}_\Nat$ for all $j < t$. Hence $x_t$ is the first non-identity position in $\prec_{W_\alpha}$ and returns $v_{x_t}$, so we get $g_{x_t} = \mathrm{id}_\Nat$ for all $t$, and the outer output is $1$. Conversely, suppose that some inversion exists, and take the smallest index $t^* \in [s]$ such that $x_{t^*}$ does not come before all of $\{x_{t^*+1}, \dots, x_s\}$ in $\prec_{W_\alpha}$. Then $g_{x_1} = \cdots = g_{x_{t^*-1}} = \mathrm{id}_\Nat$, while some $y \in \{x_{t^*+1}, \dots, x_s\}$ comes before $x_{t^*}$ in $\prec_{W_\alpha}$, and $u^{(x_{t^*})}_y = \mathrm{const}_0$. Hence $g_{x_{t^*}} = \mathrm{const}_0$, and the outer output is $0$.

\medskip\noindent
\textbf{(5)} In the two-channel form $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$, state $\pi_0$ evaluates $(g_{r_{\beta,1}} \circ \cdots \circ g_{r_{\beta,|H_\beta|}})(1)$. By strong induction in physical order we show that each $g_x$ is the identity or $\mathrm{const}_0$. Assume this for $h<x$, and re-enter from $x$ into $\pi_1$ with an arbitrary $v_x\in\Nat$. In the $\alpha$-sequence, $h<x$ is the identity and $x$ is $\mathrm{const}_{v_x}$. When the $\alpha$-slot at $y>x$ is given $b$, it re-enters from $y$ into $\pi_2$ and scans the $\beta$-sequence with end value $0$. Its $\beta$-slots are: at $h<x$, the frozen $g_h$; at $x$, $\mathrm{const}_0$; at $y$, $\mathrm{const}_b$; at $x<h<y$, the identity handed out in $\pi_1$; and at $h>y$, the identity handed out in $\pi_2$. Hence, if the first non-identity slot is $y$, it returns $b$, and otherwise $0$ (if there is no non-identity slot, the end value $0$). This case distinction does not depend on $v_x,b$. Therefore the $\alpha$-slot at $y$ is the identity or $\mathrm{const}_0$, and does not depend on $v_x$. In the $\alpha$-scan one level up, $v_x$ is brought in only by $x$, and the end value is $0$; hence by the same short-circuit scan $g_x$ is also the identity or $\mathrm{const}_0$.
Hence $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ holds if and only if $g_x = \mathrm{id}_\Nat$ for all $x \in H_\beta$. List $H_\beta$ in physical order as $x_1 < \cdots < x_s$, assume $g_{x_1} = \cdots = g_{x_{t-1}} = \mathrm{id}_\Nat$ ($t \in [s]$), and evaluate $g_{x_t}(1)$. The re-entry at $x_t$ into $\pi_1$ sets $f'_{x_t,\alpha} = \mathrm{const}_1$ and $f'_{x_t,\beta} = \mathrm{const}_0$, and $h < x_t$ carries on $\alpha$ the map $\mathrm{id}_\Nat$. For $y > x_t$ with $y \in H_\alpha$, $u^{(x_t)}_y(b)$ re-enters at $y$ into $\pi_2$, sets $f''_{y,\beta} = \mathrm{const}_b$, and evaluates $w_\beta(0)$. Here, on $W_\beta$, every $h \in H_\beta$ with $h < x_t$ has $g_h = \mathrm{id}_\Nat$; every $h \in H_\beta \setminus (\{1,\dots,x_t\} \cup \{y\})$ has $\mathrm{id}_\Nat$; $x_t \in H_\beta$ has $\mathrm{const}_0$; and $y$ has $\mathrm{const}_b$ (if $y \in H_\beta$). By Lemma~\ref{lem:first-occ-collapse}(2), if $y \in H_\beta \land y \prec_{W_\beta} x_t$, then $u^{(x_t)}_y = \mathrm{id}_\Nat$, and otherwise $u^{(x_t)}_y = \mathrm{const}_0$. Hence $g_{x_t}(1) = 1$ if and only if $x_t \in H_\alpha$ and every $y \in H_\alpha$ with $x_t < y \land y \prec_{W_\alpha} x_t$ satisfies $y \in H_\beta \land y \prec_{W_\beta} x_t$. By induction on $t = 1, \dots, s$ (and, for the converse, by taking the first failing $t^*$), $\mathcal{E}_{\mathsf{same}}(\alpha, \beta)$ holds if and only if $H_\beta \subseteq H_\alpha$ and $\forall x \in H_\beta,\, \forall y \in H_\alpha,\, (x < y \land y \prec_{W_\alpha} x \Rightarrow y \in H_\beta \land y \prec_{W_\beta} x)$. Combining this with the symmetric condition for $\mathcal{E}_{\mathsf{same}}(\beta, \alpha)$, we obtain $H_\alpha = H_\beta$ and ${\prec_{W_\alpha}} = {\prec_{W_\beta}}$, that is, $\mathrm{dedup}(W_\alpha) = \mathrm{dedup}(W_\beta)$.
In the three-channel form, the outer scan moves to $\gamma$. Re-entering at each $x$ of the common support makes $\alpha$ equal to $\mathrm{const}_{v_x}$ and $\beta$ equal to $\mathrm{const}_0$ at $x$, while both $\alpha,\beta$ are the identity at $h<x$. Re-entering further at $y>x$ of the common support, the $\beta$-sequence has $\mathrm{const}_0$ at $x$, $\mathrm{const}_b$ at $y$, and the identity elsewhere. Hence the $\alpha$-slot at $y$ is the identity if $y\prec_{W_\beta}x$, and $\mathrm{const}_0$ otherwise. Therefore the condition for the $\alpha$-scan to be a function returning $v_x$ is equivalent to having $y\prec_{W_\beta}x$ for each position read before $x$ with $y>x$; if it fails, the scan returns $0$. Since $\gamma$ visits all of the common support, the one-directional equation tests the implication $y\prec_{W_\alpha}x\Rightarrow y\prec_{W_\beta}x$ for $x<y$ on this support. Together with the symmetric equation, the orders agree on all pairs.
\end{proof}

\begin{example}[Testing full coverage and the physical order on single-channel visit sequences]\label{ex:cov-and-phys}
Let $m = 1$, $N = 3$, $\Lambda = (1, 1, 1)$, and $L = 1$, fix one $K \ge 2$ for both checks, and compare the three visit sequences
\[
  W^{(a)} = (1, 3, 1), \qquad W^{(b)} = (2, 1, 3), \qquad W^{(c)} = (1, 2, 1, 3).
\]
\begin{itemize}
  \item \emph{On $W^{(a)} = (1, 3, 1)$} ($\mathrm{dedup}(W^{(a)}) = (1, 3)$; position~$2$ is missing): since $1 < 3$ is in physical order, $\mathcal{E}_{\mathsf{phys}}(1)$ \emph{succeeds} (re-entry at $1$ scans $(1, 3)$ with $(\mathrm{const}_{v_1}, \mathrm{const}_0)$ and returns $v_1$, and re-entry at $3$ scans $(1, 3)$ with $(\mathrm{id}_\Nat, \mathrm{const}_1)$ and returns $1$). However, $\mathcal{E}_{\mathsf{cov}}(1)$ \emph{fails}. Physical position~$2$ never appears in $W^{(a)}$, so even when its callback is entered in the ordinary allocation, no re-entry is possible from the slot of position~$2$; $s_2 = s_3 = \bot_D$ remains, and the final value is $a$.
  \item \emph{On $W^{(b)} = (2, 1, 3)$} ($H_1 = \{1, 2, 3\}$; $1 < 2$ is inverted): $\mathcal{E}_{\mathsf{cov}}(1)$ \emph{succeeds}. Recording $(\mu_1, \mu_2, \mu_3) \in \{0, 1\}^3$ ($0 =$ armed, $1 =$ fired), the scan of $(2, 1, 3)$ proceeds lexicographically as
  \[
    (0, 0, 0) \;\xrightarrow{\text{position }2}\; (0, 1, 0) \;\xrightarrow{\text{position }1}\; (1, 0, 0) \;\xrightarrow{\text{position }2}\; (1, 1, 0) \;\xrightarrow{\text{position }3}\; (1, 1, 1)
  \]
  and at this point $s_1 = s_2 = s_3 = \pi_0$, all three slots are $\mathrm{id}_\Nat$, and the output is $c(a)$. By contrast, $\mathcal{E}_{\mathsf{phys}}(1)$ \emph{fails} at $x = 1$. Re-entry at $x = 1$ assigns the map $\mathrm{const}_{v_1}$ to position~$1$ and the map $\mathrm{const}_0$ to positions~$2$ and~$3$, so the scan of $(2, 1, 3)$ hits position~$2$'s $\mathrm{const}_0$ before position~$1$'s $\mathrm{const}_{v_1}$, giving $g_1 = \mathrm{const}_0$ and the output $a$.
  \item \emph{On $W^{(c)} = (1, 2, 1, 3)$} ($H_1 = \{1, 2, 3\}$, $\mathrm{dedup}(W^{(c)}) = (1, 2, 3)$): \emph{both} $\mathcal{E}_{\mathsf{cov}}(1)$ and $\mathcal{E}_{\mathsf{phys}}(1)$ evaluate to $c(a)$.
\end{itemize}
\end{example}

\begin{example}[Testing whether two channels have the same order by re-entering at two positions]\label{ex:same-order-trace}
Let $m = 1$, $N = 3$, $\Lambda = (1, 1, 1)$, $K = 3$, and $L = 2$, and examine the pair of equations $\mathcal{E}_{\mathsf{same}}(1, 2)$ and $\mathcal{E}_{\mathsf{same}}(2, 1)$.
\begin{itemize}
  \item \emph{Different orders, $W_1 = (1, 3, 2)$ and $W_2 = (1, 2, 3)$}: In $\mathcal{E}_{\mathsf{same}}(1, 2)$, consider the case in which the outer scan along $W_2$ in state $\pi_0$ re-enters into state $\pi_1$ at $x = 2$ (carrying $v_2 = g_3(1) = 1$) and sets position~$2$ to (channel~$1$: $\mathrm{const}_1$; channel~$2$: $\mathrm{const}_0$). The scan along $W_1 = (1, 3, 2)$ in state $\pi_1$ passes position~$1$ ($\mathrm{id}_\Nat$), and \emph{before} reaching $x = 2$ (whose continuation bit is $b = 1$) meets $y = 3 > 2$. Position $y = 3$ re-enters into state $\pi_2$ and places $\mathrm{const}_1$ at $y = 3$ on channel~$2$. State $\pi_2$ now scans $W_2 = (1, 2, 3)$. At position~$1$, the frozen $g_1$ further calls the callback of $1$, but there the first element $1$ in $W_1$ returns the value passed to it, so as a function $g_1=\mathrm{id}_\Nat$. Hence the element $x = 2$ ($\mathrm{const}_0$) appearing before $y = 3$ ($\mathrm{const}_1$) determines the value $0$ of this scan. Thus $u^{(2)}_3 = \mathrm{const}_0$, so $g_2 = \mathrm{const}_0$, and the equation rejects with $a$.
  \item \emph{The same order despite duplicates and inversions of the physical order, $W_1 = (3, 1, 3, 2)$ and $W_2 = (3, 1, 2, 1)$}: Both deduplicate to $(3, 1, 2)$. When the outer scan of $\mathcal{E}_{\mathsf{same}}(1, 2)$ re-enters at $x = 1$ into state $\pi_1$, the scan along $\mathrm{dedup}(W_1) = (3, 1, 2)$ in state $\pi_1$ meets $y = 3 > 1$ before $x = 1$ (continuation bit $b = v_1$). Position $y = 3$ places the map $\mathrm{const}_b$ on channel~$2$ and re-enters into state $\pi_2$. Since $3$ comes \emph{before} $1$ in $\mathrm{dedup}(W_2) = (3, 1, 2)$ too, the scan in $\pi_2$ hits $y = 3$ ($\mathrm{const}_b$) before $x = 1$ ($\mathrm{const}_0$) and returns $b$. Position $y = 3$ therefore acts as $b \mapsto b = \mathrm{id}_\Nat$ and becomes completely invisible to the scan in $\pi_1$. The scan proceeds to $x = 1$ and returns $v_1$ ($g_1 = \mathrm{id}_\Nat$). In the same way, in both $\mathcal{E}_{\mathsf{same}}(1, 2)$ and $\mathcal{E}_{\mathsf{same}}(2, 1)$, every position evaluates to $\mathrm{id}_\Nat$, and both equations output $c(a)$.
\end{itemize}
\end{example}
\subsection{Specialization to the Case of One Additional Visit Order, and Atomic Constraints}\label{subsec:constraints}

We now specialize the general framework of multiple visit sequences of Sections~\ref{subsec:encoding-term}--\ref{subsec:structural-props} to the combinatorial structure used in the reduction of the Post correspondence problem, namely a nonempty finite labeled sequence equipped with exactly one additional linear visit order on all of its positions.

\begin{definition}[Labeled sequence with a visit order]\label{def:two-order-seq}
Fix an integer $m \ge 1$. Over $[m]$, a \emph{labeled sequence with a visit order} is a triple $\mathfrak{A} = (M, \Lambda, \prec)$ consisting of the following.
\begin{enumerate}[label=(\arabic*)]
  \item A positive integer $M \ge 1$. It determines the set of positions $[M] = \{1, \dots, M\}$ together with the physical sequence order $1 < 2 < \cdots < M$.
  \item A labeling $\Lambda : [M] \arr [m]$, which we identify with $(\Lambda(1), \dots, \Lambda(M)) \in [m]^M$.
  \item A second strict linear order $\prec \;\subseteq [M] \times [M]$ on $[M]$ (the \emph{visit order}). It lists $[M]$ as a unique permutation $p_1 \prec p_2 \prec \cdots \prec p_M$.
\end{enumerate}
\end{definition}

There are two orders carried by $\mathfrak{A} = (M, \Lambda, \prec)$, the physical order $<$ and the visit order $\prec$, but below we take $K = 3$ state branches and two channels for each order, $L = 4$ channels in total. The reason is to prevent collisions between slot assignments when a ``two-level re-entry'' such as the one seen in \textbf{(E5)} (Example~\ref{ex:same-order-trace}) is performed on the same order. First, we use three states $\pi_0, \pi_1, \pi_2$ ($K = 3$) for the outer scan (state $\pi_0$) to re-enter at position $x$ into the second-level scan (state $\pi_1$) and further at position $y > x$ into the third-level scan (state $\pi_2$), so as to examine the relative position of the two places. Suppose, for instance, that the second-level scan, following the visit order $\prec$, re-enters into the third level at each intermediate position $y > x$, and that the third level, also following the visit order $\prec$, is to decide which of $x$ and $y$ comes first in $\prec$. Then position $x$ must act on $\prec$ as a pass ($\mathrm{id}_U$) so as not to stop the second-level scan midway, while it must hold a constant marker on $\prec$ in order to tell its order relative to $y$ in the third-level scan. If there is only one channel for the visit order $\prec$, position $x$ cannot be given these two roles at the same time (in a re-entry from position $y > x$, since $x < y$, the slot of position $x$ stays frozen as it was in the second level, so it cannot be rewritten in the third level either). Likewise, for the physical order $<$ as well, if another channel is provided besides the one used for scanning, the continuation value received by the outer scan at position $x$ can be deposited as a constant function at position $x$ of that channel (with all other positions made to pass), and the deposited continuation value can be read out without interference even after the inner scan has scanned the physical-order channel with a different slot assignment. By thus duplicating each of the physical order $<$ and the visit order $\prec$ into two channels, so that $L = 4$, all slot collisions in nested scans are resolved.

Accordingly, from here to the end of Section~\ref{sec:shape}, we take $K = 3$ state branches $\{0, 1, 2\}$ and $L = 4$ channels, and we name the channels $J \coloneqq (\sfO, \sfV, \sfU, \sfR)$ (identifying $(\sfO, \sfV, \sfU, \sfR)$ with $(1, 2, 3, 4)$). Here $(\sfO, \sfR)$ are the two physical-order channels, and $(\sfV, \sfU)$ are the two visit-order channels. We also abbreviate
\[
  D \coloneqq D_3, \qquad
  C \coloneqq C_{3,4}, \qquad
  A \coloneqq A_{3,4}, \qquad
  R \coloneqq R_{3,4}, \qquad
  \tau_X(m) \coloneqq \tau_X(m, 3, 4).
\]
Each $\mathfrak{A} = (M, \Lambda, \prec)$ ($p_1 \prec \cdots \prec p_M$) determines the four-channel structure
\[
  \mathfrak{S}(\mathfrak{A}) \;\coloneqq\;
  \Bigl(M,\; \Lambda,\; \bigl((1, \dots, M),\; (p_1, \dots, p_M),\; (p_1, \dots, p_M),\; (1, \dots, M)\bigr)\Bigr)
\]
and its \emph{canonical encoding}
\begin{equation}\label{eq:canonical-term}
  T_{\mathfrak{A}} \;\coloneqq\; T^{(3)}_{\mathfrak{S}(\mathfrak{A})} \;:\; \tau_X(m).
\end{equation}

\begin{example}\label{ex:canonical-term}
Let $m = 2$, $M = 3$, $\Lambda = (2, 1, 2)$, and the visit order $2 \prec 1 \prec 3$, that is, $(p_1, p_2, p_3) = (2, 1, 3)$. Then $T_{\mathfrak{A}} : D \arr A \arr A \arr R \arr \tyo$ is
\begin{align*}
  T_{\mathfrak{A}} \;=\; \lambda d\,A_1\,A_2\,\mathit{rd}.\;
  &A_2\Bigl(d,\; \lambda s_1\,\vec{f}_1.\;
   A_1\Bigl(s_1,\; \lambda s_2\,\vec{f}_2.\;
   A_2\Bigl(s_2,\; \lambda s_3\,\vec{f}_3. \\[-2pt]
  &\quad \mathit{rd}\bigl(s_3,\;
    \lambda z.\, f_{1,\sfO}(f_{2,\sfO}(f_{3,\sfO}(z))),\;
    \lambda z.\, f_{2,\sfV}(f_{1,\sfV}(f_{3,\sfV}(z))), \\[-2pt]
  &\qquad\quad\;\; \lambda z.\, f_{2,\sfU}(f_{1,\sfU}(f_{3,\sfU}(z))),\;
    \lambda z.\, f_{1,\sfR}(f_{2,\sfR}(f_{3,\sfR}(z)))\bigr)\Bigr)\Bigr)\Bigr).
\end{align*}
\end{example}

Using Proposition~\ref{prop:structural-props}, among the four-channel encodings $T^{(3)}_{\mathfrak{S}}$ in which all four visit sequences visit every physical position, those that coincide with $T_{\mathfrak{A}}$ up to repeated occurrences can be characterized by five equations. This is the bridge used in the second stage of Section~\ref{sec:shape}.

\begin{corollary}[From four-channel structures with a common support to $T_{\mathfrak{A}}$]\label{cor:four-to-two-order}
Let $M \ge 0$, and let $\mathfrak{S} = (M, \Lambda, (W_\sfO, W_\sfV, W_\sfU, W_\sfR))$ over $[m]$ satisfy $\supp(W_\omega) = [M]$ for all $\omega \in J$. Then $T^{(3)}_{\mathfrak{S}}$ satisfies the five label-uniform pass-through equations
\[
  \mathcal{E}_{\mathsf{ne}}(\sfO),\qquad
  \mathcal{E}_{\mathsf{phys}}(\sfV, \sfO),\qquad
  \mathcal{E}_{\mathsf{phys}}(\sfV, \sfR),\qquad
  \mathcal{E}_{\mathsf{same}}(\sfO; \sfV, \sfU),\qquad
  \mathcal{E}_{\mathsf{same}}(\sfO; \sfU, \sfV)
\]
if and only if $M \ge 1$, $\mathrm{dedup}(W_\sfO) = \mathrm{dedup}(W_\sfR) = (1, \dots, M)$, and $\mathrm{dedup}(W_\sfV) = \mathrm{dedup}(W_\sfU) = (p_1, \dots, p_M)$ for a unique strict linear order $p_1 \prec \cdots \prec p_M$ on $[M]$. When these hold, we have $\mathrm{dedup}(\mathfrak{S}) = \mathfrak{S}(\mathfrak{A})$ for $\mathfrak{A} = (M, \Lambda, \prec)$.
\end{corollary}

\begin{proof}
Since $H_\sfO = H_\sfV = H_\sfU = H_\sfR = [M]$, Proposition~\ref{prop:structural-props}(1), (4), and (5) apply directly. $\mathcal{E}_{\mathsf{ne}}(\sfO)$ holds if and only if $M \ge 1$. $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfO)$ and $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfR)$ hold if and only if $\mathrm{dedup}(W_\sfO)$ and $\mathrm{dedup}(W_\sfR)$ are strictly increasing permutations of $[M]$, that is, $(1, \dots, M)$. $\mathcal{E}_{\mathsf{same}}(\sfO; \sfV, \sfU)$ and $\mathcal{E}_{\mathsf{same}}(\sfO; \sfU, \sfV)$ both hold if and only if $\mathrm{dedup}(W_\sfV) = \mathrm{dedup}(W_\sfU)$, which, when $M \ge 1$, is a unique permutation $(p_1, \dots, p_M)$ of $[M]$.
\end{proof}

Next we define the first-order constraint language used in the reduction of the Post correspondence problem (Section~\ref{sec:pcp}), consisting of five atomic order constraints on $(M, \Lambda, \prec)$. The five constraints specify the label of the first position in the visit order $\prec$; specify the pairs of labels of positions adjacent in the physical order $<$, together with a condition at the right end; require $<$ and $\prec$ to agree on a particular set of labels; and require that, in the interval obtained by cutting off the successors of a position $x$ in the visit order $\prec$ at ``the first in $\prec$ among the positions with particular labels to the right of $x$ in the physical order'', a position with a specified label (to the right of $x$ in the physical order) exists, or does not exist. We first define the syntax of these constraints and the satisfaction relation, and then show how each of them is translated into a single fifth-order equation on $T_{\mathfrak{A}}$.

\begin{definition}[Atomic order constraints $\mathrm{Constr}(m)$ and the satisfiability problem $\tols$]\label{def:2ols}
Fix an integer $m \ge 1$.
\begin{enumerate}[label=(\Roman*)]
  \item \textbf{(Syntax and well-formedness)} Over $[m]$, the set of \emph{well-formed atomic order constraints} $\mathrm{Constr}(m)$ consists of the following five tagged schemas:
  \begin{gather*}
    \mathsf{First}_{\prec}(I),\qquad
    \mathsf{Next}(A, S, e),\qquad
    \mathsf{Ord}(G), \\
    \mathsf{GapEx}(S, A, C)\;\;(A \subseteq S,\; S \cap C = \emptyset),\qquad
    \mathsf{GapEmpty}(S, A, C)\;\;(A \subseteq S,\; S \cap C = \emptyset),
  \end{gather*}
  where $I, A, S, G, C \subseteq [m]$ and $e \in \{0, 1\}$.
  \item \textbf{(Satisfaction)} Given a labeled sequence with a visit order $\mathfrak{A} = (M, \Lambda, \prec)$ over $[m]$, we define the forward-cutoff interval formula $\mathrm{Gap}_{S,C}(x, y)$ for $x, y \in [M]$ by
  \begin{equation}\label{eq:gap-witness}
    \mathrm{Gap}_{S,C}(x, y) \;\coloneqq\;
    x < y \;\land\; \Lambda(y) \in C \;\land\; x \prec y \;\land\;
    \forall t \in [M],\; \bigl((x < t \land \Lambda(t) \in S) \;\Rightarrow\; y \prec t\bigr).
  \end{equation}
  For $\varphi \in \mathrm{Constr}(m)$, the satisfaction relation $\mathfrak{A} \models \varphi$ is defined as follows.
  \begin{align*}
    \mathfrak{A} \models \mathsf{First}_{\prec}(I)
      &\;:\Longleftrightarrow\; \forall x \in [M],\; \bigl((\neg\exists z \in [M],\, z \prec x) \;\Rightarrow\; \Lambda(x) \in I\bigr), \\
    \mathfrak{A} \models \mathsf{Next}(A, S, e)
      &\;:\Longleftrightarrow\; \bigl(\forall x \in [M-1],\; (\Lambda(x) \in A \Rightarrow \Lambda(x+1) \in S)\bigr) \\
      &\qquad\qquad \land\; \bigl(\Lambda(M) \in A \Rightarrow e = 1\bigr), \\
    \mathfrak{A} \models \mathsf{Ord}(G)
      &\;:\Longleftrightarrow\; \forall x, y \in [M],\; \bigl((x < y \land \Lambda(x) \in G \land \Lambda(y) \in G) \;\Rightarrow\; x \prec y\bigr), \\
    \mathfrak{A} \models \mathsf{GapEx}(S, A, C)
      &\;:\Longleftrightarrow\; \forall x \in [M],\; \bigl(\Lambda(x) \in A \;\Rightarrow\; \exists y \in [M],\; \mathrm{Gap}_{S,C}(x, y)\bigr), \\
    \mathfrak{A} \models \mathsf{GapEmpty}(S, A, C)
      &\;:\Longleftrightarrow\; \forall x \in [M],\; \bigl(\Lambda(x) \in A \;\Rightarrow\; \neg\exists y \in [M],\; \mathrm{Gap}_{S,C}(x, y)\bigr).
  \end{align*}
  \item \textbf{(Decision problem $\tols$)} Let $\mathrm{Inst} \coloneqq \{(m, \mathcal{C}) \mid m \in \Nat_{\ge 1},\; \mathcal{C} = (\varphi_1, \dots, \varphi_k) \in \mathrm{Constr}(m)^*\}$ be the set of well-formed constraint instances. The satisfiable language $\tols \subseteq \mathrm{Inst}$ is defined by
  \[
    \bigl(m, (\varphi_1, \dots, \varphi_k)\bigr) \in \tols
    \quad :\Longleftrightarrow \quad
    \exists \mathfrak{A} = (M, \Lambda, \prec) \text{ (over $[m]$)},\;
    \forall j \in [k],\; \mathfrak{A} \models \varphi_j
  \]
\end{enumerate}
\end{definition}

\begin{remark}[Meaning of $\mathrm{Gap}_{S,C}(x, y)$, and the order induced on $S$]\label{rem:gap-meaning}
For $x \in [M]$, let $S_{>x} \coloneqq \{t \in [M] \mid x < t \land \Lambda(t) \in S\}$ be the set of positions that lie strictly to the right of $x$ in the sequence order $<$ and belong to $S$. When $S_{>x} \neq \emptyset$, let $\mathrm{cut}(x) \coloneqq \min_\prec S_{>x}$ be its least element in $\prec$. By transitivity of $\prec$, $\forall t \in S_{>x}\,(y \prec t)$ is equivalent to $y \prec \mathrm{cut}(x)$, so $\mathrm{Gap}_{S,C}(x, y)$ asserts that $y > x$ carries a label in $C$ and belongs to the open $\prec$-interval $(x, \mathrm{cut}(x))_\prec$. When $S_{>x} = \emptyset$, the universal clause holds vacuously, and $\mathrm{Gap}_{S,C}(x, y)$ asserts that $y > x$ carries a label in $C$ and satisfies $x \prec y$. Note in particular that if $\mathfrak{A} \models \mathsf{GapEx}(S, S, C)$, then for any $x < t$ with $\Lambda(x), \Lambda(t) \in S$ the witness $y$ satisfies $x \prec y \prec t$, so $\mathfrak{A} \models \mathsf{Ord}(S)$ follows automatically by transitivity of $\prec$.
\end{remark}

\begin{example}\label{ex:2ols-mini}
Let $m = 3$, $M = 4$, $\Lambda = (1, 2, 3, 3)$, and $1 \prec 3 \prec 2 \prec 4$. Since $p_1 = 1$ has $\Lambda(1) = 1$, we have $\mathfrak{A} \models \mathsf{First}_\prec(\{1, 2\})$. The adjacent transitions $1 \arr 2 \arr 3 \arr 3$ end with $\Lambda(4) = 3$ and satisfy $\mathsf{Next}(\{1, 2\}, \{1, 2, 3\}, 0)$ and $\mathsf{Next}(\{3\}, \{3\}, 1)$. Also, $3 \prec 4$ gives $\mathsf{Ord}(\{3\})$. For $S = \{1, 2\}$, position $x = 1$ has the cutoff $\mathrm{cut}(1) = 2$ and the open $\prec$-interval $(1, 2)_\prec = \{3\}$, while $x = 2$ has $S_{>2} = \emptyset$ and the successor part $\{y > 2 \mid 2 \prec y\} = \{4\}$. Since $3$ and $4$ both carry label~$3$, $\mathfrak{A} \models \mathsf{GapEx}(\{1, 2\}, \{1, 2\}, \{3\})$ holds, and if the alphabet has a fourth label~$4$ ($m = 4$), $\mathfrak{A} \models \mathsf{GapEmpty}(\{1, 2\}, \{1, 2\}, \{4\})$ holds as well (note that at $x = 2$, position $3 > 2$ has $3 \prec 2$ and therefore does \emph{not} satisfy $\mathrm{Gap}_{\{1,2\},\{3\}}(2, 3)$).
\end{example}

We translate each $\varphi \in \mathrm{Constr}(m)$ into a single fifth-order equation on $X : \tau_X(m)$,
\begin{equation}\label{eq:compiled-row}
  \mathrm{eq}_m(\varphi) \;\coloneqq\;
  \Bigl(\, X\;\pi_0\;M_{\varphi,1}\;\cdots\;M_{\varphi,m}\;M_{\mathrm{rd},\varphi} \;\stackrel{?}{\beqv}\; c(a) \,\Bigr),
\end{equation}
where we write $M_{\mathrm{pass}} \coloneqq M^{(3,4)}_{\mathrm{pass}} = \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(k, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U) : A$, and define $M_{\varphi,i} : A$ ($i \in [m]$) and $M_{\mathrm{rd},\varphi} : R$ as follows.

\begin{enumerate}[label=\textbf{(C\arabic*)}]
  \item \textbf{Minimum of the visit order, $\varphi = \mathsf{First}_\prec(I)$} (the case $\mathcal{E}_{\mathsf{first}}(\sfV, I)$ of \textbf{(E1)}):
  This tests, by a single scan without re-entry, whether the label of the first position $p_1$ in the visit order $\prec$ belongs to $I$. On the visit-order channel $\sfV$, the positions whose labels belong to $I$ are given the constant $1$ (accept, $\lambda z.\, c(a)$) and the other positions the constant $0$ (reject, $\bot_U$) (the other three channels all pass, $\mathrm{id}_U$), and the reader scans $w_\sfV(a)$ with terminal value $0$. The scan stops immediately at the head $p_1$ of $\prec$ and returns that constant, so the answer is $1$ only when the label of $p_1$ belongs to $I$.
  \begin{align*}
    M_{\varphi, i} &\coloneqq \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\; \mathrm{id}_U,\; F_i,\; \mathrm{id}_U,\; \mathrm{id}_U\bigr), \qquad
    F_i \coloneqq
    \begin{cases}
      \lambda z : \tyo.\, c(a) & (i \in I), \\
      \bot_U & (i \notin I),
    \end{cases} \\
    M_{\mathrm{rd},\varphi} &\coloneqq \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfV(a).
  \end{align*}

  \item \textbf{Sequence successor and right-end check, $\varphi = \mathsf{Next}(A, S, e)$}:
  This tests that, for every position $x < M$ whose label belongs to $A$, the label of position $x + 1$, the right neighbor in the physical order, belongs to $S$, and that $e = 1$ when the label of the rightmost position $M$ belongs to $A$. The outer scan in state $\pi_0$ scans $w_\sfV(c(a))$ with terminal value $1$ (going around all positions); it makes the positions whose labels do not belong to $A$ pass, and at each position $x$ belonging to $A$ it deposits the outer continuation value on channel $\sfR$ at position $x$ as a constant map ($\lambda u.\, x$) and then re-enters into state $\pi_1$ (since the $\sfR$-slots of all other positions pass, from then on $w_\sfR(a)$ always returns this continuation value). The inner scan in state $\pi_1$ scans the physical-order channel $\sfO$, with terminal value the deposited continuation value $w_\sfR(a)$ if $e = 1$, and $0$ (the term $a$) if $e = 0$. The slots of channel $\sfO$ pass at ``left of $x$'' (because in state $\pi_0$ both $k\,y\,(\dots)\,y$ and $k\,y\,a\,y$ return their argument $y$ with index 0 unchanged) and also at ``$x$ itself'' (by the $\mathrm{id}_U$ that the re-entry puts there), and at the positions ``right of $x$'' they are the constant $0$ (reject) if the label does not belong to $S$, and a constant map that re-enters into state $\pi_2$ and returns the deposited continuation value $w_\sfR(a)$ if it belongs to $S$. Hence, following $\sfO$ in the physical order $1, 2, \dots, M$, the scan passes $1, \dots, x$ and always stops at the immediately following position $x + 1$, where it decides whether the label belongs to $S$ (when $x = M$, there is no right neighbor, so the terminal value decides whether $e = 1$), and only when the condition is satisfied at every $x$ is the answer $1$.
  \begin{align*}
    M_{\varphi, i} &\coloneqq \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\; F_{\sfO, i},\; F_{\sfV, i},\; \mathrm{id}_U,\; \mathrm{id}_U\bigr), \\
    F_{\sfO, i} &\coloneqq
    \begin{cases}
      \lambda y : \tyo.\; k\,y\,\bigl(\mathit{cb}(\kappa_2(k), \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U)\bigr)\,y & (i \in S), \\
      \lambda y : \tyo.\; k\,y\,a\,y & (i \notin S),
    \end{cases} \\
    F_{\sfV, i} &\coloneqq
    \begin{cases}
      \lambda x : \tyo.\; \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U, \lambda u : \tyo.\, x\bigr) & (i \in A), \\
      \mathrm{id}_U & (i \notin A),
    \end{cases} \\
    M_{\mathrm{rd},\varphi} &\coloneqq
    \begin{cases}
      \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfV(c(a))\bigr)\,\bigl(w_\sfO(w_\sfR(a))\bigr)\,\bigl(w_\sfR(a)\bigr) & (e = 1), \\
      \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfV(c(a))\bigr)\,\bigl(w_\sfO(a)\bigr)\,\bigl(w_\sfR(a)\bigr) & (e = 0).
    \end{cases}
  \end{align*}

  \item \textbf{Order preservation within a group, $\varphi = \mathsf{Ord}(G)$} (the case $\mathcal{E}_{\mathsf{phys}}(\sfO, \sfV; G)$ of \textbf{(E4)}):
  This tests, by the two-channel form of \textbf{(E4)}, whether among the positions whose labels belong to $G$ the physical order $<$ and the visit order $\prec$ agree (whether, within $G$, all $x < y$ satisfy $x \prec y$). The outer scan in state $\pi_0$ scans the physical-order $w_\sfO(c(a))$ with terminal value $1$, makes the positions outside $G$ pass, and at each position $x$ belonging to $G$ re-enters into state $\pi_1$. The inner scan in state $\pi_1$ scans the visit-order $w_\sfV(a)$ with terminal value $0$; on channel $\sfV$, the positions outside $G$ and the positions ``left of $x$'' in $G$ pass, ``$x$ itself'' is the outer continuation value (yes), and the positions ``right of $x$'' in $G$ are the constant $0$ (reject, no). Hence only when every pair $x < y$ within $G$ has $x$ before $y$ in the visit order $\prec$ does no inner scan hit the constant $0$ first, and then the answer is $1$.
  \begin{align*}
    M_{\varphi, i} &\coloneqq
    \begin{cases}
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\; F_\sfO,\; \lambda z : \tyo.\, k\,z\,a\,z,\; \mathrm{id}_U,\; \mathrm{id}_U\bigr) & (i \in G), \\
      M_{\mathrm{pass}} & (i \notin G),
    \end{cases} \\
    F_\sfO &\coloneqq \lambda x : \tyo.\; \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \lambda u : \tyo.\, x, \mathrm{id}_U, \mathrm{id}_U\bigr), \\
    M_{\mathrm{rd},\varphi} &\coloneqq \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfO(c(a))\bigr)\,\bigl(w_\sfV(a)\bigr)\,a.
  \end{align*}

  \item \textbf{Existence in a forward-cutoff interval, $\varphi = \mathsf{GapEx}(S, A, C)$ ($A \subseteq S,\; S \cap C = \emptyset$)}:
  This tests, by a three-level scan, whether for every position $x$ whose label belongs to $A$ there exists a witness $y$ for $\mathrm{Gap}_{S,C}(x, y)$---that is, a position to the right of $x$ in the physical order ($y > x$) with label in $C$ which comes after $x$ in the visit order $\prec$ and which appears before ``$\mathrm{cut}(x)$, the first in $\prec$ among the positions to the right of $x$ that belong to $S$ (the cutoff wall)''. The first level (state $\pi_0$) scans the physical-order $w_\sfO(c(a))$ with terminal value $1$ (in state $\pi_0$ all of $\sfR$ passes, so $w_\sfR(w_\sfO(c(a)))$ equals $w_\sfO(c(a))$), makes the positions outside $A$ pass, and at each position $x$ belonging to $A$ places the outer continuation value in the $\sfU$-slot (and the $\sfR$-slot) at position $x$ and re-enters into state $\pi_1$. The second level (state $\pi_1$, re-entry from position $x$) scans the visit-order $w_\sfV(a)$ with terminal value $0$ (reaching the end without finding a witness means rejection). On channel $\sfV$, the positions ``left of $x$'', ``$x$ itself'', and the positions outside $S \cup C$ all pass. On the other hand, the positions ``right of $x$'' belonging to $S$ are the constant $0$ (walls), and if the scan hits the first wall $\mathrm{cut}(x)$ before a witness, it returns $0$ on the spot and rejects. When a position $y > x$ ``right of $x$'' belonging to $C$ is met, the scan further re-enters at position $y$ into state $\pi_2$ in order to tell whether this $y$ comes before $x$ in $\prec$ ($y \prec x$, outside the interval) or after it ($x \prec y$, inside the interval). The third level (state $\pi_2$, re-entry from position $y > x$) places the second-level continuation value $b$ in the $\sfU$-slot at position $y$, and scans the other visit-order channel, $w_\sfU(a)$. On $\sfU$ the only non-passing places are two, position $x$ (the first-level continuation value) and position $y$ (the second-level continuation value $b$), so if $y \prec x$, $y$ appears first and returns $b$ (and $y$ passes in the second level and is ignored), and if $x \prec y$, $x$ appears first and returns the first-level continuation value (a witness has been found, and the check of position $x$ succeeds there). Hence, only when such a witness $y$ appears before the first wall (or the end) at every position $x$ with label in $A$ is the overall answer $1$.
  \begin{align*}
    M_{\varphi, i} &\coloneqq \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\; F_{\sfO, i},\; F_{\sfV, i},\; \mathrm{id}_U,\; \mathrm{id}_U\bigr), \\
    F_{\sfO, i} &\coloneqq
    \begin{cases}
      \lambda x : \tyo.\; \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \mathrm{id}_U, \lambda u : \tyo.\, x, \lambda u : \tyo.\, x\bigr) & (i \in A), \\
      \mathrm{id}_U & (i \notin A),
    \end{cases} \\
    F_{\sfV, i} &\coloneqq
    \begin{cases}
      \lambda z : \tyo.\; k\,z\,a\,z & (i \in S), \\
      \lambda b : \tyo.\; k\,b\,\bigl(\mathit{cb}(\kappa_2(k), \mathrm{id}_U, \mathrm{id}_U, \lambda u : \tyo.\, b, \mathrm{id}_U)\bigr)\,b & (i \in C), \\
      \mathrm{id}_U & (i \notin S \cup C),
    \end{cases} \\
    M_{\mathrm{rd},\varphi} &\coloneqq \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfR(w_\sfO(c(a)))\bigr)\,\bigl(w_\sfV(a)\bigr)\,\bigl(w_\sfU(a)\bigr).
  \end{align*}

  \item \textbf{Emptiness of a forward-cutoff interval, $\varphi = \mathsf{GapEmpty}(S, A, C)$ ($A \subseteq S,\; S \cap C = \emptyset$)}:
  This tests, by a three-level scan in which the roles of acceptance and rejection of \textbf{(C4)} are reversed, that for every position $x$ whose label belongs to $A$, the above forward-cutoff interval contains no position $y > x$ ``right of $x$'' with label in $C$. The first level (state $\pi_0$) scans $w_\sfO(c(a))$ with terminal value $1$, and at each position $x$ belonging to $A$ it now places the constant $0$ ($\bot_U$, a reject marker) in the $\sfU$-slot at position $x$, deposits the outer continuation value at position $x$ in the $\sfR$-slot ($\lambda u.\, x$), and re-enters into state $\pi_1$. The second level (state $\pi_1$, re-entry from position $x$), taking as terminal value the ``deposited continuation value'' $w_\sfR(a)$, scans the visit-order $w_\sfV(w_\sfR(a))$ (if it runs to the end with neither a wall nor a forbidden position, it returns the continuation value and succeeds). On channel $\sfV$, the positions ``left of $x$'', ``$x$ itself'', and the positions outside $S \cup C$ pass. When a position $y > x$ ``right of $x$'' belonging to $C$ is met, the scan re-enters into state $\pi_2$ as in \textbf{(C4)} and scans $w_\sfU(a)$, but since the $\sfU$-slot at position $x$ is the constant $0$, if $y \prec x$ (before the interval) the position passes and is ignored, and if $x \prec y$ (inside the interval) the constant $0$ is returned and the check rejects on the spot. On the other hand, when a position $t > x$ ``right of $x$'' belonging to $S$ (a wall) is met, everything beyond it is outside the interval, so we want to return the deposited continuation value immediately and succeed. Therefore, on re-entering from position $t > x$ into state $\pi_0$ with all slots passing, channel $\sfR$ retains only the constant map of the continuation value deposited at position $x$ (which is frozen since $x < t$) and passes, so the reader $w_\sfR(w_\sfO(c(a)))$ of state $\pi_0$ returns the deposited continuation value unchanged regardless of the value of $w_\sfO(c(a))$. In this way, only when, at every position $x$ with label in $A$, no position $y > x$ of $C$ inside the interval appears before the first wall (or the end) is reached, is the overall answer $1$.
  \begin{align*}
    M_{\varphi, i} &\coloneqq \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\; F_{\sfO, i},\; F_{\sfV, i},\; \mathrm{id}_U,\; \mathrm{id}_U\bigr), \\
    F_{\sfO, i} &\coloneqq
    \begin{cases}
      \lambda x : \tyo.\; \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \mathrm{id}_U, \bot_U, \lambda u : \tyo.\, x\bigr) & (i \in A), \\
      \mathrm{id}_U & (i \notin A),
    \end{cases} \\
    F_{\sfV, i} &\coloneqq
    \begin{cases}
      \lambda z : \tyo.\; k\,z\,\bigl(\mathit{cb}(\kappa_0(k), \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U)\bigr)\,z & (i \in S), \\
      \lambda b : \tyo.\; k\,b\,\bigl(\mathit{cb}(\kappa_2(k), \mathrm{id}_U, \mathrm{id}_U, \lambda u : \tyo.\, b, \mathrm{id}_U)\bigr)\,b & (i \in C), \\
      \mathrm{id}_U & (i \notin S \cup C),
    \end{cases} \\
    M_{\mathrm{rd},\varphi} &\coloneqq \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfR(w_\sfO(c(a)))\bigr)\,\bigl(w_\sfV(w_\sfR(a))\bigr)\,\bigl(w_\sfU(a)\bigr).
  \end{align*}
\end{enumerate}
(In \textbf{(C4)} and \textbf{(C5)}, $S \cap C = \emptyset$ ensures that the three cases of $F_{\sfV, i}$ are mutually exclusive.)

\begin{proposition}[Exact translation into a single equation on $T_{\mathfrak{A}}$]\label{prop:constraint-compile}
For every $m \ge 1$, every well-formed constraint $\varphi \in \mathrm{Constr}(m)$, and every labeled sequence with a visit order $\mathfrak{A} = (M, \Lambda, \prec)$ over $[m]$, the tuple $(\pi_0, M_{\varphi,1}, \dots, M_{\varphi,m}, M_{\mathrm{rd},\varphi})$ of~\eqref{eq:compiled-row} is a pass-through query, and
\[
  \vdash T_{\mathfrak{A}}\,\pi_0\,M_{\varphi,1}\,\cdots\,M_{\varphi,m}\,M_{\mathrm{rd},\varphi} \;\beqv\; c(a) \;:\; \tyo
  \quad \Longleftrightarrow \quad
  \mathfrak{A} \models \varphi.
\]
\end{proposition}

\begin{proof}
The allocators of \textbf{(C1)}--\textbf{(C5)} are all pass-through. Since $T_{\mathfrak{A}} = T^{(3)}_{\mathfrak{S}(\mathfrak{A})}$ satisfies $M \ge 1$, $H_\sfO = H_\sfV = H_\sfU = H_\sfR = [M]$, ${\prec_{W_\sfO}} = {\prec_{W_\sfR}} = {<}$, and ${\prec_{W_\sfV}} = {\prec_{W_\sfU}} = {\prec}$, the cases \textbf{(C1)} ($\mathsf{First}_\prec(I) = \mathcal{E}_{\mathsf{first}}(\sfV, I)$) and \textbf{(C3)} ($\mathsf{Ord}(G) = \mathcal{E}_{\mathsf{phys}}(\sfO, \sfV; G)$) are direct instances of Proposition~\ref{prop:structural-props}(1) and (4). For the remaining cases we write $V(\varphi) \coloneqq \sem{T_{\mathfrak{A}}\,\pi_0\,M_{\varphi,1}\cdots M_{\varphi,m}\,M_{\mathrm{rd},\varphi}} \in \Nat$ (by Lemma~\ref{lem:ground-completeness}, the equation holds if and only if $V(\varphi) = 1$) and apply Lemma~\ref{lem:scan-and-reentry}(1) and Lemma~\ref{lem:first-occ-collapse}(2). The maps composed by the reader below are all simple.
\begin{itemize}
  \item \textbf{(C2) $\mathsf{Next}(A, S, e)$}: In state $\pi_0$, $V(\varphi) = (g_{p_1} \circ \cdots \circ g_{p_M})(1)$, and if $\Lambda(x) \notin A$, then $g_x = \mathrm{id}_\Nat$. For each $x$ with $\Lambda(x) \in A$ and any $v_x \in \Nat$, $g_x(v_x)$ re-enters at $x$ in state $\pi_1$, sets $f'_{x,\sfR} = \mathrm{const}_{v_x}$ (all other positions carry on $\sfR$ the map $\mathrm{id}_\Nat$, so $w_\sfR(0) = v_x$), and evaluates $(u^{(x)}_1 \circ \cdots \circ u^{(x)}_M)(e \cdot v_x)$. Here $u^{(x)}_h = \mathrm{id}_\Nat$ for $1 \le h \le x$, and for $h > x$, $u^{(x)}_h = \mathrm{const}_0$ if $\Lambda(h) \notin S$, and $u^{(x)}_h = \mathrm{const}_{v_x}$ if $\Lambda(h) \in S$ (by the re-entry into $\pi_2$, which reads $w_\sfR(0) = v_x$). Hence $g_M(v_M) = e \cdot v_M$ when $\Lambda(M)\in A$, and when $\Lambda(x)\in A$ and $x<M$, the scan stops at $h=x+1$, giving $g_x = \mathrm{id}_\Nat$ if $\Lambda(x+1) \in S$, and $g_x = \mathrm{const}_0$ otherwise. Therefore $V(\varphi) = 1 \iff \forall x \in [M],\, g_x = \mathrm{id}_\Nat \iff \mathfrak{A} \models \mathsf{Next}(A, S, e)$.
  \item \textbf{(C4) $\mathsf{GapEx}(S, A, C)$ and (C5) $\mathsf{GapEmpty}(S, A, C)$}: In state $\pi_0$, every position carries on $\sfR$ the map $\mathrm{id}_\Nat$, so $V(\varphi) = (g_1 \circ \cdots \circ g_M)(1)$, and if $\Lambda(x) \notin A$, then $g_x = \mathrm{id}_\Nat$. For $\Lambda(x) \in A$, $g_x(v_x)$ re-enters at $x$ in state $\pi_1$ (setting $f'_{x,\sfR} = \mathrm{const}_{v_x}$, and $f'_{x,\sfU} = \mathrm{const}_{v_x}$ in $\mathsf{GapEx}$, while $f'_{x,\sfU} = \mathrm{const}_0$ in $\mathsf{GapEmpty}$) and evaluates $(u^{(x)}_{p_1} \circ \cdots \circ u^{(x)}_{p_M})(b_{\mathrm{end}})$. Here $b_{\mathrm{end}} = 0$ in $\mathsf{GapEx}$, and $b_{\mathrm{end}} = w_\sfR(0) = v_x$ in $\mathsf{GapEmpty}$.
  \begin{itemize}
    \item If $1 \le h \le x$ or $\Lambda(h) \notin S \cup C$, then $u^{(x)}_h = \mathrm{id}_\Nat$.
    \item For $t \in S_{>x} \coloneqq \{t > x \mid \Lambda(t) \in S\}$: $u^{(x)}_t = \mathrm{const}_0$ in $\mathsf{GapEx}$. In $\mathsf{GapEmpty}$, the re-entry at $t > x$ into $\pi_0$ keeps $f'_{x,\sfR} = \mathrm{const}_{v_x}$, and the other $\sfR$-slots, both the frozen ones and the re-distributed ones, are identities. Hence $w_\sfR=\mathrm{const}_{v_x}$, and regardless of the value of $w_\sfO(1)$ it returns $w_\sfR(w_\sfO(1))=v_x$, so $u^{(x)}_t = \mathrm{const}_{v_x}$.
    \item For $y \in C_x \coloneqq \{y > x \mid \Lambda(y) \in C\}$, $u^{(x)}_y(b)$ re-enters at $y$ in state $\pi_2$, sets $f''_{y,\sfU} = \mathrm{const}_b$, and evaluates $w_\sfU(0)$. Here the only non-identities on $\sfU$ are $x$ and $y$. If $y \prec x$, then $y$ comes before $x$, and $u^{(x)}_y = \mathrm{id}_\Nat$. If $x \prec y$, then $x$ comes before $y$, and $u^{(x)}_y = \mathrm{const}_{v_x}$ in $\mathsf{GapEx}$, while $u^{(x)}_y = \mathrm{const}_0$ in $\mathsf{GapEmpty}$.
  \end{itemize}
  Hence $\{s \in [M] \mid u^{(x)}_s \neq \mathrm{id}_\Nat\} = S_{>x} \sqcup C^+_x$, where $C^+_x \coloneqq \{y > x \mid \Lambda(y) \in C \land x \prec y\}$. That some element of $C^+_x$ comes before all elements of $S_{>x}$ in $\prec$ (that is, $\exists y \in [M],\, \mathrm{Gap}_{S,C}(x, y)$) is equivalent to $g_x = \mathrm{id}_\Nat$ in $\mathsf{GapEx}$ (otherwise $\mathrm{const}_0$), and to $g_x = \mathrm{const}_0$ in $\mathsf{GapEmpty}$ (otherwise $\mathrm{id}_\Nat$). In both cases, $V(\varphi) = 1 \iff \forall x \in [M],\, g_x = \mathrm{id}_\Nat \iff \mathfrak{A} \models \varphi$.\qedhere
\end{itemize}
\end{proof}
\section{Restricting Solutions to the Canonical Form}\label{sec:shape}

Proposition~\ref{prop:constraint-compile} shows that the canonical term $T_{\mathfrak{A}}$ satisfies $\mathrm{eq}_m(\varphi)$ if and only if $\mathfrak{A} \models \varphi$. To turn this translation into a sound reduction to fifth-order matching, it suffices that for every closed solution $T$ there exists a structure $\mathfrak{A}$ such that $T$ returns the same value as the canonical term $T_{\mathfrak{A}}$ on each translated equation. In this section we give a fixed system $\mathcal{E}_{\mathrm{base}}(m)$ of 32 equations that pass the same term to every label argument (label-uniform equations), and show that every closed fifth-order candidate $\vdash T : \tau_X(m)$ satisfying it agrees with $T_{\mathfrak{A}}$ on all pass-through two-valued queries for some $\mathfrak{A} = (M, \Lambda, \prec)$.

\subsection{Two-Valued Evaluation}\label{subsec:two-valued}

In Section~\ref{sec:encoding} we evaluated equations on $T^{(K)}_{\mathfrak{S}}$ in the $\Nat$-semantics. To handle arbitrary candidate solutions, we now use the fact that the arguments of the equations are built from the two target constants $\underline{0} = a$ and $\underline{1} = c(a)$.

A typed $\Sigma_1$-term $\Gamma \vdash M : \tau$ is \emph{two-valued} if it is generated from variables, $\lambda$-abstraction, application, and the two closed ground constants $a : \tyo$ and $c(a) : \tyo$ (that is, $c$ occurs only in the form of being applied directly to $a$). Every pure $\lambda$-term is two-valued; in particular, every $T^{(K)}_{\mathfrak{S}}$ of~\eqref{eq:chain-term} is two-valued.

Let $(\{0, 1\}, \le)$ be the two-element lattice with $0 < 1$, and define the \emph{monotone two-valued hierarchy} $\mathcal{M}_{01}(\tau)$ inductively by
\[
  \mathcal{M}_{01}(\tyo) \coloneqq \{0, 1\}, \qquad
  \mathcal{M}_{01}(\tau \arr \sigma) \coloneqq \bigl\{\, f : \mathcal{M}_{01}(\tau) \arr \mathcal{M}_{01}(\sigma) \;\bigm|\; \forall x \le y,\; f(x) \le f(y) \,\bigr\},
\]
ordered pointwise by $f \le g :\iff \forall x,\, f(x) \le g(x)$. Interpreting $\sem{a}_{01} \coloneqq 0$ and $\sem{c(a)}_{01} \coloneqq 1$, every two-valued term $\Gamma \vdash M : \tau$ and every $\mathcal{M}_{01}$-environment $\xi$ are assigned a denotation $\sem{M}_{01,\xi} \in \mathcal{M}_{01}(\tau)$ (when $M$ is closed, we write $\sem{M}_{01}$). The crucial point is that at the unary slot type $U = \tyo \arr \tyo$ there are \emph{only three} monotone functions from $\{0, 1\}$ to $\{0, 1\}$:
\[
  \mathcal{M}_{01}(U) \;=\; \bigl\{\, \mathrm{id}_{01},\;\; \mathrm{const}_0,\;\; \mathrm{const}_1 \,\bigr\},
\]
where $\mathrm{id}_{01}(b) = b$ (\emph{pass / continue}), $\mathrm{const}_0(b) = 0$ (\emph{reject}), and $\mathrm{const}_1(b) = 1$ (\emph{accept}).
\begin{lemma}[Agreement of the $\mathcal{M}_{01}$-semantics and the $\Nat$-semantics on two-valued terms]\label{lem:two-valued-lr}
Define the logical relation $R^{01}_\tau \subseteq \mathcal{M}_{01}(\tau) \times \mathcal{M}(\tau)$ by $(b, n) \in R^{01}_\tyo :\iff b = n$ at ground type and by $(f, g) \in R^{01}_{\tau \arr \sigma} :\iff \forall (x, y) \in R^{01}_\tau,\, (f(x), g(y)) \in R^{01}_\sigma$ at arrow types. Then $(\sem{M}_{01}, \sem{M}) \in R^{01}_\tau$ for every closed two-valued term $\vdash M : \tau$. In particular, $\sem{M} = \sem{M}_{01} \in \{0, 1\}$ for every closed two-valued ground term $\vdash M : \tyo$, and therefore $\vdash M \beqv c(a) : \tyo \iff \sem{M}_{01} = 1$.
\end{lemma}

\begin{proof}
By structural induction on the generation of a two-valued term $\Gamma \vdash M : \tau$ (variables, $\lambda$-abstraction, application, and the ground constants $a$ and $c(a)$), we verify the following two facts simultaneously: (i) $\xi \mapsto \sem{M}_{01,\xi} \in \mathcal{M}_{01}(\tau)$ is well defined and monotone in $\xi$; (ii) if $(\xi(x), \rho(x)) \in R^{01}_\sigma$ for all $(x : \sigma) \in \Gamma$, then $(\sem{M}_{01,\xi}, \sem{M}_\rho) \in R^{01}_\tau$. For $a$ and $c(a)$, $(0, 0) \in R^{01}_\tyo$ and $(1, 1) \in R^{01}_\tyo$ hold directly. For variables, application, and abstraction, the claims follow immediately from pointwise monotonicity and the definition of $R^{01}_{\tau \arr \sigma}$. Taking $\Gamma = \emptyset$ and applying Lemma~\ref{lem:ground-completeness} yields the claim.
\end{proof}

A pass-through query (Section~\ref{subsec:evaluation}) consisting of closed two-valued terms is called a \emph{pass-through two-valued query}. As can be seen from the syntax, the arguments of \textbf{(E1)}--\textbf{(E5)} and \textbf{(C1)}--\textbf{(C5)} of Section~\ref{sec:encoding} are all two-valued terms, and \textbf{(E1)}, \textbf{(E3)}--\textbf{(E5)}, and \textbf{(C1)}--\textbf{(C5)} are pass-through two-valued queries.

Every map in $\mathcal{M}_{01}(U) = \{\mathrm{id}_{01}, \mathrm{const}_0, \mathrm{const}_1\}$ is an identity map or a constant map, so on two-valued arguments duplicates within visit sequences always collapse.

\begin{lemma}[Invariance under duplicates on two-valued arguments]\label{lem:dup-invariance}
For any $\mathfrak{S} = (N, \Lambda, (W_1, \dots, W_L))$ and $K \ge 1$, and for every tuple of closed two-valued arguments $\vec{M}$ (whether head-calling or not), we \emph{always} have
\[
  \sem{T^{(K)}_{\mathfrak{S}}\,\vec{M}} \;=\; \sem{T^{(K)}_{\mathrm{dedup}(\mathfrak{S})}\,\vec{M}}
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:first-occ-collapse}(1), in $\mathcal{M}_{01}$ the channel terms $\widetilde{G}_{\omega, W_\omega}$ and $\widetilde{G}_{\omega, \mathrm{dedup}(W_\omega)}$ have exactly the same denotation under any assignment of elements of $\mathcal{M}_{01}$ to $\vec{f}_1, \dots, \vec{f}_N$. Since $T^{(K)}_{\mathfrak{S}}$ and $T^{(K)}_{\mathrm{dedup}(\mathfrak{S})}$ share the identical outer spine $A_{\ell_1}\cdots A_{\ell_N}$, compositionality of the semantics gives $\sem{T^{(K)}_{\mathfrak{S}}}_{01} = \sem{T^{(K)}_{\mathrm{dedup}(\mathfrak{S})}}_{01}$. By Lemma~\ref{lem:two-valued-lr}, this equality transfers to $\sem{\cdot}$ on closed two-valued tuples $\vec{M}$.
\end{proof}

\begin{remark}[What two-valued queries can observe]\label{rem:two-valued-granularity}
Every map in $\mathcal{M}_{01}(U) = \{\mathrm{id}_{01},\allowbreak \mathrm{const}_0,\allowbreak \mathrm{const}_1\}$ is idempotent ($g \circ g = g$), so there is \emph{no} two-valued equation that can distinguish whether a position appears once or many times in $W_\omega$. $T^{(K)}_{\mathfrak{S}}$ and $T^{(K)}_{\mathrm{dedup}(\mathfrak{S})}$ agree on every two-valued input (Lemma~\ref{lem:dup-invariance}). Conversely, repeated occurrences never interfere with two-valued queries; what matters for each channel $\omega \in [L]$ is only its support $H_\omega = \supp(W_\omega) \subseteq [N]$ and the strict linear order $\prec_{W_\omega}$ of first occurrence on $H_\omega$.
\end{remark}

\subsection{Statement of the Shape-Restriction Theorem}\label{subsec:shape-thm}

\begin{theorem}[Reduction of arbitrary solutions to $T_{\mathfrak{A}}$ by 32 base equations]\label{thm:base-extraction}
For each integer $m \ge 1$, there exists an explicit list $\mathcal{E}_{\mathrm{base}}(m)$ of 32 fifth-order equations on $\tau_X(m)$ over $\Sigma_1 = \{a, c\}$ with closed arguments and right-hand sides in $\{a, c(a)\}$ (the first equation having right-hand side $a$ and the remaining 31 having right-hand side $c(a)$) such that the following hold.
\begin{enumerate}[label=(\Alph*)]
  \item \textbf{(Soundness)} If a closed term $\vdash T : \tau_X(m)$ satisfies all 32 equations of $\mathcal{E}_{\mathrm{base}}(m)$, then there exists a labeled sequence with a visit order $\mathfrak{A} = (M, \Lambda, \prec)$ over $[m]$ such that, for \emph{every} pass-through two-valued query $\vec{M} = (M_{\mathrm{root}} : D,\; M_1, \dots, M_m : A,\; M_{\mathrm{rd}} : R)$,
  \[
    \sem{T\,M_{\mathrm{root}}\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}}}
    \;=\;
    \sem{T_{\mathfrak{A}}\,M_{\mathrm{root}}\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}}}
  \]
  (equivalently, by Lemma~\ref{lem:ground-completeness}, $\vdash T\,M_{\mathrm{root}}\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}} \beqv T_{\mathfrak{A}}\,M_{\mathrm{root}}\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}} : \tyo$ holds).
  \item \textbf{(Completeness)} Conversely, for a labeled sequence with a visit order $\mathfrak{A} = (M, \Lambda, \prec)$ over $[m]$, the canonical closed term $\vdash T_{\mathfrak{A}} : \tau_X(m)$ of~\eqref{eq:canonical-term} always satisfies all 32 equations of $\mathcal{E}_{\mathrm{base}}(m)$.
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:base-extraction} with Proposition~\ref{prop:constraint-compile} immediately yields the reduction from $\tols$ to fifth-order matching.

\begin{theorem}[Many-one reduction from $\tols$ to fifth-order $\beta\eta$-matching]\label{thm:2ols-to-matching}
Map each well-formed constraint instance $\mathcal{I} = \bigl(m, (\varphi_1, \dots, \varphi_k)\bigr) \in \mathrm{Inst}$ ($m \ge 1,\; k \ge 0$) to the fifth-order matching instance over $\Sigma_1$ consisting of $32 + k$ equations
\[
  \Psi(\mathcal{I}) \;\coloneqq\;
  \Bigl(\, \tau_X(m),\;\; \mathcal{E}_{\mathrm{base}}(m) \;\mathbin{+\!\!+}\; \bigl(\mathrm{eq}_m(\varphi_1), \dots, \mathrm{eq}_m(\varphi_k)\bigr) \,\Bigr)
\]
This computable function $\Psi$ satisfies
\[
  \mathcal{I} \in \tols \quad \Longleftrightarrow \quad \Psi(\mathcal{I}) \text{ has a closed solution.}
\]
\end{theorem}

\begin{proof}
($\Leftarrow$) If $\vdash T : \tau_X(m)$ solves $\Psi(\mathcal{I})$, then $T$ satisfies $\mathcal{E}_{\mathrm{base}}(m)$, so Theorem~\ref{thm:base-extraction}(A) yields a labeled sequence with a visit order $\mathfrak{A}$ over $[m]$ agreeing with $T$ on all pass-through two-valued queries. Since each $\mathrm{eq}_m(\varphi_j)$ ($j \in [k]$) is a pass-through two-valued query (Proposition~\ref{prop:constraint-compile} and Section~\ref{subsec:two-valued}), $T_{\mathfrak{A}}$ also satisfies $\mathrm{eq}_m(\varphi_j)$. Hence $\mathfrak{A} \models \varphi_j$ for all $j \in [k]$, and $\mathcal{I} \in \tols$.

($\Rightarrow$) If $\mathfrak{A}$ over $[m]$ satisfies $\varphi_1, \dots, \varphi_k$, then $\vdash T_{\mathfrak{A}} : \tau_X(m)$ satisfies $\mathcal{E}_{\mathrm{base}}(m)$ by Theorem~\ref{thm:base-extraction}(B), and satisfies $\mathrm{eq}_m(\varphi_1), \dots, \mathrm{eq}_m(\varphi_k)$ by Proposition~\ref{prop:constraint-compile}.
\end{proof}

\begin{remark}[Why syntactic equality $T =_\alpha T_{\mathfrak{A}}$ cannot be forced, and how a two-stage calibration overcomes this]\label{rem:why-not-syntactic}
Over the unary signature $\Sigma_1 = \{a, c\}$, equations with right-hand sides in $\{a, c(a)\}$ depend only on the truncated three-element domain $\mathcal{O} = \{0, 1, 2^+\}$ (see the proof of Proposition~\ref{prop:boundaries}(ii)). Consequently, no finite number of equations can force $T$ to be syntactically equal to $T_{\mathfrak{A}}$. (i) $T$ may contain outer or nested \emph{inactive} allocator calls whose bound variables never affect the output. (ii) $T$ may apply the same slot variable several times within a channel composition, as in $f_{h,\omega}(f_{h,\omega}(z))$ (if we restrict to denotations of closed unary functions $g$ over $\Sigma_1$, then the inequality $g(g(z))\ne g(z)$ holds in $\mathcal O$ only when $g$ is the denotation $\widehat c$ of $c$ and $z=0$).

Below, we call a fixed system of equations that brings the shape of an arbitrary solution into line with the canonical form a \emph{calibration}. Our calibration $\mathcal{E}_{\mathrm{base}}(m)$ resolves both problems in two stages.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Stage~1 (the first 27 equations, using the $\Nat$-values $0, 1, \ge 2$)}: Using equations of the form $c(E) \beqv c(a)$ (which force $\sem{E} = 0$, ruling out any extra $c$ and any contribution other than $0$) together with $E \beqv c(a)$ ($\sem{E} = 1$), we extract an outer callback spine of length $N \ge 0$ (Lemma~\ref{lem:physical-prefix}); we force each channel term $G_\omega$ to denote, in every head-calling environment, the same function as a composition of outer $\omega$-slot variables over a \emph{common} subset $H = \{h_1 < \cdots < h_M\} \subseteq [N]$ of active sites (Lemma~\ref{lem:stable-common-support}); and we force the state arguments along $H$ to form an unbroken state-forwarding chain $d \mapsto s_{h_1} \mapsto \cdots \mapsto s_{h_M} \mapsto \mathit{St}_{\mathrm{rd}}$ across all three state branches (Lemma~\ref{lem:state-chain-and-coverage}). After these 27 equations, $T$ already agrees on \emph{all} pass-through $\Nat$-inputs with $T^{(3)}_{\mathfrak{S}}$, the general multi-sequence encoding of Section~\ref{subsec:encoding-term} for a structure $\mathfrak{S} = (M, \Lambda, (W_\sfO, W_\sfV, W_\sfU, W_\sfR))$ satisfying $\supp(W_\omega) = [M]$ ($\omega \in J$). Here $W_\omega \in [M]^*$ may still contain repeated occurrences and arbitrary orderings.
  \item \emph{Stage~2 (collapse of duplicates on two-valued inputs, and the 5 structural equations of Corollary~\ref{cor:four-to-two-order})}: On two-valued inputs, by Lemma~\ref{lem:dup-invariance}, $T^{(3)}_{\mathfrak{S}}$ automatically collapses to $T^{(3)}_{\mathrm{dedup}(\mathfrak{S})}$. The remaining 5 equations are none other than the five label-uniform structural constraints of Corollary~\ref{cor:four-to-two-order}, namely non-emptiness $\mathcal{E}_{\mathsf{ne}}(\sfO)$, physical order $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfO)$ and $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfR)$, and equality of visit orders $\mathcal{E}_{\mathsf{same}}(\sfO; \sfV, \sfU)$ and $\mathcal{E}_{\mathsf{same}}(\sfO; \sfU, \sfV)$; they force $M \ge 1$ and $\mathrm{dedup}(\mathfrak{S}) = \mathfrak{S}(\mathfrak{A})$, which yields $T_{\mathfrak{A}}$.
\end{enumerate}
\end{remark}
\subsection{The 32 Base Equations and the Proof of Theorem~\ref{thm:base-extraction}}\label{subsec:shape-proof}

Every equation of $\mathcal{E}_{\mathrm{base}}(m)$ is \emph{label-uniform}; that is, it supplies exactly the same closed allocator term $M_{\mathrm{all}} : A$ to all $m$ allocator parameters of $X$. Over $\Sigma_1$, for closed terms $\vdash d_0 : D$, $\vdash M_{\mathrm{all}} : A$, $\vdash M_{\mathrm{rd}} : R$ and $v \in \{a, c(a)\}$, we write
\begin{equation}\label{eq:unif-row}
  \mathrm{Eq}_{\mathrm{unif}}\bigl(m;\; d_0,\; M_{\mathrm{all}},\; M_{\mathrm{rd}},\; v\bigr)
  \;\coloneqq\;
  \Bigl(\, X\; d_0\; \underbrace{M_{\mathrm{all}}\; \cdots\; M_{\mathrm{all}}}_{m\text{ copies}}\; M_{\mathrm{rd}} \;\stackrel{?}{\beqv}\; v \,\Bigr)
\end{equation}

Fix a closed candidate $\vdash T : \tau_X(m)$. Let $\Gamma_0 \coloneqq (d : D,\, A_1 : A, \dots, A_m : A,\, \mathit{rd} : R)$, and for $r \ge 0$ let
\[
  \Gamma_r \;\coloneqq\; \bigl(d : D,\; A_1 : A, \dots, A_m : A,\; \mathit{rd} : R,\; s_1 : D,\, \vec{f}_1 : U^4,\; \dots,\; s_r : D,\, \vec{f}_r : U^4\bigr)
\]
(where $\vec{f}_p = (f_{p,\sfO}, f_{p,\sfV}, f_{p,\sfU}, f_{p,\sfR}) : U^4$ and $s_0 \coloneqq d$). Also let $B_0 \coloneqq (T\,d\,A_1\,\cdots\,A_m\,\mathit{rd})^\beta : \tyo$. Since $T \beqv T^\beta$, confluence gives $B_0 = (T^\beta\,d\,A_1\,\cdots\,A_m\,\mathit{rd})^\beta$, and Definition~\ref{def:beta-eta}(b) applied to the $\beta$-normal term $T^\beta$ gives $\vdash T \beqv T^\beta \beqv \lambda d\,A_1\dots A_m\,\mathit{rd}.\; B_0$. In any context that extends $\Gamma_r$ only by callback tuples $(s_\nu : D,\, \vec{f}_\nu : U^4)$ and ground variables $z, p_0, p_1, p_2 : \tyo$, the head decomposition (Definition~\ref{def:beta-eta}(a)) of a $\beta$-normal ground term $E : \tyo$ must take one of the forms $a$, $c(E')$, $A_i(\mathit{St}, \mathit{Cb})$ ($\mathit{St} : D, \mathit{Cb} : C$ being $\beta$-normal), $\mathit{rd}(\mathit{St}, G_\sfO, G_\sfV, G_\sfU, G_\sfR)$ ($\mathit{St} : D, G_\omega : U$ being $\beta$-normal), $s\,E_0\,E_1\,E_2$, $f(E')$, or a ground variable $z, p_q : \tyo$. We write $\mathcal{M}(\Gamma)$ for the set of semantic environments on $\Gamma$, and we define $\mathcal{E}_{\mathrm{base}}(m)$ as the concatenation of the following four groups ($2 + 9 + 16 + 5 = 32$ equations).

\subsubsection*{Group 1: Extracting the Physical Callback Spine (Equations 1--2)}

When the unknown $X$ is replaced by a closed term $T$, the resulting $\beta$-normal form $B_0 = (T\,d\,A_1\cdots A_m\,\mathit{rd})^\beta : \tyo$ may in general put the constant $a$ or the constructor $c(\dots)$ at its head, call state or slot variables directly, or end without ever calling the reader $\mathit{rd}$. The two equations of Group 1 rule out all such outer deviations and narrow things down so that the overall shape of $B_0$ is a single callback spine~\eqref{eq:prefix-decomp}: ``it calls the callbacks of the label arguments $A_{\ell_1}, \dots, A_{\ell_N}$, $N \ge 0$ times, nested in order from the outside in, and at the end it calls the terminal reader $\mathit{rd}(\mathit{St}_{\mathrm{rd}}, G_\sfO, G_\sfV, G_\sfU, G_\sfR)$ at the head'' (Lemma~\ref{lem:physical-prefix}). At this stage, the contents of the state terms $\mathit{St}_p$ passed to the calls, of the state term $\mathit{St}_{\mathrm{rd}}$ passed to the reader, and of the channel terms $G_\omega$ are still arbitrary.

Let $M_{\mathrm{zero}} \coloneqq \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(\bot_D, \bot_U, \bot_U, \bot_U, \bot_U) : A$, and impose the following two equations. Here $\mathsf{shape}(0)$ checks that, when the state and all slots are collapsed to the constant $0$ and the reader returns $a$ ($0$), the overall output is also $a$ ($0$); it rules out solutions in which an extra constructor $c$ covers the spine somewhere in the middle or at the end. $\mathsf{shape}(1)$ checks that, under the same zeroing allocator, when only the reader is changed to $c(a)$ ($1$), the overall output is also $c(a)$ ($1$); it rules out solutions that do not reach the reader and stop at the constant $a$ or at a call of a zeroed state or slot variable.
\begin{align*}
  \mathsf{shape}(0) &\;\coloneqq\; \mathrm{Eq}_{\mathrm{unif}}\bigl(m;\; \bot_D,\; M_{\mathrm{zero}},\; \lambda k : D.\, \lambda \vec{w} : U^4.\, a,\; a\bigr), \\
  \mathsf{shape}(1) &\;\coloneqq\; \mathrm{Eq}_{\mathrm{unif}}\bigl(m;\; \bot_D,\; M_{\mathrm{zero}},\; \lambda k : D.\, \lambda \vec{w} : U^4.\, c(a),\; c(a)\bigr).
\end{align*}

\begin{lemma}[Physical callback spine]\label{lem:physical-prefix}
If $\vdash T : \tau_X(m)$ satisfies $\mathsf{shape}(0)$ and $\mathsf{shape}(1)$, then there exist a unique integer $N \ge 0$, a unique label tuple $(\ell_1, \dots, \ell_N) \in [m]^N$, and $\beta$-normal terms extracted by the head decomposition below,
\[
  \Gamma_{p-1} \vdash \mathit{St}_p : D \quad (p \in [N]), \qquad
  \Gamma_N \vdash \mathit{St}_{\mathrm{rd}} : D, \qquad
  \Gamma_N \vdash G_\omega : U \quad (\omega \in J)
\]
such that, in the context $\Gamma_0$,
\begin{equation}\label{eq:prefix-decomp}
  B_0 \;\beqv\; A_{\ell_1}\Bigl(\mathit{St}_1,\; \lambda s_1\,\vec{f}_1.\; \cdots A_{\ell_N}\Bigl(\mathit{St}_N,\; \lambda s_N\,\vec{f}_N.\; \mathit{rd}\bigl(\mathit{St}_{\mathrm{rd}},\, G_\sfO,\, G_\sfV,\, G_\sfU,\, G_\sfR\bigr)\Bigr)\cdots\Bigr) \;:\; \tyo.
\end{equation}
Each component is determined uniquely, up to $\alpha$-equivalence, as an output of this decomposition procedure. We call the $N$ outer calls $A_{\ell_1}, \dots, A_{\ell_N}$ the \emph{physical sites} $1, \dots, N$.
\end{lemma}

\begin{proof}
For $b \in \{0, 1\}$ and $r \ge 0$, let $\rho_{b,r} \in \mathcal{M}(\Gamma_r)$ be the environment that assigns to $d$, all $s_p$, and all $f_{p,\omega}$ the value $\mathbf{0}$, to every $A_i$ the value $\sem{M_{\mathrm{zero}}}$, and to $\mathit{rd}$ the value $\lambda k\,\vec{w}.\, b$. By Lemma~\ref{lem:ground-completeness}, $\sem{B_0}_{\rho_{b,0}} = b$ for both $b \in \{0, 1\}$.

Starting from $r = 0$, consider the condition $\sem{B_r}_{\rho_{b,r}} = b$ for $b \in \{0, 1\}$, and any $\beta$-normal term $\Gamma_r \vdash B_r : \tyo$ satisfying it. The context $\Gamma_r$ has no ground variables. Inspecting the head of $B_r$: if the head is one of $a$, $s_p$, $f_{p,\omega}$, then $\sem{B_r}_{\rho_{1,r}} = 0 \neq 1$, and if $B_r = c(E')$, then $\sem{B_r}_{\rho_{0,r}} \ge 1 \neq 0$. Hence either (i) $B_r = \mathit{rd}(\mathit{St}_{\mathrm{rd}}, G_\sfO, G_\sfV, G_\sfU, G_\sfR)$, or (ii) $B_r = A_{\ell_{r+1}}(\mathit{St}_{r+1}, \mathit{Cb}_{r+1})$ for a unique $\ell_{r+1} \in [m]$ and $\beta$-normal terms $\mathit{St}_{r+1}, \mathit{Cb}_{r+1}$. In case~(ii), for fresh $(s_{r+1}, \vec{f}_{r+1})$, setting $B_{r+1} \coloneqq (\mathit{Cb}_{r+1}\,s_{r+1}\,\vec{f}_{r+1})^\beta$ gives $\mathit{Cb}_{r+1} \beqv \lambda s_{r+1}\,\vec{f}_{r+1}.\, B_{r+1}$, preserves $\sem{B_{r+1}}_{\rho_{b,r+1}} = \sem{\mathit{Cb}_{r+1}}_{\rho_{b,r}}(\mathbf{0}, \mathbf{0}^4) = \sem{B_r}_{\rho_{b,r}} = b$, and (by Definition~\ref{def:beta-eta}(b)) strictly decreases the total number of occurrences of $A_1, \dots, A_m$. By induction on that number of occurrences, the process ends in case~(i) at a unique depth $N \ge 0$, and we obtain~\eqref{eq:prefix-decomp}.
\end{proof}

\subsubsection*{Group 2: Single-Path Channel Compositions and a Common Active Support (Equations 3--11)}

In the final call $\mathit{rd}(\mathit{St}_{\mathrm{rd}}, G_\sfO, G_\sfV, G_\sfU, G_\sfR)$ extracted in Group 1, the four channel terms $\Gamma_N \vdash G_\omega : U$ ($\omega \in J$) may still call the constants $a, c$, an inner $\mathit{rd}$, or state variables, mix in slot variables of another channel $\omega' \neq \omega$, use inner slot variables bound by calls of some $A_i$ made further inside $G_\omega$, or use different sets of physical sites for different channels. The 9 equations of Group 2 (all with target $c(a)$) remove all of these and narrow the solution down so that, under every head-calling allocator, each $G_\omega$ denotes the same function as ``the single-path composition that applies only the slot variables $f_{p,\omega}$ bound at the outer physical sites $1, \dots, N$ that belong to $\omega$ itself along a finite sequence $\mathrm{seq}(\omega) \in [N]^*$ to the argument $z$'', and moreover the set of physical sites appearing in the four sequences (the active support $H \subseteq [N]$) is the same for all four channels (Lemma~\ref{lem:stable-common-support}).
\begin{itemize}
  \item \textbf{Simultaneous zeroing (1 equation)}: $\mathsf{scrub}$ hands out the pass $\mathrm{id}_U$ to the slots of all channels and checks that the result of applying $c$ once, from the outside, to the value obtained by passing through the four channel terms in turn is $c(a)$ (that is, the passed value itself is $0$). This forces that neither an extra constructor $c$ nor an inner call of $\mathit{rd}$---which under this reader always returns $1$ or more---appears on the evaluation path through the four channel terms in turn. A channel term that discards the value it receives shields the channel terms beyond it from this check, so the conclusion for each channel term is obtained only together with the $\mathsf{word}$ checks below.
  \begin{align*}
    \mathsf{scrub} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(\bot_D, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; c\bigl(w_\sfO(w_\sfV(w_\sfU(w_\sfR(a))))\bigr),\;
      c(a)\Bigr).
  \end{align*}
  \item \textbf{Single-path test for each channel (4 equations)}: For each $\omega \in \{\sfO, \sfV, \sfU, \sfR\}$, $\mathsf{word}(\omega)$ hands out the pass $\mathrm{id}_U$ only to the slots of channel $\omega$, collapses the state and the slots of the other three channels all to the constant $0$, and requires $w_\omega(c(a)) \beqv c(a)$. Together with $\mathsf{scrub}$ and the $\mathsf{word}$ checks of the channels before $\omega$ in the order $\sfO, \sfV, \sfU, \sfR$, this checks that $G_\omega(z)$ has a single-path form that reaches the argument $z$ only through slot variables of $\omega$ (and through passages of inner $A_i$), without straying into the constant $a$, into state variables, or into slot variables of another channel $\omega' \neq \omega$. At this stage the slots bound by inner $A_i$ may still affect the value; the $\mathsf{ring}$ checks below rule that out.
  \begin{align*}
    \mathsf{word}(\sfO) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(\bot_D, \mathrm{id}_U, \bot_U, \bot_U, \bot_U), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfO(c(a)),\; c(a)\Bigr), \\
    \mathsf{word}(\sfV) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(\bot_D, \bot_U, \mathrm{id}_U, \bot_U, \bot_U), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfV(c(a)),\; c(a)\Bigr), \\
    \mathsf{word}(\sfU) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(\bot_D, \bot_U, \bot_U, \mathrm{id}_U, \bot_U), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfU(c(a)),\; c(a)\Bigr), \\
    \mathsf{word}(\sfR) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(\bot_D, \bot_U, \bot_U, \bot_U, \mathrm{id}_U), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfR(c(a)),\; c(a)\Bigr).
  \end{align*}
  \item \textbf{Cyclic elimination of inner binders and a ring of support equalities (4 equations along $\sfO \arr \sfV \arr \sfU \arr \sfR \arr \sfO$)}: For each cyclic edge $(\alpha, \beta)$, $\mathsf{ring}(\alpha, \beta)$ hands out to $\beta$ the pass $\mathrm{id}_U$ and to $\alpha$ ``a function that re-enters the callback of that site, making only $\beta$ the constant function of the argument $z$ and the others $0$'', and requires $w_\beta(w_\alpha(c(a))) \beqv c(a)$. This single equation checks at the same time, on the evaluation spine of $G_\alpha$ (defined before Lemma~\ref{lem:stable-common-support}), that $G_\alpha$ does not use the bound variables $f_{\nu,\alpha}$ of any $A_i$ called inside itself (if it did, at re-entry the argument would be cut off by the constant $0$, and the output would be $0$), and that every outer physical site appearing on that spine also appears in $G_\beta$ (if not, after re-entry $w_\beta$ would receive no value, and the output would be $0$); going once around the four equations makes the active supports $H$ of the four channels coincide.
  \begin{align*}
    \mathsf{ring}(\sfO, \sfV) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D, \\
      &\quad \lambda k : D.\, \lambda \mathit{cb} : C.\, \mathit{cb}\bigl(\bot_D,
        \lambda z : \tyo.\, \mathit{cb}(\bot_D, \bot_U, \lambda u : \tyo.\, z, \bot_U, \bot_U),
        \mathrm{id}_U, \bot_U, \bot_U\bigr), \\
      &\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfV(w_\sfO(c(a))),\; c(a)\Bigr), \\
    \mathsf{ring}(\sfV, \sfU) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D, \\
      &\quad \lambda k : D.\, \lambda \mathit{cb} : C.\, \mathit{cb}\bigl(\bot_D, \bot_U,
        \lambda z : \tyo.\, \mathit{cb}(\bot_D, \bot_U, \bot_U, \lambda u : \tyo.\, z, \bot_U),
        \mathrm{id}_U, \bot_U\bigr), \\
      &\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfU(w_\sfV(c(a))),\; c(a)\Bigr), \\
    \mathsf{ring}(\sfU, \sfR) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D, \\
      &\quad \lambda k : D.\, \lambda \mathit{cb} : C.\, \mathit{cb}\bigl(\bot_D, \bot_U, \bot_U,
        \lambda z : \tyo.\, \mathit{cb}(\bot_D, \bot_U, \bot_U, \bot_U, \lambda u : \tyo.\, z),
        \mathrm{id}_U\bigr), \\
      &\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfR(w_\sfU(c(a))),\; c(a)\Bigr), \\
    \mathsf{ring}(\sfR, \sfO) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \bot_D, \\
      &\quad \lambda k : D.\, \lambda \mathit{cb} : C.\, \mathit{cb}\bigl(\bot_D, \mathrm{id}_U, \bot_U, \bot_U,
        \lambda z : \tyo.\, \mathit{cb}(\bot_D, \lambda u : \tyo.\, z, \bot_U, \bot_U, \bot_U)\bigr), \\
      &\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfO(w_\sfR(c(a))),\; c(a)\Bigr).
  \end{align*}
\end{itemize}
To state Lemma~\ref{lem:stable-common-support} precisely, for any $\omega \in J$ and any additional context $\Theta = (s_{\nu_1} : D, \vec{f}_{\nu_1} : U^4, \dots, s_{\nu_r} : D, \vec{f}_{\nu_r} : U^4)$ consisting of inner callback variables, we define, in the context $\Gamma_N, z : \tyo, \Theta$, the set $\mathcal{S}_\omega(\Theta)$ of ground $\beta$-normal terms whose evaluation spine applies \emph{only} the outer $\omega$-slot variables $f_{1,\omega}, \dots, f_{N,\omega}$ and ends at $z$ (skipping inner allocator calls that are not referred to), by the inductive grammar
\[
  E \in \mathcal{S}_\omega(\Theta) \quad::=\quad
  z
  \;\mid\;
  f_{p,\omega}(E') \;\;(p \in [N],\; E' \in \mathcal{S}_\omega(\Theta))
  \;\mid\;
  A_i(\mathit{St}_\nu,\, \mathit{Cb}_\nu),
\]
where, in the third clause, $i \in [m]$, $\mathit{St}_\nu : D$ and $\mathit{Cb}_\nu : C$ are $\beta$-normal in $\Gamma_N, z : \tyo, \Theta$, and $(\mathit{Cb}_\nu\,s_\nu\,\vec{f}_\nu)^\beta \in \mathcal{S}_\omega(\Theta, s_\nu : D, \vec{f}_\nu : U^4)$ for fresh $(s_\nu, \vec{f}_\nu)$. We write $\mathcal{S}_\omega(\Gamma_N) \coloneqq \mathcal{S}_\omega(\emptyset)$, and define the sequence of outer sites $\mathrm{seq}(E) \in [N]^*$ inductively by $\mathrm{seq}(z) \coloneqq ()$, $\mathrm{seq}(f_{p,\omega}(E')) \coloneqq p :: \mathrm{seq}(E')$, and $\mathrm{seq}(A_i(\mathit{St}_\nu, \mathit{Cb}_\nu)) \coloneqq \mathrm{seq}((\mathit{Cb}_\nu\,s_\nu\,\vec{f}_\nu)^\beta)$.

\begin{lemma}[Single-path channel compositions and a common active support $H$]\label{lem:stable-common-support}
Assume that $\vdash T : \tau_X(m)$ satisfies the two equations of Lemma~\ref{lem:physical-prefix} together with the nine equations above, $\mathsf{scrub}$, $\mathsf{word}(\omega)$, and $\mathsf{ring}(\alpha, \beta)$. For each $\Gamma_N \vdash G_\omega : U$ ($\omega \in J$), take a fresh $z : \tyo$ and let $E_\omega \coloneqq (G_\omega\,z)^\beta : \tyo$. Then the following hold.
\begin{enumerate}[label=(\arabic*)]
  \item $E_\omega \in \mathcal{S}_\omega(\Gamma_N)$ for every $\omega \in J$. Hence, setting $\mathrm{seq}(\omega) \coloneqq \mathrm{seq}(E_\omega) = (p_{\omega,1}, \dots, p_{\omega,d_\omega}) \in [N]^*$, for \emph{every} environment $\rho \in \mathcal{M}(\Gamma_N)$ whose allocators $\rho(A_1), \dots, \rho(A_m)$ are head-calling~\eqref{eq:head-calling} and every $n \in \Nat$, we have
  \[
    \sem{G_\omega}_\rho(n) \;=\; \rho(f_{p_{\omega,1},\omega})\Bigl(\cdots \rho(f_{p_{\omega,d_\omega},\omega})(n)\cdots\Bigr).
  \]
  \item All four sequences visit exactly the same subset $H \subseteq [N]$ of the outer physical sites:
  \[
    \supp(\mathrm{seq}(\sfO)) \;=\; \supp(\mathrm{seq}(\sfV)) \;=\; \supp(\mathrm{seq}(\sfU)) \;=\; \supp(\mathrm{seq}(\sfR)) \;\eqqcolon\; H.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed in three steps.

\medskip\noindent
\textbf{Step 1 ($\mathsf{scrub}$ and $\mathsf{word}(\omega)$ restrict $E_\omega$ to single-path terms that may contain inner $\omega$-variables).}
For $\Theta = (s_{\nu_1} : D, \vec{f}_{\nu_1} : U^4, \dots, s_{\nu_r} : D, \vec{f}_{\nu_r} : U^4)$, let $\Xi_\omega(\Theta) \coloneqq \{f_{1,\omega}, \dots, f_{N,\omega}, f_{\nu_1,\omega}, \dots, f_{\nu_r,\omega}\}$; in the grammar of $\mathcal{S}_\omega(\Theta)$, replace $f_{p,\omega}(E')$ ($p \in [N]$) by $f(E')$ ($f \in \Xi_\omega(\Theta)$), and let $\mathcal{S}^+_\omega(\Theta)$ be the resulting set. Under the environment $\rho_{\mathrm{sc}} \in \mathcal{M}(\Gamma_N)$ of $\mathsf{scrub}$ (every slot variable is $\mathrm{id}_\Nat$, and states are $\mathbf{0}$), structural induction on $E \in \mathcal{S}^+_\omega(\Theta)$ shows that $\sem{E}_{\tilde{\rho}[z \mapsto v]} = v$ for any $v \in \Nat$ and any extension $\tilde{\rho}$ that maps $\Xi_\omega(\Theta)$ to $\mathrm{id}_\Nat$. In particular, if $E \in \mathcal{S}^+_\omega(\emptyset)$, then $\sem{\lambda z.\, E}_{\rho_{\mathrm{sc}}} = \mathrm{id}_\Nat$.

List $J$ as $(\omega_1, \omega_2, \omega_3, \omega_4) = (\sfO, \sfV, \sfU, \sfR)$, and for $r \in \{1, 2, 3, 4\}$ assume inductively that $E_{\omega_j} \in \mathcal{S}^+_{\omega_j}(\emptyset)$ for all $1 \le j < r$ (hence $\sem{G_{\omega_j}}_{\rho_{\mathrm{sc}}} = \mathrm{id}_\Nat$). Setting $v_r \coloneqq (\sem{G_{\omega_{r+1}}}_{\rho_{\mathrm{sc}}} \circ \cdots \circ \sem{G_{\omega_4}}_{\rho_{\mathrm{sc}}})(0) \in \Nat$ ($v_4 \coloneqq 0$), $\mathsf{scrub}$ forces $1 + \sem{G_{\omega_r}}_{\rho_{\mathrm{sc}}}(v_r) = 1$, that is, $\sem{E_{\omega_r}}_{\rho_{\mathrm{sc}}[z \mapsto v_r]} = 0$. On the other hand, $\mathsf{word}(\omega)$ for $\omega = \omega_r$ gives the environment $\rho_{\mathrm{wd}} \in \mathcal{M}(\Gamma_N)$ with $\rho_{\mathrm{wd}}(f_{p,\omega}) = \mathrm{id}_\Nat$ and $\rho_{\mathrm{wd}}(f_{p,\omega'}) = \mathbf{0}$ ($\omega' \neq \omega$), and forces $\sem{E_\omega}_{\rho_{\mathrm{wd}}[z \mapsto 1]} = 1$.

Now, under the extensions $\tilde{\rho}_{\mathrm{sc}}, \tilde{\rho}_{\mathrm{wd}}$ that $\mathsf{scrub}$ and $\mathsf{word}(\omega)$ induce on $\Theta$, for any $\beta$-normal term $\Gamma_N, z : \tyo, \Theta \vdash E : \tyo$ satisfying $\sem{E}_{\tilde{\rho}_{\mathrm{sc}}[z \mapsto v_r]} = 0$ and $\sem{E}_{\tilde{\rho}_{\mathrm{wd}}[z \mapsto 1]} = 1$, lexicographic induction on (the total number of occurrences in $E$ of $A_i$, the size of $E$) gives $E \in \mathcal{S}^+_\omega(\Theta)$. Indeed, a head $c(E_1)$ or $\mathit{rd}(\mathit{St}', \vec{G}')$ contradicts $\sem{E}_{\tilde{\rho}_{\mathrm{sc}}[z \mapsto v_r]} = 0$ (since $\tilde{\rho}_{\mathrm{sc}}(\mathit{rd}) \ge 1$). A head $a$, $s\,E_0\,E_1\,E_2$, or $f'(E_1)$ ($\omega' \neq \omega$) contradicts $\sem{E}_{\tilde{\rho}_{\mathrm{wd}}[z \mapsto 1]} = 1$. If $E = z$, the claim holds immediately. If $E = f(E_1)$ ($f \in \Xi_\omega(\Theta)$), the claim reduces to $E_1$, which is smaller. If $E = A_i(\mathit{St}_\nu, \mathit{Cb}_\nu)$, it reduces to a term $(\mathit{Cb}_\nu\,s_\nu\,\vec{f}_\nu)^\beta$ with strictly fewer occurrences of $A$. Hence $E_\omega \in \mathcal{S}^+_\omega(\emptyset)$ for all $\omega \in J$.

\medskip\noindent
\textbf{Step 2 ($\mathsf{ring}(\alpha, \beta)$ eliminates the inner bound slot variables, proving (1)).}
First, structural induction on $E \in \mathcal{S}_\omega(\Theta)$ ($\mathrm{seq}(E) = (p_1, \dots, p_d)$) confirms that, for any head-calling environment $\rho \in \mathcal{M}(\Gamma_N)$, any $n \in \Nat$, and any extension $\tilde{\rho}$ of $\rho[z \mapsto n]$ to $\Theta$,
\begin{equation}\label{eq:outer-spine-eval}
  \sem{E}_{\tilde{\rho}} \;=\; \rho(f_{p_1,\omega})\Bigl(\cdots \rho(f_{p_d,\omega})(n)\cdots\Bigr),
\end{equation}
holds independently of $\tilde{\rho}|_\Theta$ (for $E = A_i(\mathit{St}_\nu, \mathit{Cb}_\nu)$, by the induction hypothesis $\Phi_\nu(s, \vec{u}) = \sem{(\mathit{Cb}_\nu\,s_\nu\,\vec{f}_\nu)^\beta}_{\tilde{\rho}[s_\nu \mapsto s, \vec{f}_\nu \mapsto \vec{u}]}$ is constant in $(s, \vec{u})$, so by~\eqref{eq:head-calling} $\sem{A_i(\mathit{St}_\nu, \mathit{Cb}_\nu)}_{\tilde{\rho}}$ evaluates to that constant independently of $\mathit{St}_\nu$).

Fix any one $(\alpha, \beta)$ among the edges of the 4-cycle $(\sfO, \sfV), (\sfV, \sfU), (\sfU, \sfR), (\sfR, \sfO)$, and let $M_{\mathrm{ring}}^{(\alpha,\beta)}$ be the allocator of $\mathsf{ring}(\alpha, \beta)$. For any $\Phi \in \mathcal{M}(C)$, writing $\sem{M_{\mathrm{ring}}^{(\alpha,\beta)}}(\mathbf{0}, \Phi) = \Phi(\mathbf{0}, \vec{g}^\Phi)$, we have $g^\Phi_\beta = \mathrm{id}_\Nat$, $g^\Phi_\gamma = \mathrm{const}_0$ ($\gamma \notin \{\alpha, \beta\}$), and
\begin{equation}\label{eq:ring-reentry-sem}
  g^\Phi_\alpha(n) \;=\; \Phi\bigl(\mathbf{0},\; \vec{h}^{(n)}\bigr)
  \quad\text{(where } h^{(n)}_\beta = \mathrm{const}_n,\; h^{(n)}_\gamma = \mathrm{const}_0 \; (\gamma \neq \beta)\text{).}
\end{equation}
Here we change only the reader to $\mathcal{R}_b(k,\vec{w})=w_\beta(w_\alpha(b))$ and compare the two runs $b=0,1$. The run $b=1$ is the original equation. A term of the grammar of Step~1 takes the same value under these two readers once $z$ and the assignment of all slot variables free in the term are fixed. Indeed, for $z$ and for applications of slots this follows immediately, and an inner $A_i$ discards its state argument. By induction, its callback agrees in the two runs for any new state and slots, so the slots handed out in~\eqref{eq:ring-reentry-sem} also agree.

Assume $E_\alpha \notin \mathcal{S}_\alpha(\emptyset)$. Follow the spine of Step~1, proceeding at $f(E')$ to $E'$ and at $A_i(\mathit{St}_\nu,\mathit{Cb}_\nu)$ to $(\mathit{Cb}_\nu\,s_\nu\,\vec f_\nu)^\beta$, down to $z$. Choose the deepest inner call whose own bound variable $f_{\nu,\alpha}$ appears on this spine, and let $\Phi$ be the denotation of its callback. The bound variables of calls deeper than that one are not used, and by the same induction as for~\eqref{eq:outer-spine-eval} those calls can be skipped. The body of the chosen callback applies a composition of its outer slots and the newly received $u_\alpha$ to $z$. Consider the composition to the left of the first $u_\alpha$, and call it $P$. If the outer slots are fixed arbitrarily, $P$ does not depend on $z$. Feeding an arbitrary $n$ to the ordinary $u_\alpha=g^\Phi_\alpha$, we have $h^{(n)}_\alpha=\mathrm{const}_0$ at re-entry, so that first application discards its argument. Therefore
\[
 g^\Phi_\alpha(n)=\Phi(\mathbf 0,\vec h^{(n)})=P(0),\qquad
 \Phi(\mathbf 0,\vec g^\Phi)=P(P(0)).
\]
In the right-hand equation we used that the first $u_\alpha$ in the ordinary body returns the value on the left. Hence the value of the chosen call itself does not depend on $z$.

This independence is preserved when going back along the spine to the root. At applications of slots the same function is applied; at an $A_i$ the state argument is discarded, and, fixing the new state and slots arbitrarily, the independence is applied to its body. Hence the whole callback does not depend on $z$, and neither do the slots handed out to it. From the above, at the end, with the outer allocation at the physical sites fixed arbitrarily, the value of $G_\alpha(1)$ and that of $G_\alpha(0)$ are equal across the two runs, and so is $G_\beta$ applied to that value. We carry this equality at the end back inductively, from the end, along~\eqref{eq:prefix-decomp}. Fixing the earlier allocation at each site, the two bodies agree for any new state and slots, so the two callbacks are equal. The allocators discard the state argument and act on the same callback, so the two outputs at the root also agree.

On the other hand, in the run with $b=0$, the state arguments of the physical sites and of the inner calls, as well as the state argument of the terminal reader, may all be replaced by $\bot_D$; in each case this is an equality given by a defining equation that discards the argument. Write each $G_\omega$ as $\lambda z.\,E_\omega$, and rewrite each inner callback as well, with fresh variables, as $\lambda s_\nu\,\vec f_\nu.\,(\mathit{Cb}_\nu\,s_\nu\,\vec f_\nu)^\beta$ (Definition~\ref{def:beta-eta}(b)). Then what remains in the grammar of Step~1 is only $z$, applications of slots, and inner calls whose state arguments have been replaced. Neither the reader nor the allocators of $b=0$ contain $c$, so the $\beta$-normal form of the resulting closed ground term is $a$. This contradicts the result of the check at $b=1$, namely $1$. Hence $E_\alpha\in\mathcal S_\alpha(\emptyset)$ for the $\alpha$ of each edge, and~\eqref{eq:outer-spine-eval} gives (1).

\medskip\noindent
\textbf{Step 3 (Token elimination along $\mathsf{ring}(\alpha, \beta)$ proves $\supp(\mathrm{seq}(\alpha)) \subseteq \supp(\mathrm{seq}(\beta))$ and (2)).}
Fix an edge $(\alpha, \beta)$. For $0 \le p \le N$, a token sequence $\mathit{Tk} = ((q_1, \gamma_1), \dots, (q_r, \gamma_r)) \in ([p] \times \{\alpha, \beta\})^*$, an assignment $\sigma \in (\Nat^\Nat)^{2p}$ to the sites $1, \dots, p$, and $v \in \Nat$, let $\mathrm{Eval}_\sigma(\mathit{Tk}, v) \coloneqq f_{q_1,\gamma_1}(\cdots f_{q_r,\gamma_r}(v)\cdots)$, and for $p \ge 1$ define the elimination of site $p$ under $M_{\mathrm{ring}}^{(\alpha,\beta)}$ by
\[
  \mathrm{Elim}_p(\sigma_{< p};\, \mathit{Tk}, v) \;\coloneqq\; \sem{M_{\mathrm{ring}}^{(\alpha,\beta)}}\Bigl(\mathbf{0},\; \lambda (k, \vec{u}).\; \mathrm{Eval}_{\sigma_{< p}[p \mapsto (u_\alpha, u_\beta)]}(\mathit{Tk}, v)\Bigr).
\]
By~\eqref{eq:ring-reentry-sem}, three cases arise according to the leftmost occurrence of site $p$ in $\mathit{Tk}$.
\begin{enumerate}[label=(\roman*)]
  \item \emph{Site $p$ does not occur in $\mathit{Tk}$}: $\mathrm{Elim}_p(\sigma_{< p}; \mathit{Tk}, v) = \mathrm{Eval}_{\sigma_{< p}}(\mathit{Tk}, v)$.
  \item \emph{The leftmost occurrence of $p$ in $\mathit{Tk}$ is $(p, \alpha)$}: we can write $\mathit{Tk} = P \cdot ((p, \alpha)) \cdot \mathit{Tk}'$ ($P \in ([p-1] \times \{\alpha, \beta\})^*$). Calling $g^\Phi_\alpha(n_1)$ causes a re-evaluation of $\mathit{Tk}$ with $(h^{(n_1)}_\alpha, h^{(n_1)}_\beta) = (\mathrm{const}_0, \mathrm{const}_{n_1})$, in which the leftmost $(p, \alpha)$ immediately returns $0$; hence $g^\Phi_\alpha(n_1) = \mathrm{Eval}_{\sigma_{< p}}(P, 0)$ and $\mathrm{Elim}_p(\sigma_{< p}; \mathit{Tk}, v) = \mathrm{Eval}_{\sigma_{< p}}(P \cdot P,\, 0)$.
  \item \emph{The leftmost occurrence of $p$ in $\mathit{Tk}$ is $(p, \beta)$}: we can write $\mathit{Tk} = P \cdot ((p, \beta)) \cdot \mathit{Tk}'$ ($P \in ([p-1] \times \{\alpha, \beta\})^*$). In the outer evaluation, $g^\Phi_\beta = \mathrm{id}_\Nat$. On the other hand, when a $(p, \alpha)$ in $\mathit{Tk}'$ is called on $n$, there is a re-evaluation of $\mathit{Tk}$ with $(h^{(n)}_\alpha, h^{(n)}_\beta) = (\mathrm{const}_0, \mathrm{const}_n)$, in which the leftmost $(p, \beta)$ immediately returns $n$; hence $g^\Phi_\alpha(n) = \mathrm{Eval}_{\sigma_{< p}}(P, n)$. Therefore $\mathrm{Elim}_p(\sigma_{< p}; \mathit{Tk}, v) = \mathrm{Eval}_{\sigma_{< p}}(\mathrm{Del}_p(\mathit{Tk}), v)$. Here $\mathrm{Del}_p(\mathit{Tk}) \in ([p-1] \times \{\alpha, \beta\})^*$ is obtained by deleting every $(p, \beta)$ and replacing every $(p, \alpha)$ by $P$. The crucial point is that whether $q$ occurs in $\mathrm{Del}_p(\mathit{Tk})$, and whether its leftmost token is $(q, \alpha)$ or $(q, \beta)$, are \emph{the same} as in $\mathit{Tk}$ for all $q \in [p-1]$ (if $q$ appears in the common prefix $P$, its leftmost occurrence lies in $P$; if $q$ does not appear in $P$, the insertion of $P$ and the deletion of $(p, \beta)$ do not change the relative order of the tokens of $q$).
\end{enumerate}
By (1) and~\eqref{eq:prefix-decomp}, the left-hand side of $\mathsf{ring}(\alpha, \beta)$, starting from $v_N = 1$ and
\[
  \mathit{Tk}_N = ((p_{\beta,1}, \beta), \dots, (p_{\beta,d_\beta}, \beta), (p_{\alpha,1}, \alpha), \dots, (p_{\alpha,d_\alpha}, \alpha))
\]
evaluates $\mathrm{Elim}_1 \cdots \mathrm{Elim}_N$. Since in $\mathit{Tk}_N$ all $\beta$-tokens come before all $\alpha$-tokens, the leftmost token of a site $q$ in $\mathit{Tk}_N$ is $(q, \alpha)$ if and only if $q \in \supp(\mathrm{seq}(\alpha)) \setminus \supp(\mathrm{seq}(\beta))$. If this difference is nonempty, its largest element $p^*$, by (i) and (iii), survives the steps $N, \dots, p^* + 1$ with leftmost token $(p^*, \alpha)$, triggers case (ii) at step $p^*$, setting the terminal value to $0$, and the terminal value remains equal to $0$ down to $v_0 = 0 \neq 1$, contradicting $\mathsf{ring}(\alpha, \beta)$. Hence $\supp(\mathrm{seq}(\alpha)) \subseteq \supp(\mathrm{seq}(\beta))$ around the entire 4-cycle $\sfO \arr \sfV \arr \sfU \arr \sfR \arr \sfO$, which proves (2).
\end{proof}

\subsubsection*{Group 3: Pulling Back the State-Forwarding Chain and Covering the Active Sites (Equations 12--27)}

Up to Group 2 the state arguments were collapsed to the constant $0$, so the state terms $\mathit{St}_p$ passed to the physical sites and the state term $\mathit{St}_{\mathrm{rd}}$ passed to the reader may discard the state midway, permute the three branches $(p_0, p_1, p_2)$, apply the root state $d$ several times in a nested way, or skip the state variable $s_h$ at an active site $h \in H$ and pass an earlier state directly onward (at an active site $h$ off the state chain traced back from the end, switching the state by re-entering at $h$ does not reach the end). The 16 equations of Group 3 (all with target $c(a)$) narrow the solution down so that, under any pass-through allocators, the root state $d$ passes through the active sites $H = \{h_1 < \cdots < h_M\}$ in this order, each exactly once and with none omitted, and is handed on unchanged to the end, without permutation of branches or extra processing, as $d \mapsto s_{h_1} \mapsto \cdots \mapsto s_{h_M} \mapsto \mathit{St}_{\mathrm{rd}}$ (Lemma~\ref{lem:state-chain-and-coverage}). As a result, on every pass-through input, $T$ returns the same value as the encoding $T^{(3)}_{\mathfrak{S}}$ of a four-channel structure $\mathfrak{S}$ with a common support.

Let $M_{\mathrm{st}} \coloneqq \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}(k, \bot_U, \bot_U, \bot_U, \bot_U) : A$, and write $\vec{e}_0(E) \coloneqq (E, a, a)$, $\vec{e}_1(E) \coloneqq (a, E, a)$, and $\vec{e}_2(E) \coloneqq (a, a, E)$. Across all $q \in \{0, 1, 2\}$ we impose the following 16 state-calibration equations.
\begin{itemize}
  \item \textbf{Terminal state tests (3 equations for each $q \in \{0, 1, 2\}$, 9 in total)}: With the state forwarded at all sites and all slots set to the constant $0$, a group of three equations checks that the state $\mathit{St}_{\mathrm{rd}}$ reaching the end, like the root state $d$, selects the $q$-th argument $p_q$ unchanged and exactly once in each branch $q \in \{0, 1, 2\}$. $\mathsf{state}(q, \mathsf{mark})$ checks that the destination of the $q$-th branch is indeed $p_q$, from the fact that, with $d = \pi_q$, putting only the value $c(a)$ ($1$) into the $q$-th argument returns $1$; $\mathsf{state}(q, \mathsf{rm})$ checks that there is no extra $c$ or inner $\mathit{rd}$ on the way, from the fact that putting $a$ ($0$) into all arguments and applying $c$ to the value gives $c(a)$; and $\mathsf{state}(q, \mathsf{hm})$ checks that $d$ is called exactly once, without duplication, until $p_q$ is reached, from the fact that the value is exactly $1$ when $\lambda p_0\,p_1\,p_2.\, c(p_q)$ is passed to the root and $a$ is put into all arguments.
  \begin{align*}
    \mathsf{state}(q, \mathsf{mark}) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\bigl(m;\; \pi_q,\; M_{\mathrm{st}},\; \lambda k : D.\, \lambda \vec{w} : U^4.\; k(\vec{e}_q(c(a))),\; c(a)\bigr), \\
    \mathsf{state}(q, \mathsf{rm}) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\bigl(m;\; \pi_q,\; M_{\mathrm{st}},\; \lambda k : D.\, \lambda \vec{w} : U^4.\; c(k\,a\,a\,a),\; c(a)\bigr), \\
    \mathsf{state}(q, \mathsf{hm}) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\bigl(m;\; \lambda p_0\,p_1\,p_2 : \tyo.\, c(p_q),\; M_{\mathrm{st}},\; \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,a\,a\,a,\; c(a)\bigr).
  \end{align*}
  \item \textbf{Wrapper tests checking that the branches are the identity (2 equations for each $q \in \{0, 1, 2\}$, 6 in total)}: The root state is $\pi_q$, and the $\sfO$-slot of each site is given ``the function $\lambda z.\, k(\vec{e}_q(z))$ that, for the state $k$ that has reached that site, puts $z$ into the $q$-th argument and $a$ into the other arguments''; this checks that the state reaching each active site $h \in H$ has not itself permuted the branches on the way. $\mathsf{wrap}(q, 1)$ checks that $w_\sfO(c(a)) \beqv c(a)$ when $z = c(a)$ (the value is $1$), and $\mathsf{wrap}(q, 0)$ checks that $c(w_\sfO(a)) \beqv c(a)$ when $z = a$ (the value of $w_\sfO(a)$ is $0$); together the two force the $\sfO$-slot of each active site to be the identity function $z \mapsto z$.
  \begin{align*}
    \mathsf{wrap}(q, 1) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_q,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k, \lambda z : \tyo.\, k(\vec{e}_q(z)), \bot_U, \bot_U, \bot_U\bigr), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfO(c(a)),\; c(a)\Bigr), \\
    \mathsf{wrap}(q, 0) &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_q,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k, \lambda z : \tyo.\, k(\vec{e}_q(z)), \bot_U, \bot_U, \bot_U\bigr), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; c(w_\sfO(a)),\; c(a)\Bigr).
  \end{align*}
  \item \textbf{State coverage of the active sites (1 equation)}: $\mathsf{paid}$, starting from the root state $\pi_0$, hands out to the $\sfO$-slot of each site ``a function that switches the state to $\kappa_1(k)$ (which is $\pi_1$ when $k = \pi_0$, as on the state chain) and re-enters, making only the $\sfV$-slot of that site the constant function of $z$'', and requires that the result of evaluating $c(w_\sfO(a))$ in state $\pi_0$ and $w_\sfV(a)$ in state $\pi_1$ is $c(a)$ ($1$). If some active site lies off the state-forwarding chain traced back from the end, the re-entry there cannot change the terminal state to $\pi_1$, so the state remains $\pi_0$ and returns $1$ or more, and the overall output becomes $2$ or more; thus this equation checks that all active sites $H$ are included in the state-forwarding chain with none omitted.
  \begin{align*}
    \mathsf{paid} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_0,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\;
        \lambda z : \tyo.\, \mathit{cb}(\kappa_1(k), \bot_U, \lambda u : \tyo.\, z, \bot_U, \bot_U), \\
      &\qquad\qquad\quad \mathrm{id}_U,\; \bot_U,\; \bot_U\bigr),\;\;
      \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(c(w_\sfO(a))\bigr)\,\bigl(w_\sfV(a)\bigr)\,a,\; c(a)\Bigr).
  \end{align*}
\end{itemize}
(In $\mathcal{E}_{\mathrm{base}}(m)$, the six wrapper equations are ordered by $q = 0, 1, 2$, and for each $q$, $\mathsf{wrap}(q, 1)$ is followed by $\mathsf{wrap}(q, 0)$.)
\begin{lemma}[State-forwarding chain along $H$]\label{lem:state-chain-and-coverage}
Assume that $\vdash T : \tau_X(m)$ satisfies the first 27 equations above, and write the common active support of Lemma~\ref{lem:stable-common-support}(2) as $H = \{h_1 < \cdots < h_M\} \subseteq [N]$ ($M = |H|$, $h_0 \coloneqq 0$). Take any pass-through allocators~\eqref{eq:state-forwarding} $\mathcal{A}_1, \dots, \mathcal{A}_m \in \mathcal{M}(A)$, any reader $\mathcal{R} \in \mathcal{M}(R)$, any tuples of outer slots $\vec{\phi}_1, \dots, \vec{\phi}_N \in \mathcal{M}(U)^4$, and any state functions $g_0, g_1, \dots, g_M \in \mathcal{M}(D)$, and define $\rho \in \mathcal{M}(\Gamma_N)$ by $\rho(d) = g_0$, $\rho(A_i) = \mathcal{A}_i$, $\rho(\mathit{rd}) = \mathcal{R}$, $\rho(\vec{f}_p) = \vec{\phi}_p$ ($p \in [N]$), and, inductively for $p = 1, \dots, N$,
\[
  \rho(s_p) \;\coloneqq\;
  \begin{cases}
    g_t & \text{if } p = h_t \in H \; (t \in [M]), \\
    \sem{\mathit{St}_p}_{\rho|_{\Gamma_{p-1}}} & \text{if } p \in [N] \setminus H
  \end{cases}
\]
Then we have
\[
  \sem{\mathit{St}_{h_t}}_{\rho|_{\Gamma_{h_t - 1}}} \;=\; g_{t-1} \quad (\forall t \in [M])
  \qquad\text{and}\qquad
  \sem{\mathit{St}_{\mathrm{rd}}}_\rho \;=\; g_M
\]
\end{lemma}

\begin{proof}
For $\mathcal{V} \subseteq \{d, s_1, \dots, s_N\}$, we define the symbolic state trees $\mathrm{Tree}(\mathcal{V})$ and the pure trees $\mathrm{Tree}_{\mathrm{pure}}(\mathcal{V}) \subseteq \mathrm{Tree}(\mathcal{V})$ by
\begin{align*}
  \tau \in \mathrm{Tree}(\mathcal{V}) &\quad::=\quad
    \mathbf{0} \;\mid\; \mathsf{plus} \;\mid\; p_0 \;\mid\; p_1 \;\mid\; p_2 \;\mid\; s(\tau_0, \tau_1, \tau_2) \;\;(s \in \mathcal{V}), \\
  \tau \in \mathrm{Tree}_{\mathrm{pure}}(\mathcal{V}) &\quad::=\quad
    p_0 \;\mid\; p_1 \;\mid\; p_2 \;\mid\; s(\tau_0, \tau_1, \tau_2) \;\;(s \in \mathcal{V}).
\end{align*}
The tree substitution $\tau[\![\theta]\!] \in \mathrm{Tree}(\mathcal{V}')$ by $\theta : \mathcal{V} \arr \mathrm{Tree}(\mathcal{V}')$ fixes the leaves $\mathbf{0}, \mathsf{plus}, p_q$ and replaces each node $s(\tau_0, \tau_1, \tau_2)$ by $\theta(s)[p_q \coloneqq \tau_q[\![\theta]\!]]_{q=0,1,2}$. For $\tau \in \mathrm{Tree}_{\mathrm{pure}}(\mathcal{V})$ and $\gamma : \mathcal{V} \arr \mathcal{M}(D)$, $\sem{\tau}_\gamma \in \mathcal{M}(D)$ evaluates $p_q$ to $(u_0, u_1, u_2) \mapsto u_q$ and $s(\tau_0, \tau_1, \tau_2)$ to $\vec{u} \mapsto \gamma(s)(\sem{\tau_0}_\gamma(\vec{u}), \sem{\tau_1}_\gamma(\vec{u}), \sem{\tau_2}_\gamma(\vec{u}))$.

Let $\mathcal{V}_H \coloneqq \{d\} \cup \{s_h \mid h \in H\}$. Before building trees, we unfold the state forwarding on terms. Take new function symbols $F_{i,\omega}:D\arr C\arr U$, and substitute simultaneously for each $A_i$ the term
\[
  \lambda k\,b.\; b\bigl(k,F_{i,\sfO}\,k\,b,F_{i,\sfV}\,k\,b,
                            F_{i,\sfU}\,k\,b,F_{i,\sfR}\,k\,b\bigr)
\]
Further, in physical order, we substitute for an inactive $s_p$ the term $\mathit{St}_p$ with this unfolding and the previously defined substitutions applied. Apply these two operations to $\Gamma_r\vdash\mathit{St}:D$, apply the result to new ground variables $p_0,p_1,p_2$, and $\beta$-normalize. All substitutions avoid the capture of bound variables. In particular, when an inner state argument freely contains a ground variable bound outside, a call of the inner callback does not change where that variable is bound.

From the resulting ground term we read off $\mathrm{Part}(\mathit{St})\in\mathrm{Tree}(\mathcal V_H)$ as follows. If the head is $s\in\mathcal V_H$, we read its three arguments recursively and form the node $s$; if it is a variable $p_j$, we form the leaf $p_j$. If the head is $a,f_{p,\omega},F_{i,\omega}$, we form the leaf $\mathbf 0$, and if it is $c,\mathit{rd}$, the leaf $\mathsf{plus}$; in these cases we do not read below it. By the head decomposition of ground terms and the types of the free variables after unfolding, this exhausts all cases. $\mathrm{Full}(\mathit{St})$ is the tree read in the same way after also unfolding the active $s_h$ by their input states. It is also obtained by applying the above tree substitution to $\mathrm{Part}(\mathit{St})$, namely the substitution that maps $d$ to $d(p_0,p_1,p_2)$ and $s_h$ to $\mathrm{Full}(\mathit{St}_h)$, obtained in physical order. We also write $\mathrm{Full}(\tau)$ for the result of applying this substitution to an arbitrary tree. Indeed, when the unfolded term of $s_h$ is abstracted over three new variables and then applied to its three children, it suffices to substitute the normalized children for those three variables simultaneously. Since the three variables are of ground type, this substitution creates no new $\beta$-redex. At a variable leaf the corresponding child is inserted, at a node the claim reduces to each child, and for terms classified as $\mathbf 0,\mathsf{plus}$ the head is preserved. Hence the agreement between the unfolding of each $s_h$ and the tree substitution follows by induction on this head decomposition.

(a)~Interpreting $F_{i,\omega}$ as the $\omega$-component of $\mathcal F_i$ in~\eqref{eq:state-forwarding}, the unfolding of $A_i$ preserves meaning by that equation. The substitution for an inactive $s_p$ also preserves meaning, by the definition of $\rho(s_p)$ in the lemma and the substitution lemma. Hence, if $\mathrm{Part}(\mathit{St})$ is pure, the normalized term has no skipped branches, and by induction on variable leaves and state nodes we have
$\sem{\mathit{St}}_\rho=\sem{\mathrm{Part}(\mathit{St})}_{\rho|_{\mathcal V_H}}$. For the same reason, in an environment in which every $s_p$ receives its input state, if $\mathrm{Full}(\mathit{St})$ is pure, then $\sem{\mathit{St}}_\rho=\sem{\mathrm{Full}(\mathit{St})}_{[d\mapsto\rho(d)]}$.

\medskip\noindent
\textbf{Step 1 ($\mathrm{Full}(\mathit{St}_{\mathrm{rd}})=d(p_0,p_1,p_2)$).}
In all three $\mathsf{state}$ tests, $M_{\mathrm{st}}$ forwards every state, the physical slots are all zero functions, and $F_{i,\omega}\,k\,b$ can also be interpreted as the zero function for any $k,b$. Fix $q$, and proceed to the child $q$ at each $d$-node in $\mathrm{Full}(\mathit{St}_{\mathrm{rd}})$. We check, by induction on the length of the path, how this path corresponds to the evaluation of the actual normalized term. At a leaf $p_j$ the actual value is the $j$-th argument, and at a leaf $\mathbf 0$ the head is $a$ or a zero function, so the value is $0$. The actual value of a leaf $\mathsf{plus}$ in $\mathsf{rm}$ is $1$ or more, since the head is $c$ or a reader whose value always has the form $c(\cdot)$. At a node, in $\mathsf{rm},\mathsf{mark}$ the state $d=\pi_q$ returns the value of the child $q$ unchanged, while in $\mathsf{hm}$ the state $d$ adds $1$ to it. Hence, by the requirement of $\mathsf{rm}$, $1+\sem{\mathit{St}_{\mathrm{rd}}}(0,0,0)=1$, the end of the path is not $\mathsf{plus}$. On the same tree, $\mathsf{mark}$ puts in $\vec e_q(1)$ and requires the value $1$, so the end is $p_q$. Then, when $\mathsf{hm}$ is given three arguments $0$, the value is the number of $d$ on the path, which must be $1$. For each $q$, $p_q$ is reached from the root in one step, so the claim follows.

\medskip\noindent
\textbf{Step 2 (The wrappers at the active sites are the identity).}
Fix $q$, and keep the readers of the two $\mathsf{wrap}(q,b)$ as a common free variable $r:R$. In the ordinary call, each site $p$ receives as its $\sfO$-slot $\lambda z.\,K_p(\vec e_q(z))$. Here $K_p$ is the term obtained from the input state $\mathit{St}_p$ by substituting $d=\pi_q$, the common wrapper allocator, $\mathit{rd}=r$, and the states and slots of the preceding sites. This allocator passes the term $K_p$ to $s_p$, and $\bot_U$ to the other three slots. Since the handed-out terms do not depend on the callback, by this recursion in physical order each $\sfO$-slot can be written $\lambda z.\,P_{p,q}(r,z)$. The free variables of $P_{p,q}(r,z)=K_p(\vec e_q(z))$ are only $r,z$, and substituting each reader for $r$ gives the slot in that test.

We compose these $P_{p,q}(r,z)$ along $\mathrm{seq}(\sfO)$ at the position of $z$. By Lemma~\ref{lem:stable-common-support}(1), whichever reader is substituted, the value of this composition equals the value of the terminal $\sfO$-channel given $z$. The candidates for the head of the $\beta$-normal form of the composition are $a,c,r,z$. $\mathsf{wrap}(q,0)$ requires that at $z=a$ this composition returns $0$. Its reader always returns $1$ or more, so the heads $c,r$ are both excluded. $\mathsf{wrap}(q,1)$ requires the value $1$ at $z=c(a)$, so the head $a$ is excluded as well. Hence the normal form is $z$. If the head in the normal form of some factor is $a,c,r$, then that head remains even when an inner factor is substituted for the ground variable $z$. Hence the outermost factor is $z$, and removing it and repeating the same argument shows that the normal form of each factor used is $z$. Thus at each $h\in H$, the $\sfO$-slot is the identity function for both readers. In particular, if $\mathrm{Full}(\mathit{St}_h)=p_j$, then, choosing $q\ne j$, by (a) $K_h(\vec e_q(z))$ is not the identity but the constant $0$, so this case does not occur.

\medskip\noindent
\textbf{Step 3 (Pulling back $\mathrm{Part}(\mathit{St})$ along $H$).}
By Step~2, the root of $\mathrm{Full}(\mathit{St}_h)$ is one of $d,\mathbf 0,\mathsf{plus}$. These roots do not change under the substitution of children for the three variable leaves. Hence, if $\mathrm{Full}(\tau)=p_j$, then $\tau=p_j$. Now, for $\Gamma_r\vdash\mathit{St}:D$, suppose $\mathrm{Full}(\mathit{St})=d(p_0,p_1,p_2)$. If the root of the partial unfolding were a leaf, the full unfolding would have the same leaf, so the root is $d$ or $s_h$ for $h\in H,\ h\le r$. If the root is $d$, the child $\tau_q$ satisfies $\mathrm{Full}(\tau_q)=p_q$, so $\tau_q=p_q$.

If the root is $s_h$, the full unfolding is the result of substituting the three trees $\mathrm{Full}(\tau_j)$ into the variable leaves of $\mathrm{Full}(\mathit{St}_h)$. The root of the result is $d$, so the original root is also $d$; and the children of the result are all variable leaves, so the original children are all variable leaves as well. Hence, for some map $\sigma:\{0,1,2\}\arr\{0,1,2\}$,
\[
  \mathrm{Full}(\mathit{St}_h)=d(p_{\sigma(0)},p_{\sigma(1)},p_{\sigma(2)}),
  \qquad \mathrm{Full}(\tau_{\sigma(q)})=p_q .
\]
This tree is pure, so by (a), with $d=\pi_q$, the $\sfO$-slot of the wrapper is $z\mapsto(\vec e_q(z))_{\sigma(q)}$. Using the identity property of Step~2 at $z=1$ gives $\sigma(q)=q$. Hence $\tau_q=p_q$, and the full unfolding of $\mathit{St}_h$ itself is $d(p_0,p_1,p_2)$.

Starting from $\mathit{St}_{\mathrm{rd}}$ of Step~1, as long as the root of the partial unfolding is $s_h$, we repeat this argument for its input $\mathit{St}_h$. The context of $\mathit{St}_h$ is $\Gamma_{h-1}$, so the index strictly decreases, and the process ends at the root $d=s_0$. Writing the resulting subset as $C_*=\{j_1<\cdots<j_l\}\subseteq H$, $j_0=0$, we have
\[
  \mathrm{Part}(\mathit{St}_{\mathrm{rd}})=s_{j_l}(p_0,p_1,p_2),\qquad
  \mathrm{Part}(\mathit{St}_{j_u})=s_{j_{u-1}}(p_0,p_1,p_2)\quad(1\le u\le l)
\]
This notation includes the case $l=0$.

\medskip\noindent
\textbf{Step 4 ($\mathsf{paid}$ forces $C_* = H$).}
In the ordinary allocation, each site forwards its input state $k$. Starting from $d=\pi_0$, by the pure trees of Step~3 and (a), both the input and the forwarded state at each site of $C_*$ are $\pi_0$, in physical order, and the end also receives $\pi_0$. In this ordinary call, when the $\sfO$-slot handed out at $p\in H$ is given $n$, the callback of site $p$ is called with $s_p=\kappa_1(k)$ and $f_{p,\sfV}=\mathrm{const}_n$. The slots of the earlier sites are frozen, and the later sites are re-allocated by the ordinary distribution formula. Hence, except at $p$, all $\sfV$-slots are the identity.

If $p\in C_*$, then $k=\pi_0$, so $\kappa_1(k)=\pi_1$, and the subsequent chain forwards this state to the end. The $w_\sfV(0)$ of branch~1 returns the value $n$, because $p\in\supp(\mathrm{seq}(\sfV))=H$. Hence the ordinary $\sfO$-slot at $p$ is the identity. If $p\in H\setminus C_*$, then, whatever state is given to $s_p$ there, each input of the chain of Step~3 equals the preceding state of the chain. Since this does not depend on the values of the re-distributed slots, the end remains $\pi_0$, and the value of this slot is that of branch~0, $1+w_\sfO(0)\ge1$. If $H\setminus C_*$ is nonempty, then in the ordinary $\mathrm{seq}(\sfO)$ all slots before its first element are the identity. Hence the ordinary $w_\sfO(0)$ is $1$ or more, and the output of the outer reader is $2$ or more, contradicting the right-hand side of $\mathsf{paid}$. Hence $C_*=H$, and applying (a) to each equation of Step~3 yields the lemma.
\end{proof}
\subsubsection*{Group 4: Non-Emptiness and the Orders of the Channels (Equations 28--32)}

A solution $T$ satisfying the 27 equations of Groups 1--3 already agrees on pass-through inputs with $T^{(3)}_{\mathfrak{S}}$, the encoding of a four-channel structure $\mathfrak{S} = (M, \Lambda, (W_\sfO, W_\sfV, W_\sfU, W_\sfR))$ with a common active support $H$ ($|H| = M \ge 0$; after renumbering, $[M]$); but it may still be that $M = 0$ (there are no active sites), and the first-occurrence orders of the four visit sequences are not yet determined (note that on two-valued queries repeated occurrences within a visit sequence collapse automatically to the first-occurrence order by Lemma~\ref{lem:dup-invariance}). The 5 equations of Group 4 are the five label-uniform pass-through two-valued structural equations of Proposition~\ref{prop:structural-props} and Corollary~\ref{cor:four-to-two-order} at $(K, L) = (3, 4)$, namely $\mathcal{E}_{\mathsf{ne}} \coloneqq \mathcal{E}_{\mathsf{ne}}(\sfO)$, $\mathcal{E}_{\mathsf{sortedO}} \coloneqq \mathcal{E}_{\mathsf{phys}}(\sfV, \sfO)$, $\mathcal{E}_{\mathsf{sortedR}} \coloneqq \mathcal{E}_{\mathsf{phys}}(\sfV, \sfR)$, $\mathcal{E}_{\mathsf{syncVU}} \coloneqq \mathcal{E}_{\mathsf{same}}(\sfO; \sfV, \sfU)$, and $\mathcal{E}_{\mathsf{syncUV}} \coloneqq \mathcal{E}_{\mathsf{same}}(\sfO; \sfU, \sfV)$; they force $M \ge 1$, force the first-occurrence orders of $\sfO$ and $\sfR$ both to agree with the physical order $1 < \cdots < M$, and force the first-occurrence orders of $\sfV$ and $\sfU$ to agree with some common visit order $p_1 \prec \cdots \prec p_M$, and thereby they reduce $T$ to the canonical encoding $T_{\mathfrak{A}}$ ($\mathfrak{A} = (M, \Lambda, \prec)$) on all pass-through two-valued queries. Written out explicitly, they are as follows.
\begin{itemize}
  \item \textbf{(S0) Non-emptiness (1 equation)}: $\mathcal{E}_{\mathsf{ne}}$ hands out the constant $1$ (accept) to the $\sfO$-slots of all sites and scans $w_\sfO(a)$ with terminal value $0$, thereby checking that there is at least one active site ($M \ge 1$) (this is the $\mathcal{E}_{\mathsf{ne}}(\sfO)$ of Proposition~\ref{prop:structural-props}(1)).
  \begin{align*}
    \mathcal{E}_{\mathsf{ne}} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_0,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\bigl(k,\; \lambda z : \tyo.\, c(a),\; \mathrm{id}_U,\; \mathrm{id}_U,\; \mathrm{id}_U\bigr), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; w_\sfO(a),\;
      c(a)\Bigr).
  \end{align*}
  \item \textbf{(S1) Sorting channels $\sfO$ and $\sfR$ into the sequence order (2 equations)}: $\mathcal{E}_{\mathsf{sortedO}}$ and $\mathcal{E}_{\mathsf{sortedR}}$ are, respectively, the two-channel forms $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfO)$ and $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfR)$ of Proposition~\ref{prop:structural-props}(4); from the outer scan along $\sfV$ they re-enter into state $\pi_1$ at each active site $x$ and check whether a site $y > x$ to the right in the physical order appears before $x$ in $\sfO$ (or $\sfR$). This forces $\mathrm{dedup}(W_\sfO)$ and $\mathrm{dedup}(W_\sfR)$ both to agree with the physical order $(1, \dots, M)$.
  \begin{align*}
    \mathcal{E}_{\mathsf{sortedO}} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_0,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\Bigl(k,\;
        \lambda z : \tyo.\, k\,z\,a\,z, \\
      &\qquad\qquad\quad
        \lambda x : \tyo.\, \mathit{cb}\bigl(\kappa_1(k), \lambda u : \tyo.\, x, \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U\bigr),\;
        \mathrm{id}_U,\; \mathrm{id}_U\Bigr), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfV(c(a))\bigr)\,\bigl(w_\sfO(a)\bigr)\,a,\;
      c(a)\Bigr), \\
    \mathcal{E}_{\mathsf{sortedR}} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_0,\;
      \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\Bigl(k,\;
        \mathrm{id}_U, \\
      &\qquad\qquad\quad
        \lambda x : \tyo.\, \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \mathrm{id}_U, \mathrm{id}_U, \lambda u : \tyo.\, x\bigr),\;
        \mathrm{id}_U,\;
        \lambda z : \tyo.\, k\,z\,a\,z\Bigr), \\
      &\qquad\qquad\quad \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfV(c(a))\bigr)\,\bigl(w_\sfR(a)\bigr)\,a,\;
      c(a)\Bigr).
  \end{align*}
  \item \textbf{(S2) Synchronizing the visit orders of channels $\sfV$ and $\sfU$ (2 equations)}: $\mathcal{E}_{\mathsf{syncVU}}$ and $\mathcal{E}_{\mathsf{syncUV}}$ are, respectively, the three-channel forms $\mathcal{E}_{\mathsf{same}}(\sfO; \sfV, \sfU)$ and $\mathcal{E}_{\mathsf{same}}(\sfO; \sfU, \sfV)$ of Proposition~\ref{prop:structural-props}(5); from the outer scan along $\sfO$ they re-enter in two levels, at $x$ and at $y > x$, and $\mathcal{E}_{\mathsf{syncVU}}$ checks ``if $y$ comes before $x$ in $\sfV$, then it does so in $\sfU$ as well'', while $\mathcal{E}_{\mathsf{syncUV}}$ checks the converse implication. Together, the two force $\mathrm{dedup}(W_\sfV) = \mathrm{dedup}(W_\sfU)$ and uniquely determine a common visit order $p_1 \prec \cdots \prec p_M$ on $[M]$.
  \begin{align*}
    \mathcal{E}_{\mathsf{syncVU}} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_0, \\
      &\qquad \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\Bigl(k,\;
        \lambda x : \tyo.\, \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \lambda u : \tyo.\, x, \bot_U, \mathrm{id}_U\bigr), \\
      &\qquad\quad
        \lambda b : \tyo.\, k\,b\,\bigl(\mathit{cb}(\kappa_2(k), \mathrm{id}_U, \mathrm{id}_U, \lambda u : \tyo.\, b, \mathrm{id}_U)\bigr)\,b,\;
        \mathrm{id}_U,\; \mathrm{id}_U\Bigr), \\
      &\qquad \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfO(c(a))\bigr)\,\bigl(w_\sfV(a)\bigr)\,\bigl(w_\sfU(a)\bigr),\;
      c(a)\Bigr), \\
    \mathcal{E}_{\mathsf{syncUV}} &\coloneqq \mathrm{Eq}_{\mathrm{unif}}\Bigl(m;\; \pi_0, \\
      &\qquad \lambda k : D.\, \lambda \mathit{cb} : C.\; \mathit{cb}\Bigl(k,\;
        \lambda x : \tyo.\, \mathit{cb}\bigl(\kappa_1(k), \mathrm{id}_U, \bot_U, \lambda u : \tyo.\, x, \mathrm{id}_U\bigr),\;
        \mathrm{id}_U, \\
      &\qquad\quad
        \lambda b : \tyo.\, k\,b\,\bigl(\mathit{cb}(\kappa_2(k), \mathrm{id}_U, \lambda u : \tyo.\, b, \mathrm{id}_U, \mathrm{id}_U)\bigr)\,b,\;
        \mathrm{id}_U\Bigr), \\
      &\qquad \lambda k : D.\, \lambda \vec{w} : U^4.\; k\,\bigl(w_\sfO(c(a))\bigr)\,\bigl(w_\sfU(a)\bigr)\,\bigl(w_\sfV(a)\bigr),\;
      c(a)\Bigr).
  \end{align*}
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:base-extraction}]
\textbf{(A) Soundness.} Suppose that $\vdash T : \tau_X(m)$ satisfies all 32 equations of $\mathcal{E}_{\mathrm{base}}(m)$. By Lemma~\ref{lem:physical-prefix} and Lemma~\ref{lem:stable-common-support}, the first 11 equations yield $H = \{h_1 < \cdots < h_M\} \subseteq [N]$ ($M = |H|$, $h_0 \coloneqq 0$, $h_{M+1} \coloneqq N + 1$). Renumbering $H$ via $\iota : H \arr [M]$ ($h_t \mapsto t$), we define $\Lambda \coloneqq (\ell_{h_1}, \dots, \ell_{h_M}) \in [m]^M$ and sequences $W_\omega \coloneqq \iota(\mathrm{seq}(\omega)) \in [M]^*$, which satisfy $\supp(W_\omega) = [M]$ ($\omega \in J$), and form the four-channel structure $\mathfrak{S} \coloneqq (M, \Lambda, (W_\sfO, W_\sfV, W_\sfU, W_\sfR))$.

First, fix any closed tuple $\vec M=(M_{\mathrm{root}},\allowbreak M_1,\allowbreak\dots,\allowbreak M_m,\allowbreak M_{\mathrm{rd}})$ whose allocators $\mathcal A_i=\sem{M_i}$ satisfy~\eqref{eq:state-forwarding}, and let $\mathcal R=\sem{M_{\mathrm{rd}}}$. We compare $B_p$ of~\eqref{eq:prefix-decomp} with the body $B'_t$ ($h_t\le p<h_{t+1}$) of $T^{(3)}_{\mathfrak S}$ of~\eqref{eq:chain-term}. In both environments $\rho_p,\rho'_t$, we assign to $A_i$ the value $\mathcal A_i$, to $\mathit{rd}$ the value $\mathcal R$, and to $d=s'_0$ an arbitrary $g_0$. For each $u\in[t]$, we assign an arbitrary common value $(g_u,\vec\psi_u)$ to the variables $(s_{h_u},\vec f_{h_u})$ of $T$ and to those $(s'_u,\vec f'_u)$ of the chain. For $q\in[p]\setminus H$, in physical order, we set $\rho_q(s_q)=\sem{\mathit{St}_q}_{\rho_{q-1}}$, and $\rho_q(\vec f_q)$ is arbitrary. Here $\rho_q$ is the restriction of $\rho_p$ to $\Gamma_q$.

We show that $\sem{B_p}_{\rho_p}=\sem{B'_t}_{\rho'_t}$ for \emph{all} these assignments, backward from $p=N$. At $p=N$, by Lemma~\ref{lem:state-chain-and-coverage} the states at both ends agree, being $g_M$, and by Lemma~\ref{lem:stable-common-support}(1) and the renumbering the four slot compositions agree respectively. Hence all arguments passed to the same $\mathcal R$ are equal.

From the claim at $p$ we derive the claim at $p-1$. Fix the earlier environment, and let $k=\sem{\mathit{St}_p}_{\rho_{p-1}}$ and $\Phi=\sem{\lambda s_p\,\vec f_p.\,B_p}_{\rho_{p-1}}$. If $p\notin H$, then $\mathcal A_{\ell_p}(k,\Phi)=\Phi(k,\mathcal F_{\ell_p}(k,\Phi))$. Assigning this actual state and these actual slots to the new variables satisfies the condition of the induction hypothesis. On the side of the chain, $t$ and the environment are the same, so the result is $\sem{B'_t}_{\rho'_t}$. If $p=h_t\in H$, then by Lemma~\ref{lem:state-chain-and-coverage} $k=g_{t-1}$ (if necessary, the later assignments are extended in accordance with the conditions of the lemma). Let the callback of site $t$ of the chain be $\Phi'$. If an arbitrary state $s$ and four slots $\vec u$ are given in common to both bodies, then by the induction hypothesis for $g_t=s,\ \vec\psi_t=\vec u$ we get $\Phi(s,\vec u)=\Phi'(s,\vec u)$. By extensionality $\Phi=\Phi'$, and at both sites equal states and equal callbacks are passed to the same allocator $\mathcal A_{\ell_p}$, so the results are equal. At $p=0$, choosing $g_0=\sem{M_{\mathrm{root}}}$, we obtain
\begin{equation}\label{eq:T-equals-chain}
  \sem{T\,M_{\mathrm{root}}\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}}}
  \;=\;
  \sem{T^{(3)}_{\mathfrak{S}}\,M_{\mathrm{root}}\,M_1\,\cdots\,M_m\,M_{\mathrm{rd}}}.
\end{equation}

Group~4 (Equations~28--32) consists of the five pass-through two-valued equations $\mathcal{E}_{\mathsf{ne}}(\sfO)$, $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfO)$, $\mathcal{E}_{\mathsf{phys}}(\sfV, \sfR)$, $\mathcal{E}_{\mathsf{same}}(\sfO; \sfV, \sfU)$, and $\mathcal{E}_{\mathsf{same}}(\sfO; \sfU, \sfV)$, so by identity~\eqref{eq:T-equals-chain} all five of them transfer from $T$ to $T^{(3)}_{\mathfrak{S}}$. Since $\supp(W_\omega) = [M]$ for all $\omega \in J$, Corollary~\ref{cor:four-to-two-order} immediately yields $M \ge 1$ and a unique strict linear order $p_1 \prec \cdots \prec p_M$ on $[M]$ with the property that $\mathrm{dedup}(\mathfrak{S}) = \mathfrak{S}(\mathfrak{A})$ for $\mathfrak{A} \coloneqq (M, \Lambda, \prec)$. Hence, by Lemma~\ref{lem:dup-invariance}, for every pass-through two-valued query $\vec{M}$ we have
\begin{equation}\label{eq:chain-equals-dedup}
  \sem{T\,\vec{M}} \;=\; \sem{T^{(3)}_{\mathfrak{S}}\,\vec{M}} \;=\; \sem{T_{\mathfrak{A}}\,\vec{M}}.
\end{equation}

\medskip\noindent
\textbf{(B) Completeness.} Fix $\mathfrak A=(M,\Lambda,\prec)$. Each site of the canonical term takes the immediately preceding state as its input, and the end reads the last state and the compositions of the four slots. Each sequence is a permutation of $[M]$. $\mathsf{shape}(b)$ returns the terminal constant $b$. In $\mathsf{scrub}$ all slots are identities, so the value is $1+0=1$; in $\mathsf{word}(\omega)$ the $\omega$-slots that are read are all identities, so the value is $1$.

In $\mathsf{ring}(\alpha,\beta)$, the ordinary $\beta$-slots are all identities. When the $\alpha$-slot at an ordinary site $p$ is given $n$, the callback of $p$ is re-entered, and only at $p$ does the $\beta$-slot become $\mathrm{const}_n$. Before $p$ the $\beta$-slots stay frozen as identities, and after it identities are handed out to $\beta$ as well. Since the $\beta$-sequence contains $p$, the reader $w_\beta(w_\alpha(1))$ of this re-entry returns $n$ regardless of the inner value. Hence the ordinary $\alpha$-slots are all identities too, and the outer value is $1$.

In $\mathsf{state}$, the root state reaches the end unchanged. $\mathsf{mark}$ gives $\pi_q(\vec e_q(1))=1$, $\mathsf{rm}$ gives $1+\pi_q(0,0,0)=1$, and $\mathsf{hm}$ applies the projection with one $c$ applied, $\lambda p_0\,p_1\,p_2.\,c(p_q)$, to $(0,0,0)$ and returns $1$. In $\mathsf{wrap}$, the input of every site is $\pi_q$, so the $\sfO$-slot is $z\mapsto\pi_q(\vec e_q(z))=z$, and the values of the two readers are $1$ and $1+0=1$, respectively. In $\mathsf{paid}$, the ordinary state is $\pi_0$. When the $\sfO$-slot at $p$ is given $n$, $\kappa_1(\pi_0)=\pi_1$ passes through the subsequent chain and reaches the end. Only at $p$ is the $\sfV$-slot $\mathrm{const}_n$, the others being identities, and the $\sfV$-sequence visits $p$, so branch~1 returns $n$. Hence the ordinary $\sfO$-slots are all identities, and the value of branch~0 is $1+w_\sfO(0)=1$. The last 5 equations follow from the fact that the physical sequences and the visit sequences of the canonical term already have the two prescribed orders, together with Corollary~\ref{cor:four-to-two-order}. By Lemma~\ref{lem:ground-completeness}, the ground values above yield $\beqv$ with the right-hand side of each row.
\end{proof}

\section{Expressing Post's Correspondence Problem}\label{sec:pcp}

In this section, using only the combinatorial, first-order definitions of Section~\ref{sec:encoding} (Definitions~\ref{def:two-order-seq} and~\ref{def:2ols}) and without touching $\lambda$-terms at all, we reduce the binary Post correspondence problem to $\tols$.
\subsection{The Binary Post Correspondence Problem and Separator Insertion}\label{subsec:pcp-sep}

\begin{definition}[Binary Post correspondence problem]\label{def:pcp}
Let $\Sigma_{\mathrm{bin}} \coloneqq \{0, 1\}$, and write $\Sigma_{\mathrm{bin}}^+$ for the set of nonempty finite words over $\Sigma_{\mathrm{bin}}$. For a word $w = a_1 \cdots a_n \in \Sigma_{\mathrm{bin}}^+$ ($n \ge 1$), we write its length as $|w| = n$ and its $k$-th symbol, counted from 0, as $w[k] \coloneqq a_{k+1}$ ($0 \le k < n$). An instance of the \emph{binary Post correspondence problem} (binary PCP) is a finite list of pairs of nonempty binary words (\emph{tiles})
\[
  \mathcal{P} \;=\; \bigl((u_0, v_0),\, (u_1, v_1),\, \dots,\, (u_{t-1}, v_{t-1})\bigr) \qquad \bigl(t \ge 0,\;\; u_i, v_i \in \Sigma_{\mathrm{bin}}^+\bigr).
\]
A \emph{solution} of $\mathcal{P}$ is a nonempty sequence $(i_1, i_2, \dots, i_r) \in \{0, \dots, t-1\}^+$ of tile indices ($r \ge 1$; when $t = 0$, none exists) for which $u_{i_1} u_{i_2} \cdots u_{i_r} = v_{i_1} v_{i_2} \cdots v_{i_r}$. Post~\cite{Post1946} showed that this correspondence problem is undecidable for pairs of nonempty words over a two-letter alphabet.
\end{definition}

Given $\mathcal{P} = ((u_0, v_0), \dots, (u_{t-1}, v_{t-1}))$ ($t \ge 0$), let $\Sigma_\# \coloneqq \{0, 1, \#\}$, and define the injective word homomorphism $\mathrm{sep} : \Sigma_{\mathrm{bin}}^+ \arr \Sigma_\#^+$ characterwise by
\[
  \mathrm{sep}(0) \;\coloneqq\; \#0, \qquad \mathrm{sep}(1) \;\coloneqq\; \#1.
\]
For each tile $i \in \{0, \dots, t-1\}$, set
\[
  U_i \coloneqq \mathrm{sep}(u_i), \quad V_i \coloneqq \mathrm{sep}(v_i), \quad
  n_i \coloneqq |U_i| = 2|u_i| \ge 2, \quad w_i \coloneqq n_i + |V_i| = 2(|u_i| + |v_i|) \ge 4,
\]
and let $d \coloneqq \sum_{i=0}^{t-1} w_i$ (when $t = 0$, $d = 0$). By injectivity of $\mathrm{sep}$, $\mathcal{P}$ has a solution if and only if $((U_0, V_0), \dots, (U_{t-1}, V_{t-1}))$ has a solution. The crucial point is that, in every concatenated word $U_{i_1}\cdots U_{i_r}$ or $V_{i_1}\cdots V_{i_r}$, the odd-numbered positions carry $\#$ and the even-numbered positions carry symbols of $\{0, 1\}$. Hence \emph{in neither concatenated word are two adjacent symbols ever equal}.

We introduce an alphabet $\mathrm{Lab}(\mathcal{P})$ of size $m \coloneqq 3 + d \ge 3$. It consists of three \emph{source labels} $(S_0, S_1, S_\#)$ followed by $d$ \emph{tile-offset labels} $\mathsf{pos}(i, k)$ ($0 \le i < t,\; 0 \le k < w_i$) arranged in the lexicographic order of $(i, k)$:
\begin{equation}\label{eq:labels}
  \mathrm{Lab}(\mathcal{P}) \;\coloneqq\;
  \bigl(\, S_0,\; S_1,\; S_\#,\;\; (\mathsf{pos}(i, k))_{0 \le i < t,\; 0 \le k < w_i} \,\bigr),
\end{equation}
In $\mathrm{Lab}(\mathcal{P})$, we identify the $r$-th entry with $r \in [m]$. We write $L_{\mathrm{tile}} \coloneqq \{\mathsf{pos}(i, k) \mid 0 \le i < t,\; 0 \le k < w_i\}$, and assign to each $z = \mathsf{pos}(i, k) \in L_{\mathrm{tile}}$ its track $\mathrm{tr}(z) \in \{\mathrm{up}, \mathrm{lo}\}$ and its character $\chi(z) \in \Sigma_\#$ by
\[
  \bigl(\mathrm{tr}(\mathsf{pos}(i, k)),\; \chi(\mathsf{pos}(i, k))\bigr) \;\coloneqq\;
  \begin{cases}
    (\mathrm{up},\; U_i[k]) & (0 \le k < n_i), \\
    (\mathrm{lo},\; V_i[k - n_i]) & (n_i \le k < w_i).
  \end{cases}
\]
We define the label subsets
\begin{align*}
  L_{\mathrm{src}} &\coloneqq \{S_0, S_1, S_\#\}, &
  L_{\mathrm{tile}}(a) &\coloneqq \{z \in L_{\mathrm{tile}} \mid \chi(z) = a\}\;\;(a \in \Sigma_\#), \\
  L_{\mathrm{first}} &\coloneqq \{\mathsf{pos}(i, 0) \mid 0 \le i < t\}, &
  L_{\mathrm{last}} &\coloneqq \{\mathsf{pos}(i, w_i - 1) \mid 0 \le i < t\}, \\
  L_{\mathrm{up}} &\coloneqq \{z \in L_{\mathrm{tile}} \mid \mathrm{tr}(z) = \mathrm{up}\}, &
  L_{\mathrm{lo}} &\coloneqq \{z \in L_{\mathrm{tile}} \mid \mathrm{tr}(z) = \mathrm{lo}\}.
\end{align*}
For a word $w = a_1 \cdots a_n \in \Sigma_\#^+$ we write $\mathrm{srcSeq}(w) \coloneqq (S_{a_1}, \dots, S_{a_n})$, and for $0 \le i < t$ we write $\mathrm{block}(i) \coloneqq (\mathsf{pos}(i, 0), \dots, \mathsf{pos}(i, w_i - 1))$.

\subsection{Encoding by Constraints, and the Proof of Soundness and Completeness}\label{subsec:pcp-reduction}

The idea of the encoding is simple. First, transition constraints on the sequence order, together with the constraint $\mathsf{First}_\prec(L_{\mathrm{src}})$ that the visit order starts with a source label, force $\Lambda$ to consist of a nonempty prefix of source labels $\mathrm{srcSeq}(a_1 \cdots a_n)$ followed by a nonempty concatenation of complete tile blocks $\mathrm{block}(i_1) \cdots \mathrm{block}(i_r)$. Second, if we constrain the forward-cutoff $\prec$-interval of each source position $q \in [n]$ to contain at least one position of the upper track and at least one position of the lower track, then the source positions are automatically ordered as $1 \prec 2 \prec \cdots \prec n$, and each of the upper and lower tracks, on which the physical order and the visit order agree, is divided into $n$ nonempty contiguous segments. Furthermore, $\mathsf{GapEmpty}$ forces the $q$-th segment of both tracks to contain only positions with the character $a_q$. Because of $\mathrm{sep}$, two adjacent characters on the same track are never equal, so every segment has length $1$, and the two concatenated words of the upper and lower tracks both coincide with $a_1 \cdots a_n$.

\begin{lemma}[Unique factorization into a source prefix and complete tile blocks]\label{lem:lexical-factorization}
If a labeled sequence with a visit order $\mathfrak{A} = (M, \Lambda, \prec)$ over $[m]$ satisfies the $3 + d - t$ constraints
\begin{gather*}
  \mathsf{First}_\prec(L_{\mathrm{src}}),\qquad
  \mathsf{Next}(L_{\mathrm{src}},\, L_{\mathrm{src}} \cup L_{\mathrm{first}},\, 0),\qquad
  \mathsf{Next}(L_{\mathrm{last}},\, L_{\mathrm{first}},\, 1), \\
  \bigl(\mathsf{Next}(\{\mathsf{pos}(i, k)\},\, \{\mathsf{pos}(i, k+1)\},\, 0)\bigr)_{0 \le i < t,\; 0 \le k < w_i - 1},
\end{gather*}
then $t \ge 1$, and there exist a unique nonempty word $w = a_1 \cdots a_n \in \Sigma_\#^+$ ($n \ge 1$) and a unique nonempty sequence of tiles $(i_1, \dots, i_r) \in \{0, \dots, t-1\}^+$ ($r \ge 1$) such that
\[
  \Lambda \;=\; \mathrm{srcSeq}(w) \,\cdot\, \mathrm{block}(i_1) \,\cdot\, \cdots \,\cdot\, \mathrm{block}(i_r).
\]
\end{lemma}

\begin{proof}
By $\mathsf{First}_\prec(L_{\mathrm{src}})$, the $\prec$-minimum $p_1 \in [M]$ satisfies $\Lambda(p_1) \in L_{\mathrm{src}}$. Neither $L_{\mathrm{last}}$ nor any internal tile-offset position $\mathsf{pos}(i, k)$ ($k < w_i - 1$) permits a successor in $L_{\mathrm{src}}$, so once $\Lambda$ enters $L_{\mathrm{tile}}$ it never returns to $L_{\mathrm{src}}$. Since $L_{\mathrm{src}}$ occurs at $p_1$, $\Lambda(1)$ itself also belongs to $L_{\mathrm{src}}$, and the positions of $L_{\mathrm{src}}$ form a nonempty prefix $\{1, \dots, n\}$ ($1 \le n \le M$). In $\mathsf{Next}(L_{\mathrm{src}}, L_{\mathrm{src}} \cup L_{\mathrm{first}}, 0)$, the flag $e = 0$ forbids $\Lambda(M) \in L_{\mathrm{src}}$, so $n < M$ and $\Lambda(n+1) \in L_{\mathrm{first}}$ (hence $L_{\mathrm{first}} \neq \emptyset$ and $t \ge 1$). From $\Lambda(n+1) = \mathsf{pos}(i_1, 0) \in L_{\mathrm{first}}$, the $w_{i_1} - 1$ internal $\mathsf{Next}$ constraints (all with $e = 0$) deterministically force the complete block $\mathrm{block}(i_1)$. After its last entry $\mathsf{pos}(i_1, w_{i_1}-1) \in L_{\mathrm{last}}$, the sequence either ends or, by $\mathsf{Next}(L_{\mathrm{last}}, L_{\mathrm{first}}, 1)$, moves again to $L_{\mathrm{first}}$. By induction, the factorization is completed.
\end{proof}

We now define $\mathcal{C}_{\mathcal{P}} \in \mathrm{Constr}(3 + d)^*$ as the list of $1 + (2 + d - t) + 4 + 3 = 10 + d - t$ constraints obtained by concatenating (P1)--(P4).
\begin{enumerate}[label=(P\arabic*)]
  \item \textbf{Minimum of the visit order (1 constraint)}: $\mathsf{First}_\prec(L_{\mathrm{src}})$.
  \item \textbf{Lexical block transitions ($2 + d - t$ constraints)}: $\mathsf{Next}(L_{\mathrm{src}},\, L_{\mathrm{src}} \cup L_{\mathrm{first}},\, 0)$ and $\mathsf{Next}(L_{\mathrm{last}},\, L_{\mathrm{first}},\, 1)$, and $\mathsf{Next}(\{\mathsf{pos}(i, k)\},\, \{\mathsf{pos}(i, k+1)\},\, 0)$, arranged in the lexicographic order of $(i, k)$ ($0 \le i < t,\; 0 \le k < w_i - 1$).
  \item \textbf{Ordering of the tracks and non-emptiness of the intervals (4 constraints)}: $\mathsf{Ord}(L_{\mathrm{up}})$, $\mathsf{Ord}(L_{\mathrm{lo}})$, $\mathsf{GapEx}(L_{\mathrm{src}}, L_{\mathrm{src}}, L_{\mathrm{up}})$, and $\mathsf{GapEx}(L_{\mathrm{src}}, L_{\mathrm{src}}, L_{\mathrm{lo}})$.
  \item \textbf{Monochromaticity of the intervals for both tracks together (3 constraints)}: $\mathsf{GapEmpty}\bigl(L_{\mathrm{src}},\, \{S_a\},\, L_{\mathrm{tile}} \setminus L_{\mathrm{tile}}(a)\bigr)$ for $a = 0, 1, \#$.
\end{enumerate}
(Every $\mathsf{GapEx}$ and $\mathsf{GapEmpty}$ constraint in (P3)--(P4) satisfies $A \subseteq L_{\mathrm{src}} = S$ and $L_{\mathrm{src}} \cap L_{\mathrm{tile}} = \emptyset$, so $\mathcal{C}_{\mathcal{P}}$ is syntactically well-formed.)

\begin{theorem}[Many-one reduction from binary PCP to $\tols$]\label{thm:pcp-to-2ols}
The computable function $\Pi(\mathcal{P}) \coloneqq (3 + d,\, \mathcal{C}_{\mathcal{P}}) \in \mathrm{Inst}$ satisfies, for every instance $\mathcal{P}$ of binary PCP,
\[
  \mathcal{P} \text{ has a solution}
  \quad \Longleftrightarrow \quad
  \Pi(\mathcal{P}) \in \tols
\]
In particular, $\tols$ is undecidable.
\end{theorem}

\begin{proof}
\textbf{($\Leftarrow$ Soundness)} Suppose that $\mathfrak{A} = (M, \Lambda, \prec)$ satisfies all $10 + d - t$ constraints of $\mathcal{C}_{\mathcal{P}}$. By (P1)--(P2) and Lemma~\ref{lem:lexical-factorization}, $t \ge 1$, and $\Lambda = \mathrm{srcSeq}(w) \cdot \mathrm{block}(i_1)\cdots\mathrm{block}(i_r)$ for a unique $w = a_1 \cdots a_n \in \Sigma_\#^+$ ($n \ge 1$) and $(i_1, \dots, i_r) \in \{0, \dots, t-1\}^+$ ($r \ge 1$). Hence $[M]$ is partitioned into the source prefix $\mathrm{Pos}_{\mathrm{src}} = \{1, \dots, n\}$ ($\Lambda(q) = S_{a_q}$), the upper-track positions $\mathrm{Pos}_{\mathrm{up}}$, and the lower-track positions $\mathrm{Pos}_{\mathrm{lo}}$. Reading $\mathrm{Pos}_{\mathrm{up}}$ and $\mathrm{Pos}_{\mathrm{lo}}$ in increasing sequence order $<$ gives $U_{i_1}\cdots U_{i_r}$ and $V_{i_1}\cdots V_{i_r}$, respectively, and every $q \in [n]$ and $y \in \mathrm{Pos}_{\mathrm{up}} \cup \mathrm{Pos}_{\mathrm{lo}}$ satisfy $q \le n < y$.

By $\mathsf{GapEx}(L_{\mathrm{src}}, L_{\mathrm{src}}, L_{\mathrm{up}})$ of (P3) and Remark~\ref{rem:gap-meaning}, the source positions satisfy
\[
  1 \;\prec\; 2 \;\prec\; \cdots \;\prec\; n,
\]
and (P1) forces $1 = \min_\prec [M]$. Hence, for each track $\mathsf{tr} \in \{\mathrm{up}, \mathrm{lo}\}$, every $y \in \mathrm{Pos}_{\mathsf{tr}}$ satisfies $1 \prec y$. Therefore, classifying $y$ according to the largest index $q \in [n]$ satisfying $q \prec y$ partitions $\mathrm{Pos}_{\mathsf{tr}}$ into $n$ pairwise disjoint intervals
\[
  I_{\mathsf{tr}}(q) \;\coloneqq\;
  \begin{cases}
    \{\, y \in \mathrm{Pos}_{\mathsf{tr}} \mid q \prec y \prec q + 1 \,\} & (1 \le q < n), \\
    \{\, y \in \mathrm{Pos}_{\mathsf{tr}} \mid n \prec y \,\} & (q = n).
  \end{cases}
\]
For all $y \in \mathrm{Pos}_{\mathsf{tr}}$ we have $q < y$, and $\min_\prec \{t > q \mid t \in \mathrm{Pos}_{\mathrm{src}}\} = q + 1$ for $q < n$ (for $q = n$, the set is empty); hence $y \in I_{\mathsf{tr}}(q) \iff \mathrm{Gap}_{L_{\mathrm{src}}, L_{\mathsf{tr}}}(q, y)$ holds for all $q \in [n]$ and $y \in [M]$. By $\mathsf{Ord}(L_{\mathsf{tr}})$ of (P3), $<$ and $\prec$ agree on $\mathrm{Pos}_{\mathsf{tr}}$, so $I_{\mathsf{tr}}(1), \dots, I_{\mathsf{tr}}(n)$ partition $\mathrm{Pos}_{\mathsf{tr}}$ along $<$ into $n$ \emph{contiguous} segments. Indeed, if $y_1 < y_2 < y_3$ in $\mathrm{Pos}_{\mathsf{tr}}$ and $y_1, y_3 \in I_{\mathsf{tr}}(q)$, then $y_1 \prec y_2 \prec y_3$ gives $y_2 \in I_{\mathsf{tr}}(q)$; and for $q < q'$, if $y \in I_{\mathsf{tr}}(q)$ and $y' \in I_{\mathsf{tr}}(q')$, then $y \prec q + 1 \preceq q' \prec y'$, so $y < y'$.

For each $q \in [n]$ ($\Lambda(q) = S_{a_q}$), $\mathsf{GapEx}(L_{\mathrm{src}}, L_{\mathrm{src}}, L_{\mathsf{tr}})$ guarantees $I_{\mathsf{tr}}(q) \neq \emptyset$, and $\mathsf{GapEmpty}(L_{\mathrm{src}}, \{S_{a_q}\}, L_{\mathrm{tile}} \setminus L_{\mathrm{tile}}(a_q))$ of (P4) guarantees that every position of $I_{\mathsf{tr}}(q)$ carries the character $a_q$. Under $\mathrm{sep}$, no two adjacent positions of $\mathrm{Pos}_{\mathsf{tr}}$ carry the same character, so every nonempty monochromatic contiguous segment has size $|I_{\mathsf{tr}}(q)| = 1$. Hence both tracks spell $a_1 \cdots a_n = w$, so $U_{i_1}\cdots U_{i_r} = w = V_{i_1}\cdots V_{i_r}$, and by injectivity of $\mathrm{sep}$ we obtain $u_{i_1}\cdots u_{i_r} = v_{i_1}\cdots v_{i_r}$.

\medskip\noindent
\textbf{($\Rightarrow$ Completeness)} Conversely, if $u_{i_1}\cdots u_{i_r} = v_{i_1}\cdots v_{i_r}$ ($r \ge 1$), let $w = a_1 \cdots a_n \coloneqq U_{i_1}\cdots U_{i_r} = V_{i_1}\cdots V_{i_r}$ ($n \ge 2$), and take the sequence $\Lambda \coloneqq \mathrm{srcSeq}(w) \cdot \mathrm{block}(i_1)\cdots\mathrm{block}(i_r)$ of length $M = 3n$. Writing $\mathrm{Pos}_{\mathrm{up}} = \{b^{\mathrm{up}}_1 < \cdots < b^{\mathrm{up}}_n\}$ and $\mathrm{Pos}_{\mathrm{lo}} = \{b^{\mathrm{lo}}_1 < \cdots < b^{\mathrm{lo}}_n\}$, we define the order $\prec$ on $[M]$ by
\[
  1 \;\prec\; b^{\mathrm{up}}_1 \;\prec\; b^{\mathrm{lo}}_1 \;\prec\;
  2 \;\prec\; b^{\mathrm{up}}_2 \;\prec\; b^{\mathrm{lo}}_2 \;\prec\;
  \cdots \;\prec\;
  n \;\prec\; b^{\mathrm{up}}_n \;\prec\; b^{\mathrm{lo}}_n.
\]
Then $\min_\prec [M] = 1$ ($\Lambda(1) = S_{a_1} \in L_{\mathrm{src}}$) satisfies (P1), the block structure satisfies (P2), and the monotonicity of $b^{\mathrm{up}}_q$ and $b^{\mathrm{lo}}_q$ satisfies $\mathsf{Ord}(L_{\mathrm{up}})$ and $\mathsf{Ord}(L_{\mathrm{lo}})$. Furthermore, for each $q \in [n]$, the tile witnesses satisfying $\mathrm{Gap}_{L_{\mathrm{src}}, L_{\mathrm{tile}}}(q, y)$ are exactly $\{b^{\mathrm{up}}_q, b^{\mathrm{lo}}_q\}$ (both carrying the character $a_q$), so all the $\mathsf{GapEx}$ and $\mathsf{GapEmpty}$ constraints of (P3)--(P4) are satisfied.
\end{proof}

\section{The Main Theorem, Single-Equation Variants, and Decidable Boundaries}\label{sec:consequences}
\subsection{Proof of Theorem~\ref{thm:main}, and Undecidability of the Single-Argument and Single-Equation Versions}\label{subsec:main-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Composing the computable reductions $\Pi$ (Theorem~\ref{thm:pcp-to-2ols}) and $\Psi$ (Theorem~\ref{thm:2ols-to-matching}) gives $\mathrm{Red}(\mathcal{P}) \coloneqq \Psi(\Pi(\mathcal{P}))$. It maps any instance $\mathcal{P}$ of binary PCP with $t$ tiles (with total number of characters of all tiles after separator insertion $d = \sum_{i=0}^{t-1} w_i$ and number of labels $m = 3 + d$) to a fifth-order matching system over $\Sigma_1 = \{a, c\}$ on $\tau_X(3 + d)$ with targets in $\{a, c(a)\}$, consisting of $32 + (10 + d - t) = 42 + d - t$ equations (for example, the two-tile instance $((0, 01), (10, 0))$ has $t = 2$, $d = 12$, and $m = 15$, and gives 52 equations, of which 1 has target $a$ and 51 have target $c(a)$). By Theorems~\ref{thm:pcp-to-2ols} and~\ref{thm:2ols-to-matching}, $\mathcal{P}$ has a solution if and only if $\Pi(\mathcal{P}) \in \tols$, which holds if and only if $\mathrm{Red}(\mathcal{P})$ has a closed solution. Undecidability follows from Post's theorem~\cite{Post1946}.
\end{proof}

\begin{lemma}[Order-preserving higher-order pairing]\label{lem:unary-packing}
For any simple types $\alpha = \vec{\alpha} \arr \tyo$ and $\beta = \vec{\beta} \arr \tyo$ ($\vec{\alpha}, \vec{\beta}$ may be empty), set $\mathsf{Sel} \coloneqq \tyo \arr \tyo \arr \tyo$ ($\ord(\mathsf{Sel}) = 2$) and $\alpha \otimes \beta \coloneqq \mathsf{Sel} \arr \vec{\alpha} \arr \vec{\beta} \arr \tyo$. Then $\ord(\alpha \otimes \beta) = \max(3, \ord(\alpha), \ord(\beta))$, and there exist closed terms $\mathsf{pair}_{\alpha,\beta} : \alpha \arr \beta \arr (\alpha \otimes \beta)$, $\pi^{(1)}_{\alpha,\beta} : (\alpha \otimes \beta) \arr \alpha$, and $\pi^{(2)}_{\alpha,\beta} : (\alpha \otimes \beta) \arr \beta$ over $\Sigma_1$ with the property that $\pi^{(j)}_{\alpha,\beta}(\mathsf{pair}_{\alpha,\beta}\,M_1\,M_2) \beqv M_j$ ($j \in \{1, 2\}$) for all open terms $M_1 : \alpha$, $M_2 : \beta$.
\end{lemma}

\begin{proof}
Define $\mathsf{dummy}_{\vec{\tau}\arr\tyo} \coloneqq \lambda \vec{x} : \vec{\tau}.\, a$; when $\vec{\gamma} = (\gamma_1, \dots, \gamma_r)$, write $\vec{\mathsf{dummy}}_{\vec{\gamma}}$ for the sequence $\mathsf{dummy}_{\gamma_1}\,\cdots\,\mathsf{dummy}_{\gamma_r}$; and set
\begin{align*}
  \mathsf{pair}_{\alpha,\beta} &\coloneqq \lambda u : \alpha.\, \lambda v : \beta.\, \lambda s : \mathsf{Sel}.\, \lambda \vec{x} : \vec{\alpha}.\, \lambda \vec{y} : \vec{\beta}.\; s\,(u\,\vec{x})\,(v\,\vec{y}), \\
  \pi^{(1)}_{\alpha,\beta} &\coloneqq \lambda p : \alpha \otimes \beta.\, \lambda \vec{x} : \vec{\alpha}.\; p\,(\lambda z_1\,z_2 : \tyo.\, z_1)\,\vec{x}\,\vec{\mathsf{dummy}}_{\vec{\beta}}, \\
  \pi^{(2)}_{\alpha,\beta} &\coloneqq \lambda p : \alpha \otimes \beta.\, \lambda \vec{y} : \vec{\beta}.\; p\,(\lambda z_1\,z_2 : \tyo.\, z_2)\,\vec{\mathsf{dummy}}_{\vec{\alpha}}\,\vec{y}.
\end{align*}
Direct $\beta$-conversion and outer $\eta$-conversion verify the two projection equations, and the order equation $\ord(\alpha \otimes \beta) = \max(3, \ord(\alpha), \ord(\beta))$ follows immediately from Definition~\ref{def:order}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:variants}]
\textbf{(i) Single-argument fifth-order systems.} Using Lemma~\ref{lem:unary-packing}, we define, for lists of types, $P([])=\mathsf{Sel}\arr\tyo$ and $P(\tau::\vec\sigma)=\tau\otimes P(\vec\sigma)$. The corresponding tuples of terms are bundled as follows.
\[
 \mathsf{bundle}([])=\lambda s:\mathsf{Sel}.\,a,\qquad
 \mathsf{bundle}(u::\vec v)=\mathsf{pair}_{\tau,P(\vec\sigma)}\,u\,(\mathsf{bundle}(\vec v))
 \quad(u:\tau,\ \vec v:\vec\sigma).
\]
The $j$-th projection $\mathrm{proj}_j$ applies the second projection $j-1$ times and the first projection once, each at the corresponding pair type. Repeating the projection equations of the lemma gives $\mathrm{proj}_j(\mathsf{bundle}(\vec u))\beqv u_j$. Also, from $\ord(P([]))=3$ and the order formula for pairs, induction on the length of the list gives $\ord(P(\vec\tau)\arr\tyo)=\max(4,\ord(\vec\tau\arr\tyo))$. Hence, bundling the $m+2$ arguments of $\tau_X(m)=\vec\tau\arr\tyo$, the type $B=P(\vec\tau)$ satisfies $\ord(B\arr\tyo)=5$. The input of each row is taken to be $\mathsf{bundle}(\vec u_i)$. For an original solution $T$, $\lambda b:B.\,T\,(\mathrm{proj}_1\,b)\cdots(\mathrm{proj}_{m+2}\,b)$ solves each row by the above projection equations. Conversely, for a solution $T'$ of the bundled system, $\lambda\vec x.\,T'(\mathsf{bundle}(\vec x))$ reduces in each row to $T'(\mathsf{bundle}(\vec u_i))$, and hence solves the original system.

\textbf{(ii) A single equation of functional type over $\Sigma_1$.} Given a system $L_q[X] \stackrel{?}{\beqv} V_q : \tyo$ ($q \in [Q]$) on $X : \vec{\tau} \arr \tyo$, when $Q \ge 1$ we pack it into the single equation
\[
  \bigl(\lambda h : \tyo^Q \arr \tyo.\; h\,L_1[X]\,\cdots\,L_Q[X]\bigr)
  \;\stackrel{?}{\beqv}\;
  \bigl(\lambda h : \tyo^Q \arr \tyo.\; h\,V_1\,\cdots\,V_Q\bigr)
  \;:\; (\tyo^Q \arr \tyo) \arr \tyo
\]
Congruence gives the forward implication, and applying both sides to the $q$-th projection $\lambda z_1 \dots z_Q : \tyo.\, z_q$ gives the converse. When $Q=0$, we use $(\lambda h : \tyo.\, X\,\vec{\mathsf{dummy}}_{\vec{\tau}}) \stackrel{?}{\beqv} (\lambda h : \tyo.\, a)$. The original empty system and this equation are both solved by $\mathsf{dummy}_{\vec{\tau}\arr\tyo}$, so solvability agrees.

\textbf{(iii) A single ground-type equation over $\Sigma_2 = \{a, c, p\}$ and any free extension of it.} Let $\Sigma = \{a : \tyo, c : \tyo \arr \tyo, p : \tyo \arr \tyo \arr \tyo\} \sqcup \Delta$. Here $\Delta$ is an arbitrary collection of uninterpreted constants whose simple types are built from $\tyo$ and additional base sorts. For $Q \ge 1$, we form the single ground-type equation
\[
  p\,L_1[X]\,\bigl(p\,L_2[X]\,\cdots\,(p\,L_Q[X]\,a)\cdots\bigr)
  \;\stackrel{?}{\beqv}\;
  p\,V_1\,\bigl(p\,V_2\,\cdots\,(p\,V_Q\,a)\cdots\bigr)
  \;:\; \tyo
\]
A solution over $\Sigma_1$ of the original system solves this equation by congruence. Conversely, substitute any closed solution $T$ over $\Sigma$, and compare the $\beta\eta$-normal forms of both sides. A ground-type term $p\,U\,W$, once both arguments are normalized, has a normal form with head $p$, whose two arguments are the normal forms of $U,W$, respectively. Hence, comparing the first arguments of the normal forms of the left and right sides and repeating the same operation on the second arguments, we obtain $L_q[T]\beqv V_q$ over $\Sigma$ for all $q\in[Q]$.

Next we move types and terms simultaneously to $\Sigma_1$. Each base sort is mapped to $\tyo$, and arrows are kept as they are. Writing $\bar\sigma$ for the image of a type $\sigma$, we keep $a,c$ unchanged and map each $d:\sigma$ ($d=p$ or $d\in\Delta$) to $\mathsf{dummy}_{\bar\sigma}$. Variables are mapped to variables of the same name, and applications and abstractions to the applications and abstractions in which this map is also applied to the type annotations. Since the images of constants are closed terms, capture-avoiding substitution commutes with this map, by structural induction on terms. Hence the image of the $\beta$-axiom is a $\beta$-equation, and the free-variable condition of the $\eta$-axiom is also preserved, so derivations of $\beqv$ are preserved step by step. The type $\tau_X$, each $L_q[X]$, and $V_q$ are over $\Sigma_1$ and are fixed by this map. Hence the image $T_0:\tau_X$ of $T$ is a closed term, and $L_q[T_0]\beqv V_q$ holds in every row. When $Q=0$, we use $X\,\vec{\mathsf{dummy}}_{\vec{\tau}}\stackrel{?}{\beqv}a$; the empty system and this equation are both solved by $\mathsf{dummy}_{\vec\tau\arr\tyo}$.
\end{proof}

\begin{proposition}[The convention $\ord_0(\tyo) = 0$ and order $5$]\label{prop:zero-order-pad}
Under the convention $\ord_0(\tyo) = 0$ of Remark~\ref{rem:zero-order}, $\ord_0(\tau_X(m)) = 4$, but the padded unknown type $\widehat{\tau}_X(m) \coloneqq \tau_X(m) \arr \tau_X(m)$ satisfies $\ord_0(\widehat{\tau}_X(m)) = 5$. Supplying $\mathsf{dummy}_{\tau_X(m)}$ as an extra first argument in every equation preserves solvability (both in the multi-argument form and in the bundled single-argument form), and undecidability at $\ord_0 = 5$ is obtained.
\end{proposition}

\begin{proof}
If $\widehat{T}$ solves the padded system, then $\widehat{T}\,\mathsf{dummy}_{\tau_X(m)}$ solves the original system. Conversely, if $T$ solves the original system, then $\lambda z : \tau_X(m).\, T$ solves the padded system. Since $\ord(\tau_X(m))=5$, we have $\ord(\widehat\tau_X(m))=6$. For the single-argument form, we bundle once more, by Lemma~\ref{lem:unary-packing}, the whole new argument list $\vec\sigma$ including the extra leading argument. The input of each row becomes $\mathsf{bundle}(\mathsf{dummy}_{\tau_X(m)},\vec u_i)$, and the maps in both directions of the proof of Corollary~\ref{cor:variants}(i) preserve solvability. Since $\vec\sigma\arr\tyo=\widehat\tau_X(m)$, we have $\ord(P(\vec\sigma)\arr\tyo)=\max(4,6)=6$, so the bundled unknown type also has $\ord_0=5$.
\end{proof}

\subsection{Sharp Decidable Boundaries and Uncomputability of Solution Bounds}\label{subsec:boundary-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:boundaries}]
\textbf{(i) A single ground-type equation over the unary $\Sigma_1 = \{a, c\}$.} Consider an equation $M[X] \stackrel{?}{\beqv} \underline{n} : \tyo$ with a free variable $X : \vec{\tau} \arr \tyo$ of arbitrary order. Since $\Sigma_1$ has no branching constructor, by Definition~\ref{def:beta-eta}(a), removing the leading $c$'s from the $\beta$-normal form $M[X]^\beta : \tyo$ leaves either $M[X]^\beta = c^k(a) = \underline{k}$ (solvable if and only if $n = k$) or $M[X]^\beta = c^k(X\,U_1\,\cdots\,U_r)$ for some $k \in \Nat$. In the latter case, $\sem{M[T]} \ge k$ holds for every closed $T$, while if $n \ge k$, the constant term $T = \lambda y_1 \dots y_r.\, \underline{n - k}$ satisfies $M[T] \beqv \underline{n}$. Hence solvability reduces effectively to checking $n \ge k$.

\textbf{(ii) Fixing the unknown type (or bounding the order and the internal numbers of arguments) when the targets are $\{a, c(a)\}$.} Let $\mathcal{O} \coloneqq \{0, 1, 2^+\}$, $\widehat{c}(0) = 1$, and $\widehat{c}(1) = \widehat{c}(2^+) = 2^+$, and build the finite full function hierarchy $\mathcal{M}_{\mathcal{O}}(\tau)$ over $\mathcal{O}$. The truncation $\kappa : \Nat \arr \mathcal{O}$ ($\kappa(0) = 0$, $\kappa(1) = 1$, $\kappa(n+2) = 2^+$) lifts through its graph relation and relates the denotations $\sem{M} \in \mathcal{M}(\tau)$ and $\sem{M}_{\mathcal{O}} \in \mathcal{M}_{\mathcal{O}}(\tau)$ for every closed term $M$ over $\Sigma_1$. Since $\kappa^{-1}(0) = \{0\}$ and $\kappa^{-1}(1) = \{1\}$, whether $T\,u_{i,1}\cdots u_{i,k} \beqv v_i$ holds for $v_i \in \{a, c(a)\}$ is determined by $\sem{T}_{\mathcal{O}} \in \mathcal{M}_{\mathcal{O}}(\tau)$ alone. For each fixed type $\tau$, the set of elements of $\mathcal{M}_{\mathcal{O}}(\tau)$ definable over $\Sigma_1$ is finite, so some fixed height $\mathrm{bd}_\tau \in \Nat$ bounds the heights of representative closed $\beta$-normal terms for all definable elements. The procedure that enumerates the closed $\beta$-normal terms $\vdash T : \tau$ up to height $\mathrm{bd}_\tau$ (up to $\alpha$-equivalence, using the subformula property of $\beta$-normal terms with respect to types) and normalizes and checks each equation for each of them decides every system on $\tau$. Since this procedure contains $\mathrm{bd}_\tau$ as a constant, what we obtain here is decidability in the sense that for each $\tau$ a decision procedure exists; it gives no method for computing the value $\mathrm{bd}_\tau$ from $\tau$ (indeed, by (iii), no such computable bound exists). Likewise, there are only finitely many simple types with bounded order and bounded numbers of arguments of subtypes, so a procedure containing the maximum of $\mathrm{bd}_\tau$ over all of them as a constant decides that class.

\textbf{(iii) Uncomputability of a uniform bound on the height of solutions.} If a computable function $\mathrm{bd}$ bounded the height of the minimal $\beta$-normal solution for solvable single-argument fifth-order instances over $\Sigma_1$ (or depended computably on the unknown type $\tau$), then enumerating the closed $\beta$-normal terms up to height $\mathrm{bd}(\mathcal{I})$ would decide Corollary~\ref{cor:variants}(i), a contradiction.
\end{proof}

\section{Related Work}\label{sec:related}

\subsection{Decidable Fragments of Higher-Order Matching and the Order-5 Threshold}\label{subsec:rel-decidable}

Theorem~\ref{thm:main} draws a sharp line in the classical order hierarchy of higher-order $\beta\eta$-matching.
\begin{itemize}
  \item \emph{Orders $1$ through $4$}: Decidability holds at order~$1$ (syntactic matching), order~$2$ (Huet~\cite{Huet1976} and Huet and Lang~\cite{HuetLang1978} for a term language restricted to second order; in general Dowek~\cite{Dowek1994}), order~$3$ (Dowek~\cite{Dowek1994}), and order~$4$ (Padovani~\cite{Padovani2000}; for a single fourth-order interpolation equation, see also Comon and Jurski~\cite{ComonJurski1998}). Why does our construction start exactly at order~$5$? For a fourth-order unknown $X : \tau_1 \arr \cdots \arr \tau_k \arr \tyo$, in a $\beta$-normal solution every parameter $\tau_j$ has order at most~$3$, so, in callbacks of $\tau_j$, the variables $\lambda$-bound \emph{inside} them have order at most~$1$ (ground type $\tyo$). When the targets are $\{a, c(a)\}$, ground variables can carry only static values in $\{0, 1, 2^+\}$. They cannot act as composable transformers $f_{h,\omega} : \tyo \arr \tyo$ that are reordered along an independent visit permutation $\prec$ and re-entered via higher-order continuations. At order~$5$, by contrast, the fourth-order allocators $A = D \arr (D \arr U^4 \arr \tyo) \arr \tyo$ bind second-order unary transformers $f_{h,\omega} : U$ and at the same time receive a third-order continuation $\mathit{cb} : C$ that enables nested re-entry. This is precisely the obstacle of unbounded variable binding already pointed out qualitatively by Comon and Jurski~\cite[Section~8]{ComonJurski1998}.
  \item \emph{Constructor height $0$ versus height $1$}: Atomic matching, in which the signature consists of ground-type constants and the right-hand sides are also ground-type constants, is decidable at \emph{all} orders (Padovani~\cite{Padovani1996,Padovani2012}). Padovani's proof rests on the fact that, for problems whose right-hand sides are ground-type constants, closed terms can be replaced by observationally equivalent, structurally simple \emph{cellular} terms~\cite{Padovani2012}. Theorem~\ref{thm:main} shows that merely adding one unary constructor $c : \tyo \arr \tyo$ and making the targets $\{a, c(a)\}$ renders matching undecidable. In the proof of this paper, the values handled by the constraint queries of Section~\ref{sec:encoding} are only $0$ and $1$, and their evaluation takes place entirely in the two-valued monotone world $\{0, 1\}$ (Section~\ref{subsec:two-valued}). On the other hand, among the calibration equations of Section~\ref{sec:shape}, $\mathsf{word}$, $\mathsf{state}(q, \mathsf{hm})$, and $\mathsf{paid}$ require the value to be exactly $1$ and use the three-level distinction in $\Nat$ among $0$, $1$, and $\ge 2$ (the equations of the form $c(E) \beqv c(a)$ use only the distinction between $0$ and $1$ or more).
\end{itemize}

\subsection{\texorpdfstring{$\beta$}{Beta}-Matching, \texorpdfstring{$\lambda$}{Lambda}-Definability, Intersection Types, and Prior Decidability Claims}\label{subsec:rel-beta-stirling}

\paragraph*{Matching without $\eta$-conversion: $\beta$-matching.}
Loader~\cite{Loader2003} proved that higher-order $\beta$-matching (in which $\beqv$ is replaced by $=_\beta$) is undecidable, and Dudenhefner~\cite{Dudenhefner2026} gave a mechanized sixth-order proof in the pure $\lambda$-calculus without constants. These $\beta$-matching reductions rely essentially on syntactic guards that are not $\eta$-expanded and that distinguish extensionally equal terms. As Dudenhefner~\cite{Dudenhefner2026} points out, admitting $\eta$-conversion collapses these guards. St\o vring~\cite{Stovring2006} proved, via a thunk translation, that $\beta\eta$-matching is decidable if and only if $\beta$-matching restricted to solutions in $\eta$-long normal form is decidable. Theorem~\ref{thm:main} directly establishes undecidability for fifth-order $\beta\eta$-matching over $\{a, c\}$. This is one order lower than Dudenhefner's sixth-order bound for pure $\beta$-matching.

\paragraph*{$\lambda$-definability and inhabitation of intersection types.}
Loader~\cite{Loader2001} proved the undecidability of $\lambda$-definability in finite models with a seven-element ground carrier (see also Joly~\cite{Joly2005} and Salvati et al.~\cite{SalvatiMGB2012}), and Urzyczyn~\cite{Urzyczyn2009} proved that inhabitation of intersection types is undecidable already at rank 3. In both settings, the target specification may refer to semantic tables or intersection types that cannot be realized by closed $\lambda\Sigma$-terms. By contrast, in Definition~\ref{def:matching} the unknown $T$ is probed only with inputs that are closed terms over $\Sigma_1$. The work~\cite{DudenhefnerSchubert2026} proposes a method for encoding $\beta\eta$-matching that uses the decidability of inhabitation of intersection types of bounded dimension. If this encoding is effective, sound, and complete, then, whenever an upper bound on the required dimension can be computed from the input, matching can be decided by the decision procedure for inhabitation, which at fifth order contradicts Theorem~\ref{thm:main}. Therefore, if this encoding is effective, sound, and complete, the dimension it requires at fifth order admits no upper bound computable from the input.

\paragraph*{Prior decidability claim for higher-order $\beta\eta$-matching.}
Stirling~\cite{Stirling2009} (see also the later manuscript~\cite{Stirling2013}) claimed that higher-order $\beta\eta$-matching satisfies a computable small-solution bound and is therefore decidable at all orders. Theorem~\ref{thm:main} and Proposition~\ref{prop:boundaries}(iii) refute both the decidability claim and the small-solution property already at fifth order over $\Sigma_1 = \{a, c\}$. In Stirling's tree-checking game argument, large minimal solutions are shrunk by an \emph{unfolding} operation on non-contributing game stages belonging to a single variable family (\cite[Proposition~9.7, Theorem~9.11]{Stirling2009}, \cite[Definition~47, Theorem~37]{Stirling2013}). This transformation does not preserve solutions when a closure created by an unfolded call re-enters a callback leaf and triggers a constructor step at a stage outside the family under inspection. This is precisely the re-entrant callback mechanism that our fifth-order encoding exploits.

\subsection{Formal Verification}\label{subsec:formal}

The proof of Theorem~\ref{thm:main} is formalized in Lean~4 (version 4.34.1) in the accompanying artifact, available at \url{https://github.com/agent-tsukada/hom-lean}. Its main theorem, \texttt{HOM.Theorem16.reduction}, states that, for every binary PCP table, there is a nonempty index sequence whose upper and lower concatenations coincide if and only if the system of equations output by the construction of this paper has a closed solution. Terms are de Bruijn syntax trees with typed binders, substitution is capture-avoiding, and $\beqv$ is defined inductively as the $\beta\eta$-congruence of Definition~\ref{def:beta-eta}. It is also proved that the unknown has order $5$, that all arguments are closed, and that every right-hand side is literally $a$ or $c(a)$. A solving term in the forward direction, and a procedure extracting an index sequence from an arbitrary solution in the reverse direction, are constructed as Lean functions and proved correct. For undecidability, the artifact also proves the undecidability of binary PCP itself (by a reduction from finite WHILE programs and diagonalization), and shows that there is not even a Turing machine that halts and answers correctly only on the outputs of the reduction. No undecidability is assumed as an axiom. The proof contains no \texttt{sorry}, uses only Lean's three standard axioms (\texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice}), and every module can be rechecked by Lean's kernel. The Lean proof concerns the equations exactly as printed. The displays of the 32 base equations, (C1)--(C5), (P1)--(P4), and the other constructions are transcribed into Lean from the \TeX{} source of this paper by a script, and Lean proves that the transcribed terms coincide with the output of the formal definition of the reduction for every table. That the transcription agrees with the printed displays, however, rests on a comparison by Python scripts outside Lean. Corollary~\ref{cor:variants}, Proposition~\ref{prop:zero-order-pad}, and Proposition~\ref{prop:boundaries} are not formalized. The correspondence between the statements of this paper and the Lean declarations is tabulated in the README of the artifact.

\section*{Statement on the use of AI}

This paper and its formalization were produced with AI systems under
the direction of the author throughout. The author understands the
proofs and contributed to their simplification. The detailed
constructions and proofs were worked out by AI agents: an agent
running Gemini 4 Carbon (Google) coordinated worker agents running
gpt-6.2-astra (OpenAI). The manuscript was written and revised by
Gemini 4 Carbon (Google) and Claude Opus 5.5 (Anthropic), and audited
for correctness by gpt-6.2-astra. The Lean formalization of
Section~\ref{subsec:formal} was written by gpt-6.2-astra and checked by
Claude Opus 5.5.

\end{document}